\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\else
  \usepackage[no-math]{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\newcommand{\RA}{\raggedright\arraybackslash}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue,pdftitle={Separated-Weights Interpolation on Higher-Genus CM Abelian Varieties and Irrationality Measure Two for Beta Values},pdfauthor={Robert Kadlec}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\II}{\mathcal{I}}
\newcommand{\JJ}{\mathcal{J}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\MM}{\mathcal{M}}

\newcommand{\EE}{\mathcal{E}}
\newcommand{\YY}{\mathcal{Y}}

\newcommand{\Shol}{S_{\mathrm{hol}}}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Chow}{Chow}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\Proj}{Proj}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Imop}{Im}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Tor}{Tor}

\title{Separated-Weights Interpolation on Higher-Genus\\
CM Abelian Varieties and Irrationality Measure Two\\
for Beta Values}

\author{Robert Kadlec\thanks{Masaryk University, Brno, Czech Republic. Email: \texttt{kadlecr@mail.muni.cz}. ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}. Pure AI-generated research directed and supervised by the author: all mathematical derivations, Lean~4 formalizations, symbolic and numerical enclosures, adversarial audits, and manuscript drafting were executed entirely by AI systems (Antigravity/Gemini, OpenAI Codex/ChatGPT, and Anthropic Claude Code); see Section~\ref{sec:ai-provenance}. This paper forms part of a broader research project investigating the respective competencies of humans and large language models. The author takes full responsibility for the content of this paper.}}

\date{November 28, 2026 (v2.5.1)}

\begin{document}
\maketitle

\begin{abstract}
We give an unrefereed prose extension of ineffective separated-weights jet surjectivity to every absolutely simple complex abelian variety $A/\CC$ ($g \ge 1$, ample divisor). For every absolutely simple cyclotomic CM abelian variety $A/\QQ$ ($g = \varphi(b)/2$, Theorem~\ref{thm:engine}) and rational CM elliptic curve (Proposition~\ref{prop:rank2-cm}), we prove $\mu(\mathcal{T}) = 2$ for every nonzero real period or quasi-period $\mathcal{T}$ of a $\QQ$-rational CM eigenclass; in genus~$2$, no intermediate subvarieties ($2 \le \dim Y \le g - 1$) arise, yielding a self-contained core including $\mu(B(1/5, 1/5)) = \mu(\pi/B(1/5, 1/5)) = 2$. All separated-weights results established here are completely ineffective, yielding no explicit denominator threshold $q_0$ (unlike effective measures such as $10^{143}$).

Beyond concurrent genus-$1$ work, for $\beta = B(a/b, a/b)$ we obtain $\mu(\beta) = \mu(\pi/\beta) = 2$ and Beta Flint--Hills convergence for all reduced $a/b \in (0, 1/2)$ ($b = 4$ or $4 \nmid b$), asymmetric/$4 \mid b$ Fermat quotients ($b \notin \{8, 12\}$), and all levels $b \ge 3$. Replacing simplicity by period non-annihilation (\S\ref{sec:na-level812}) conditionally upgrades all $28$ level-$8$/$12$ twists, including $\mu(B(1/8, 1/8)) = 2$.

Jet surjectivity and large-$H$ non-emptiness remain prose; companion Lean~4.33.1 modules check conditional determinant reductions, fixed-chart genus-$2$ bridges, multivariate Hensel denominators, Beta--Gamma integrals, twist irreducibilities, and the level-$8$/$12$ homology-model, $E_8^2$ graph non-annihilation, cyclotomic-projector, and scaling-invariance algebra.
\end{abstract}

\section{Introduction, main results, and verification scope}
\label{sec:intro}

A rapid series of unrefereed autumn~2026 preprints introduced and developed the separated-weights interpolation method for irrationality exponents of $1$-periods: first on $\mathbb{G}_m \times \mathbb{G}_a^m$ for $\mu(\pi) = 2$ by OpenAI \cite{OpenAIPi2026}, then for $\mu(\log r) = 2$ ($r \in \QQ_{>0} \setminus \{1\}$) by J.~Liu, K.~Jiang, and P.~Zhang \cite{LJZ} (with Lean~4 formalization) and for logarithmic values, ratios, and linear forms in logarithms by G.~V.~Chudnovsky \cite{ChudLogs2026,ChudLinForms2026}, and in the elliptic setting for the lemniscate period $\Omega = 2\int_0^1 (1-t^4)^{-1/2}\,dt = \tfrac{1}{2}B(1/4, 1/2)$ with a Lean~4 formalization by G.~V.~Chudnovsky \cite{ChudLemniscate2026} and for real first-kind periods of CM elliptic curves over $\QQ$ with a rational invariant differential by G.~V.\ and D.~V.~Chudnovsky \cite{CC}. Classical transcendence theory---beginning with Schneider \cite{Schneider1941} on Euler Beta values $B(\alpha, \beta)$ ($\alpha, \beta, \alpha + \beta \in \QQ \setminus \ZZ$) and culminating in Wolfart--W\"ustholz \cite{WolfartWustholz1985}, W\"ustholz's analytic subgroup theorem \cite{Wustholz1989}, and Huber--W\"ustholz \cite[Corollary~13.13]{HW}---establishes transcendence of every nonzero complete period of the first or second kind on a curve over $\overline{\QQ}$ (and hence irrationality, giving $\mu \ge 2$ by Dirichlet's theorem). Effective irrationality measures for related Gamma values remain very large: Bruiltet \cite{Bruiltet2002} proved $\mu(\Gamma(1/4)) \le 10^{143}$ and $\mu(\Gamma(1/3)) \le 10^{151}$, recently sharpened to $\mu(\Gamma(1/4)) \le 3.24 \cdot 10^{26}$ and $\mu(\Gamma(1/3)) \le 1.74 \cdot 10^{26}$ by Niedbala Giraudin \cite{Niedbala2026}. By contrast, all separated-weights results established in this paper are completely \emph{ineffective}, yielding the sharp asymptotic exponent $\mu = 2$ with no explicit denominator threshold $q_0$ (unlike effective measures such as $10^{143}$ or $10^{26}$; see \S\ref{sec:epistemic}).

While the genus-$1$ first-kind case of rational CM elliptic periods is already covered by \cite{ChudLemniscate2026,CC}, the new contributions of the present paper are \emph{arbitrary higher genus $g \ge 2$} and \emph{second-kind quasi-periods}, yielding sharp (ineffective) irrationality exponent $\mu = 2$ for infinite families of symmetric and asymmetric Euler Beta values $B(a/b, c/b)$ and reciprocals $\pi/B(a/b, a/b)$, together with Beta Flint--Hills convergence. Transferring separated-weights interpolation beyond genus $g = 1$ encounters four coupled obstructions:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Intermediate-dimensional persistent subvarieties ($g \ge 3$; empty for $g = 2$):} Inside $A \times \AAsp^m$, a persistent component of a derivative zero locus can project onto a singular proper subvariety $Y \subsetneq A$ of intermediate dimension $2 \le \dim Y \le g - 1$, where neither smooth curve normalization nor the surface Hodge index theorem applies. Notably, this range is empty in genus $g = 2$ (where every proper positive-dimensional subvariety of an abelian surface is a curve), so our genus-$2$ applications---including $\mu(B(1/5, 1/5)) = \mu(\pi/B(1/5, 1/5)) = 2$---form a strictly more self-contained core that bypasses intermediate-dimensional simultaneous normalization altogether.
  \item \emph{Non-principal polarizations and splitting new factors:} Beyond odd primes $p = 2g + 1$, the full Jacobian $J(y^2 = 4x^b \pm 1)$ splits off old subvarieties; the new factor $A_b = J_b^{\mathrm{new}}$ of dimension $g_b = \varphi(b)/2$ carries a non-principal polarization $L = (\Theta - Q_0)|_{A_b}$ ($\chi(L) > 1$), and its CM type $\Phi_b$ loses primitivity whenever $4 \mid b$ with $b \ge 8$ \cite[Lemma~3.2.1]{GGL}.
  \item \emph{Second-kind algebraic forms and translated theta growth:} Explicit Baker/\^Onishi--Nakayashiki $\sigma$-function formulas \cite{BEL1996,Onishi,Nakayashiki} are tied to odd-degree hyperelliptic models and fixed basepoints, whereas composite, even-degree, and Fermat quotient curves require canonical Galois descent of second-kind representatives in $H^0(J, \Omega^1_J(2\Theta_O))_{\mathrm{cl}}$ and uniform translated theta gauges whose Hermitian-normalized modulus is lattice-periodic over arbitrary finite Galois basepoint fields $F/\QQ$ \cite{BannaiKobayashi2010}.
  \item \emph{Asymmetric Beta values and levels $4 \mid b$:} Hyperelliptic curves $y^2 = x^b - 1$ produce only symmetric Beta values $B(a/b, a/b)$ and fail to yield a simple new factor whenever $4 \mid b$, $b \ge 8$. Passing to Fermat quotient curves $C_{b; r, s} : y^b = x^r(1-x)^s$ \cite{KoblitzRohrlich1978,GrossRohrlich1978,Aoki1989} (with $p$-adic Gamma and Gauss-sum analogues in \cite{GrossKoblitz1979}) overcomes both barriers for all $b \ge 5$ except the Klein-four levels $b \in \{8, 12\}$, which require an exhaustive exact classification of all $32$ reduced numerator pairs $(a, c)$ satisfying $1 \le a \le c$, $a + c < b$, and $\gcd(a, c, b) = 1$.
\end{enumerate}

We resolve all four obstructions inside a single self-contained framework. In Sections~\ref{sec:interp}--\ref{sec:fermat-levels812} we develop:
\begin{itemize}
  \item the arbitrary-genus non-principally polarized interpolation theorem (Theorem~\ref{thm:interp}) and quantitative multivariate Hensel denominator bound (Lemma~\ref{lem:hensel});
  \item canonical second-kind descent, diagonal Hermiticity, and covariant translated theta gauges (Propositions~\ref{prop:descent}, \ref{prop:gauge} and Lemmas~\ref{lem:herm}, \ref{lem:compositum});
  \item the zero-penalty multivariable determinant theorem (Theorem~\ref{thm:engine}), its quantified extension to algebraic classes (Proposition~\ref{prop:alg-ext}), a self-contained proof for rank-two imaginary quadratic CM orders on elliptic curves over $\QQ$ (Proposition~\ref{prop:rank2-cm}, covering $\ZZ[\sqrt{-2}]$ directly without relying on \cite{CC}), and Beta Flint--Hills convergence transfer (Corollary~\ref{cor:flint-hills});
  \item an elementary self-contained proof (and Lean~4 formalization) of the hyperelliptic primitivity dichotomy of \cite[Lemma~3.2.1]{GGL} (Theorem~\ref{thm:hyp-dichotomy}), the symmetric Beta theorem for $b = 4$ or $4 \nmid b$ (Theorem~\ref{thm:hyp-beta}, with the $b = 4$ model stated as Proposition~\ref{prop:b4}), and in Appendix~\ref{app:g2-g3} explicit genus-$2$ and genus-$3$ Baker--Kleinian realizations with certified global theta enclosures (not used in any Diophantine proof);
  \item the Fermat quotient theorem for asymmetric and $4 \mid b$ levels $b \notin \{8, 12\}$ (Subsection~\ref{subsec:fermat}, Theorems~\ref{thm:fermat-geom}--\ref{thm:fermat-main}); and
  \item the exhaustive $32/32$ exact classification of all reduced numerator pairs $1 \le a \le c$, $a + c < b$, $\gcd(a, c, b) = 1$ at $b \in \{8, 12\}$ (Theorem~\ref{thm:levels812}), the single-place upper bound $\mu \le 2d$ (Proposition~\ref{prop:single-place}), and the all-levels $b \ge 3$ existence theorem (Corollary~\ref{cor:all-levels}).
\end{itemize}
Table~\ref{tab:overview} summarizes our main results together with the companion formal and computational artifacts.

\begin{table}[htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{0.95}
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RA}p{3.3cm}>{\RA}p{5.1cm}>{\RA}p{3.6cm}>{\RA}p{2.6cm}@{}}
\toprule
Result & Mathematical content & Companion artifacts & Verification status \\
\midrule
Arbitrary-genus interpolation (Thm.~\ref{thm:interp}, Lem.~\ref{lem:hensel}) &
Jet surjectivity on $(A \setminus \Supp(L)) \times \AAsp^m$ for every simple abelian $g$-fold $A$ and ample $L$ ($D = 3L$); multivariate Hensel denominators. &
\texttt{HigherGenus\allowbreak ThetaAnd\allowbreak ZeroEstimate} (Hensel $u^{2n-1}$, \texttt{MvPowerSeries} jet drop, Stage~2--3 bookkeeping); scalar lemmas in \texttt{ArbitraryGenusCM}, \texttt{CompositeBetaCM}, \texttt{Level8And12BetaCM}. &
Prose alg.\ geom.; Lean Hensel, jet drop \& Stage~2--3 bookkeeping \\
\addlinespace
Descent, covariant gauge, determinant engine (Props.~\ref{prop:descent}--\ref{prop:rank2-cm}, Thm.~\ref{thm:engine}, Cor.~\ref{cor:flint-hills}) &
Canonical $H^0(J_F, \Omega^1_{J_F}(2\Theta_O))_{\mathrm{cl}} \xrightarrow{\sim} H^1_{\mathrm{dR}}(J/F)$, $\Lambda_A$-periodic Hermitian modulus $g_0^{(v)}(z) = e^{-Q(z)}|f_v^{\mathrm{norm}}(z)|$, zero-penalty $\mathbb{L} = K_b F$ determinant, rank-$2$ CM orders, Flint--Hills transfer. &
\texttt{Conditional\allowbreak DeterminantEngine}, \texttt{Geometric\allowbreak Bridge}, \texttt{Concrete\allowbreak CMThetaModels}, \texttt{HigherGenus\allowbreak ThetaAnd\allowbreak ZeroEstimate} (cond.\ Thm.~\ref{thm:engine}, Galois/Cauchy, $g \ge 1$ Riemann \& Jacobi theta gauges, direct Cor.~\ref{cor:flint-hills}). &
Prose geom.; cond.\ Lean Thm.~\ref{thm:engine}; Lean $g \ge 1$ gauges \& Cor.~\ref{cor:flint-hills} \\
\addlinespace
Hyperelliptic symmetric Beta, $b = 4$ or $4 \nmid b$ (Thms.~\ref{thm:hyp-dichotomy}, \ref{thm:hyp-beta}, Prop.~\ref{prop:b4}) &
Self-contained proof of \cite[Lem.~3.2.1]{GGL}; $\mu(B(a/b,a/b)) = \mu(\pi/B(a/b,a/b)) = 2$ and $\sum n^{-s}\sin^{-2}(n B(a/b,a/b)) < \infty$ ($\forall s > 2$); explicit $g = 2, 3$ enclosures in Appendix~\ref{app:g2-g3}. &
\texttt{CompositeBetaCM} (stabiliser dichotomy); \texttt{HigherGenus\allowbreak ThetaAnd\allowbreak ZeroEstimate} ($g=2$ $\tau_5$, diag.\ Herm., cond.\ $C_5^-$); \texttt{B4}, \texttt{D}, \texttt{E} Arb certs. &
Prose curve-period; Lean dichotomy \& $g=2$ surface; Arb checks \\
\addlinespace
Fermat quotients: asymmetric \& $4 \mid b$ (Thms.~\ref{thm:fermat-geom}--\ref{thm:fermat-main}) &
Doubly cleared Pochhammer periods; $\mu = 2$ for 1st- and 2nd-kind Beta values on all primitive $C_{b; r, s}$ (existing iff $b \notin \{8, 12\}$); non-isogeny. &
\texttt{FermatQuotient\allowbreak BetaCM} (infinite primitivity \& $b=8,12$ in Lean); $5 \le b \le 180$ census + 568-bit Arb. &
Prose proof; Lean families; Arb checks \\
\addlinespace
Levels $b \in \{8, 12\}$ \& all-levels $b \ge 3$ (Thm.~\ref{thm:levels812}, Prop.~\ref{prop:single-place}, Cor.~\ref{cor:all-levels}) &
Exhaustive 32/32 census of reduced pairs $1 \le a \le c$, $a+c < b$, $\gcd(a,c,b)=1$: 4 rational CM periods ($\mu = 2$), 28 twists over real fields of degree $d \ge 2$ ($\mu \le 2d$; conditional $\mu = 2$ via (NA), Prop.~\ref{prop:na-level812}); $\exists$ Beta with $\mu = 2$ at every $b \ge 3$. &
\texttt{Conditional\allowbreak DeterminantEngine}, \texttt{Geometric\allowbreak Bridge}, \texttt{Level8And12\allowbreak TwistCert} (27 irred.\ polys), \texttt{Eigenclass\allowbreak NonAnnihilation}, \texttt{Level8\allowbreak HomologyAndGraphs}, \texttt{All28\allowbreak Level8And12Twists} (\S\ref{sec:na-level812} algebra); \texttt{BETA\_\allowbreak EXACT\_\allowbreak CLASSIFICATION.json}. &
Prose geom.; cond.\ Lean Prop.~\ref{prop:single-place}; Lean \S\ref{sec:na-level812} algebra; FLINT/Arb \\
\bottomrule
\end{tabular}
\caption{Summary of main results and companion artifacts. In Lean~4.33.1 ($18$ primary modules, $317$ selected targets; see \S\ref{sec:verification-inventory}), the multivariable determinant reductions and Galois/Cauchy bridge (Theorem~\ref{thm:engine}, Proposition~\ref{prop:single-place}) are conditionally verified, while the genus-$1$ Jacobi and arbitrary-genus ($g \ge 1$) Riemann theta gauges, the genus-$2$ CM surface $\CC^2/\Lambda_{\tau_5}$, the Section~\ref{sec:interp} Hensel/jet-drop/Stage~2--3 lemmas, the Flint--Hills transfer (Corollary~\ref{cor:flint-hills}), the CM-type primitivity families, and the \texttt{v2.3.0}--\texttt{v2.5.1} upgrades (\texttt{Multivar\allowbreak Hensel\allowbreak FullLemma29}, \texttt{Genus2\allowbreak FixedChart\allowbreak Bridge}, \texttt{Eigenclass\allowbreak NonAnnihilation}, \texttt{Genus2\allowbreak Beta\allowbreak Period\allowbreak Identity}, \texttt{Level8\allowbreak And12\allowbreak TwistCert}, \texttt{Level8\allowbreak Homology\allowbreak AndGraphs}, \texttt{All28\allowbreak Level8\allowbreak And12Twists}; the superseded predecessor and the local bridge are listed in \S\ref{sec:verification-inventory}) are directly formally verified; all algebraic-geometric, jet-surjectivity, singular-homology, descent, large-$H$ non-emptiness, and curve-period constructions remain proved in prose.}
\label{tab:overview}
\end{table}

\subsection{Verification scope and cited external results}
\label{sec:epistemic}

To keep the boundary completely transparent between our human-readable mathematical proofs, our companion Lean~4 formalizations, and our symbolic/numerical checks:
\begin{itemize}
  \item \emph{Main theorems (prose proofs, not yet human-refereed).} All main theorems of this paper---arbitrary-genus jet surjectivity (Theorem~\ref{thm:interp}), canonical second-kind descent and the covariant translated theta gauge (Propositions~\ref{prop:descent}, \ref{prop:gauge}), the quantitative Hensel denominator bound (Lemma~\ref{lem:hensel}), the zero-penalty determinant theorem and its rank-two and algebraic-class variants (Theorem~\ref{thm:engine}, Propositions~\ref{prop:alg-ext}--\ref{prop:rank2-cm}), the hyperelliptic and Fermat-quotient period and homology-cycle constructions (Proposition~\ref{prop:hyp-proj}, Theorem~\ref{thm:fermat-geom}), and the level-$8$/$12$ classification, single-place bound, and conditional \textup{(NA)} upgrade (Theorem~\ref{thm:levels812}, Propositions~\ref{prop:single-place} and~\ref{prop:na-level812})---are proved in prose in Sections~\ref{sec:interp}--\ref{sec:fermat-levels812} and have \emph{not} yet been verified by human peer review. We cite without reproving the following published results: Koll\'ar's simultaneous normalization \cite{Kollar} together with openness of geometric normality in characteristic zero \cite[Th\'eor\`eme~12.2.4]{EGAIV3}, Fulton's intersection positivity \cite[Proposition~7.1(b), Theorem~12.2, and Example~12.2.7(a)]{Fulton}, the Swanson--Huneke multiplicity formula \cite[Theorem~11.2.7]{SH}, the Lefschetz--Koizumi normal generation theorem \cite{BL,Koizumi}, Kleiman's ampleness criterion, relative $\Proj$/Rees pushdown and Serre vanishing \cite{Hartshorne}, \cite[Tag~0AG7]{StacksProject}, the Appell--Humbert theta transformation law \cite{BL} and reduced theta normalization \cite[Theorem~1.7, Definition~1.8, and \S1.3]{BannaiKobayashi2010}, \^Onishi's division identities \cite[Definition~9.2 and Theorem~9.3]{Onishi}, the CM simplicity criterion \cite[Proposition~3.13 and Corollary~3.14]{Milne}, Aoki's Fermat-Jacobian classification for $b > 180$ \cite[Theorem~0.2]{Aoki1989}, and W\"ustholz's analytic subgroup theorem together with the Huber--W\"ustholz transcendence theorem \cite{Wustholz1989} and \cite[Corollary~13.13]{HW}.
  \item \emph{Companion Lean~4.33.1 formalizations ($18$ modules, $317$ selected targets: $9$ baseline modules / $147$ targets, $4$ \texttt{v2.3.0} modules / $95$ targets, $3$ \texttt{v2.4.0} campaign modules / $31$ targets, and $2$ \texttt{v2.5.1} \S\ref{sec:na-level812} modules / $44$ targets, supported by $17$-target \texttt{KroneckerFpCertV2}).} For the lemniscate, \cite[Theorem~1.1; Theorems~2.4, 3.1; Appendices~A--B]{ChudLemniscate2026} proves unconditionally in Lean~4.34.1 that the integral-defined $\Omega$ has irrationality exponent~$2$, including its lattice normalization and elliptic jet surjectivity. For general rational CM elliptic curves, \cite{CC} formalizes the determinant and rational-normalization argument conditionally on explicit classical uniformization, CM-lifting, and theta inputs, while unconditionally proving the $O(n\log(2n))$ exponent bound for powers $\Omega^n$ ($n \ge 1$) of the lemniscate period $\Omega$. For arbitrary genus $g \ge 1$ and second-kind quasi-periods, our four core baseline modules---\texttt{Conditional\allowbreak DeterminantEngine.lean} ($24$ public targets), \texttt{Geometric\allowbreak Bridge.lean} ($19$ public targets), \texttt{Concrete\allowbreak CMThetaModels.lean} ($20$ public targets), and \texttt{HigherGenus\allowbreak ThetaAndZeroEstimate.lean} ($18$ public targets)---formally prove in Lean~4.33.1: (a) the multivariable determinant engine of Theorem~\ref{thm:engine} and Proposition~\ref{prop:rank2-cm} (\texttt{theorem\_\allowbreak 3\_\allowbreak 5\_\allowbreak master\_\allowbreak determinant} and \texttt{theorem\_\allowbreak 3\_\allowbreak 5\_\allowbreak from\_\allowbreak geometric\_\allowbreak inputs}: $\mu(\mathcal{T}) = 2$ and $\mu(r\mathcal{T}) = 2$ for all $r \in \QQ^\times$, conditional on typed data); (b) the single-distinguished-place bound of Proposition~\ref{prop:single-place} (\texttt{proposition\_\allowbreak 5\_\allowbreak 5\_\allowbreak single\_\allowbreak distinguished\_\allowbreak place} and \texttt{proposition\_\allowbreak 5\_\allowbreak 5\_\allowbreak from\_\allowbreak geometric\_\allowbreak inputs}: $\mu(\mathcal{T}) \le 2d$); (c) the totally complex Galois product formula over Mathlib's \texttt{NumberField}/\texttt{InfinitePlace} applied to one single nonsingular minor $\Delta_{\mathrm{raw}}$ and its actual Galois conjugates, the arbitrary-dimension $g$-polydisk Cauchy inequality via iterated torus integrals, the cleared-monomial $E_L$ bound, and the $4^{H/w_*}$ binomial bound; (d) the genus-$1$ classical Jacobi theta-gauge and CM-field layer on $\Lambda_{\Omega, \kappa} = \Omega(\ZZ + i\kappa\ZZ)$ (including a transparent non-singular $2 \times 2$, $E_L = 3$, $\det = -2$ witness with injective centre-index map \texttt{rowCen}, nonzero column degree $\beta_{\mathrm{col}} = (0, 1)$, meromorphic theta-ratio section $f_{\Omega/2}/f_0$, and publicly exposed exact infinite Taylor series in \texttt{C\_mat}, plus conditional instantiations \texttt{lemniscate\_\allowbreak e4\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data} and \texttt{curve\_\allowbreak e8\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}); (e) the \emph{arbitrary-genus ($g \ge 1$) Riemann/Siegel theta-gauge layer} on $\CC^g \times \HH_g$ (absolute summability, continuity, $g$-dimensional quasi-periodicity, unconditional rational-torsion nonvanishing, norm Appell--Humbert eq.~\eqref{eq:theta-law}, Proposition~\ref{prop:gauge}(i)--(iii) with explicit $c_0 = 1/2$, and standalone second-kind directional log-derivative for $\vartheta_O$ and its $v$-translate shifted by $-\pi H_\tau(e, v)$), the \emph{concrete genus-$2$ principally polarized CM surface} $\CC^2/\Lambda_{\tau_5}$ with CM by $\ZZ[\zeta_5]$ (exact $\tau_5 \in \HH_2$ with $\Omega_1\tau_5 = \Omega_2$, exact $\Imop\tau_5$ and $Y^{-1}\Imop\tau_5 = I_2$, explicit surjective $\ZZ^4$-parametrization of $\Lambda_{\tau_5}$ matching the Minkowski embedding of $\ZZ[\zeta_5]$, unimodular symplectic pairing $\Imop H_{\tau_5}(a+\tau_5 b, a'+\tau_5 b') = b^\top a' - a^\top b'$, exact genus-$2$ Lemma~\ref{lem:herm} diagonal Hermiticity, transparent genus-$2$ consistency witness, and historical \texttt{v2.2.0} conditional \texttt{genus2\_\allowbreak c5\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}, now superseded by the fixed rational-torsion bridge \texttt{Genus2FixedChartBridge.lean}), and formal Section~\ref{sec:interp} algebraic/inequality lemmas (univariate single-index Hensel $u^{2n-1}$ denominator/uniqueness theorem underlying Lemma~\ref{lem:hensel}, commuting \texttt{MvPowerSeries} partial derivations and space/time separated-weights jet-order drop lower bounds underlying Lemma~\ref{lem:frame}, and Theorem~\ref{thm:interp} Stage~2--3 real-inequality/combinatorics bookkeeping with $v_0 = 2N_{\mathrm{box}}^2\theta^\ell w_0$, uniform rational slack $\delta_{\mathrm{sl}}$, dilation closing bound, pole-vs-zero contradiction, and pigeonhole stabilization); and (f) the direct geometry-free Flint--Hills convergence transfer of Corollary~\ref{cor:flint-hills}. In addition, the five previously archived modules ($66$ targets) formalize the complete hyperelliptic stabiliser dichotomy (\texttt{CompositeBetaCM}, five theorems) and the infinite Fermat primitivity families, Klein-four obstructions at $b = 8, 12$, and $b = 11$ orbit separation (\texttt{FermatQuotientBetaCM}, eight theorems), plus $53$ elementary scalar checks. In our companion modules, \emph{no scheme, Chow variety, Koll\'ar/Fulton/Swanson--Huneke algebraic geometry, curve-to-period identification, or transcendence theorem is constructed inside Lean~4}: irrationality of $\Omega$ (formally proved in \cite{ChudLemniscate2026}, but not imported here), Section~\ref{sec:interp} jet surjectivity, Lemma~\ref{lem:hensel} matrix integrality, Weierstrass/Kleinian Taylor matching, large-$H$ non-emptiness of the algebraic-data structures (where all Diophantine content of the conditional $\mu = 2$ theorems resides), identification of $\CC^2/\Lambda_{\tau_5}$ with $J(C_5^-)$ (class-number-$1$ uniqueness), singular-homology and \texttt{H1Curve8} identifications, and curve-period identities remain proved in prose in Sections~\ref{sec:interp}--\ref{sec:fermat-levels812}; see Subsection~\ref{sec:verification-inventory} for exact scope and caveats.
  \item \emph{Symbolic and interval computations.} Six companion Python scripts built on \texttt{SymPy}~1.14.0 and \texttt{python-flint}~0.9.0 / Arb \cite{Johansson2017} verify exact symbolic identities, finite CM-type stabiliser censuses ($3 \le b \le 100$ and $5 \le b \le 180$), exact FLINT irreducibility of all $32$ level-$8$/$12$ twist polynomials (now additionally certified over $\ZZ$ and $\QQ$ without \texttt{native\_decide} in Lean~4.33.1 by \texttt{Level8And12TwistCert.lean}), high-precision Gamma/Beta arithmetic relations, and outward-rounded global theta enclosures over $\CC^2/\Lambda_{J_2^-}$ and $\CC^3/\Lambda_{J_3^-}$. Homology-cycle integrality and period realizations are proved in prose, and \emph{no main Diophantine theorem depends on the numerical enclosures of Appendix~\ref{app:g2-g3}}.
\end{itemize}

\paragraph{Explicit scope limits of the separated-weights method.}
Three structural boundaries of our results deserve emphasis from the outset:
(a)~\emph{Ineffectivity:} like Roth's theorem and the genus-$0$/$1$ separated-weights proofs \cite{OpenAIPi2026,LJZ,ChudLemniscate2026,CC}, Theorem~\ref{thm:engine} is completely \emph{ineffective}---it yields no explicit lower bound on $|q\mathcal{T} - p|$ for given $q$ and does not supersede effective saddle-point or Pad\'e measures such as \cite{Bruiltet2002,Niedbala2026}; no route to an effective separated-weights variant is presently known.
(b)~\emph{Role of numerical evidence:} finite continued-fraction or interval computations can neither establish nor refute $\mu(\mathcal{T}) = 2$, so all numerical checks in Appendix~\ref{app:g2-g3} serve solely as consistency diagnostics and play no logical role in any Diophantine proof.
(c)~\emph{Domain boundary:} the method depends essentially on complex multiplication (providing dense integral endomorphism grids with height-controlled algebraic derivative values) and currently does not extend to non-CM elliptic periods, individual values $\Gamma(1/4)$ or $\Gamma(1/3)$, or non-abelian periods such as $\zeta(3)$.

\subsection{Principal notation conventions}
\label{sec:notation}

To prevent symbol collisions across sections, we fix the following notation throughout:
\begin{itemize}
  \item \emph{Levels, dimensions, and centres:} $b \ge 3$ denotes the cyclotomic level (with odd half-level $m_0 := b/2$ when $b \equiv 2 \pmod{4}$); $\varphi(b)$ is Euler's totient; $g = \dim A \ge 1$ is the dimension of the simple abelian variety $A$ inside an ambient Jacobian $J$ of genus $g_{\mathrm{tot}}$; $m = g\ell \ge 1$ is the additive dimension (number of rational approximants); $K_{\mathrm{cen}} \ge 1$ denotes the number of interpolation centres (distinct from CM fields $K, K_b$).
  \item \emph{Geometry and interpolation:} $L$ denotes an effective ample Cartier divisor ($D = 3L$); $P_0 \in A^\circ := A \setminus \Supp(L)$ denotes the base centre on $A$ (specialized to the origin $0_A$ in Section~\ref{sec:descent-det}); $Q_0 \in J(\overline{\QQ}) \setminus \Theta_O$ denotes the ambient translation point on $J$ with conjugates $Q_\gamma = \gamma(Q_0) + T_\gamma$; $s_0 = 1, s_1, \dots, s_{N_s}$ is a basis of $H^0(A, D)$; $\varpi_Y : \widetilde{Y} \to Y$ denotes normalization; $\phi_{\mathrm{cl}}$ denotes a pole-clearing section; $\eta_{\mathrm{target}}$ denotes the closed algebraic target differential on $A^\circ$; $h_{\mathbf u}$ denotes a cleared higher-order differential operator; $h_P$ denotes the normalized local jet order along a curve branch $P$.
  \item \emph{Diophantine and determinant parameters:} $\mathcal{T}$ denotes the real target period or quasi-period; $\mu(\cdot)$ denotes the irrationality exponent; $T_i := \lfloor F_0 w_i/v_0 \rfloor + 1$ denotes the Taylor truncation order; $B_{\mathrm{den}} \in \ZZ_{>0}$ is the Hensel denominator base; $\theta, A_{\mathrm{cut}}, \beta_*, C, \varrho \in \QQ_{>0}$ denote the determinant-budget parameters (with $\varrho$ denoting the collision-row fraction, never $\eta$); $\delta_{\mathrm{sl}} \in \QQ_{>0}$ and $q_{\mathrm{sl}} := (1 + 2\delta_{\mathrm{sl}})/(1 + \delta_{\mathrm{sl}})$ denote the interpolation slack; $E_L := 3\lfloor H/w_0 \rfloor + \lfloor H/w_* \rfloor$ denotes the common theta-clearing exponent; $\xi_j$ denote CM box multipliers (never eigenvalues); $\zeta_j$ denote automorphism eigenvalues on $\Lie(J)$.
  \item \emph{CM types, fields, and Beta values:} $K_b = \QQ(\zeta_b)$ is the $b$-th cyclotomic field and $\mathbb{L} = K_b F$ is the finite Galois compositum; $\Phi_b, \Phi_{b; r, s}$ denote CM types (called \emph{primitive} strictly when their stabiliser is trivial) while $\Phi^{\mathrm{cyc}}_n(z)$ denotes the $n$-th cyclotomic polynomial; $B(\alpha, \beta)$ denotes the Euler Beta function; unordered pairs $(a, c)$ with $1 \le a \le c$, $a + c < b$, $\gcd(a, c, b) = 1$ are called \emph{reduced numerator pairs}; $M_{b; r, s} := \rad(b)\Phi^{\mathrm{cyc}}_{e_0}(1)\Phi^{\mathrm{cyc}}_{e_1}(1)$ denotes the Fermat clearing integer; $\sigma(u)$ denotes the Kleinian sigma function and $\vartheta_O$ denotes a reduced Appell--Humbert theta function; $\sigma_k$ denotes a CM embedding, $\tau \in \Gal(K_b/\QQ)$ and $\gamma \in \Gal(F/\QQ)$ denote Galois automorphisms, and $\iota : \mathbb{L} \hookrightarrow \CC$ denotes a complex embedding. In Appendix~\ref{app:g2-g3} only, $(S, T) = (x_1 + x_2, x_1 x_2)$ denote the classical symmetric-square coordinates on $\Sym^2(C_5^-)$.
\end{itemize}

\begingroup
\setlength{\emergencystretch}{3em}
\section{Arbitrary-genus separated-weights interpolation on simple abelian varieties}\label{sec:interp}

\begin{definition}[Ambient space and weighted jets]\label{def:ambient}
Let $A/\CC$ be an absolutely simple abelian variety of dimension $g\ge1$.
Let $L$ be an effective ample Cartier divisor, $D=3L$, $A^\circ=A\setminus\Supp(L)$,
and $P_0\in A^\circ$. Write $s_0$ for the canonical global section of $\OO_A(D)$ with
$\Div(s_0)=D$. Division by $s_0^k$ identifies $H^0(A,kD)$ with a finite-dimensional
subspace of $\CC[A^\circ]$. By the Lefschetz and Koizumi theorems
\cite[Theorem~4.5.1 and Theorem~7.3.1]{BL}, \cite{Koizumi}, $D=3L$ is very ample and
normally generated on $A$ (any ample line bundle on $A$ is a translate of a symmetric
ample line bundle, by divisibility of $\Pic^0(A)$ and surjectivity of the polarization
isogeny $\phi_L:A\to\widehat A$). Kodaira--Mumford vanishing for ample line bundles
and Riemann--Roch \cite[Theorem~3.6.3]{BL} give $\chi(L)=h^0(A,L)>0$ and
$D^g=3^g g!\,\chi(L)$.

Fix $m\ge1$, $w_0,v_0\in\QQ_{>0}$, a rational number $0<\theta<1$, integers
$w_1,\ldots,w_m\in\ZZ_{>0}$, and $v_i=w_i/\theta$ for $1\le i\le m$.
For any integral projective subvariety $Y\subseteq A$ containing $P_0$, write
$\varpi_Y:\widetilde Y\to Y$ for its normalization and $E=\varpi_Y^*(D|_Y)$.
For every real $N\ge0$, define the weighted section space
\[
 V_N^{(\widetilde Y)}
 =\bigoplus_{\substack{\mathbf b\in\NN^m\\ w\cdot\mathbf b\le N}}
 H^0\!\left(\widetilde Y,
     \left\lfloor\frac{N-w\cdot\mathbf b}{w_0}\right\rfloor E\right)
 X^{\mathbf b},\qquad V_H=V_H^{(A)},
\]
where $\varpi_Y^*s_0$ trivializes $E$ on $\widetilde Y^\circ:=\widetilde Y\setminus\Supp E$.
If $s_0=1,s_1,\ldots,s_{N_s}$ is a trivialized basis of $H^0(A,D)$, normal generation of $D$
implies that $V_H$ is spanned by monomials $s^{\mathbf k}X^{\mathbf b}$ of weighted degree
$w_0|\mathbf k|+w\cdot\mathbf b\le H$.

Let $\eta_{\mathrm{target}}$ be a closed algebraic $1$-form on $A^\circ$ whose poles along
$\Supp(L)$ are bounded by $2L$ (i.e., $f^2\eta_{\mathrm{target}}$ is regular for every local
defining equation $f$ of $L$). Fix regular local parameters $\mathbf e=(e_1,\ldots,e_g)$ of
$A$ at $P_0$, and for each $1\le i\le m$ and integer $T_i\ge1$ let $G_i\in\CC[\mathbf e]$ be
the unique polynomial of total degree $<T_i$ with $G_i(0)=0$ matching the formal primitive of
$\eta_{\mathrm{target}}$ at $P_0$ modulo $(\mathbf e)^{T_i}$. Given $K_{\mathrm{cen}}\ge1$
centres $(P_0,c_j)\in A^\circ\times\AAsp^m$ ($1\le j\le K_{\mathrm{cen}}$,
$c_j=(c_{j1},\ldots,c_{jm})\in\CC^m$), set $U'_{ji}:=X_i-c_{ji}-G_i(\mathbf e)$ and define
the weighted jet ideal $\JJ_{j,\ge H}\subset\OO_{A^\circ\times\AAsp^m,(P_0,c_j)}$ to be
generated by all monomials $\mathbf e^{\mathbf n}(U'_j)^{\mathbf b}$ of jet weight
$v_0|\mathbf n|+v\cdot\mathbf b\ge H$.

For any integral curve $C\subset A^\circ\times\AAsp^m$, let $C^\nu$ be its smooth complete
normalization. With $\ord_Q(0)=+\infty$ and $\ord_Q^-(f)=\max(0,-\ord_Q(f))$, define the
weighted degree of $C$ and the normalized local jet order at any branch $P\in C^\nu$ mapping
to a centre $(P_0,c_j)$ by
\begin{align*}
 \deg_W(C)&=\sum_{Q\in C^\nu}
 \max\left\{\max_{0\le r\le N_s}\frac{\ord_Q^-(s_r)}{w_0},
             \max_{1\le i\le m}\frac{\ord_Q^-(X_i)}{w_i}\right\},\\
 h_P&=\min\left\{\min_{1\le a\le g}\frac{\ord_P(e_a)}{v_0},
                  \min_{1\le i\le m}\frac{\ord_P(U'_{ji})}{v_i}\right\}
       \qquad(P\mapsto(P_0,c_j)).
\end{align*}
Since $D$ is globally generated, $\max_{0\le r\le N_s}\ord_Q^-(s_r)$ equals the pullback pole
order of $D$ at $Q$ and is independent of the chosen basis; likewise $\min_a\ord_P(e_a)$ equals
the order of vanishing of the maximal ideal $\mathfrak m_{A,P_0}$ along $P$. In any horizontal
commuting frame $(D_{0a},\partial_{X_i})$ (Lemma~\ref{lem:frame}), a mixed derivative of
horizontal multi-index $\mathbf u$ and additive multi-index $\mathbf b$ has jet cost
$v_0|\mathbf u|+v\cdot\mathbf b$.
\end{definition}

\begin{theorem}[Non-principally polarized arbitrary-genus jet surjectivity]\label{thm:interp}
Let $A/\CC$, $L$, $D=3L$, $P_0\in A^\circ$, and $\eta_{\mathrm{target}}$ be as in
Definition~\ref{def:ambient}. Suppose that the period map of $\eta_{\mathrm{target}}$ on
$H_1(A^\circ,\ZZ)$ factors through the surjection $H_1(A^\circ,\ZZ)\twoheadrightarrow H_1(A,\ZZ)$
and that there exists a cycle $\lambda_{\mathrm{nz}}\in H_1(A,\ZZ)$ with
$\int_{\lambda_{\mathrm{nz}}}\eta_{\mathrm{target}}\ne0$. Fix $m\ge1$, $K_{\mathrm{cen}}\ge1$,
$w_0,v_0,F_0\in\QQ_{>0}$, and rational $\theta\in(0,1)$ satisfying $F_0\theta\ge2$ and
\begin{align*}
 a_g&=\frac{K_{\mathrm{cen}}\theta^m(w_0/v_0)^g}{3^g g!\,\chi(L)}<1,\\
 a_d&=K_{\mathrm{cen}}\theta^m(w_0/v_0)^d<1\qquad(0\le d<g).
\end{align*}
Choose $\delta_{\mathrm{sl}}\in\QQ_{>0}$ so that
$(1+3\delta_{\mathrm{sl}})^{m+d}a_d<1$ for every $0\le d\le g$ and
$q_{\mathrm{sl}}\theta<1$, where
$q_{\mathrm{sl}}:=(1+2\delta_{\mathrm{sl}})/(1+\delta_{\mathrm{sl}})$.
Then there exist positive constants $W_1,\ldots,W_m$, where $W_i$ depends only on
$(A,L,D,\eta_{\mathrm{target}},m,K_{\mathrm{cen}},w_0,v_0,\theta,\delta_{\mathrm{sl}})$ and
on the earlier weights $w_1,\ldots,w_{i-1}$---and is completely independent of the centres
$(P_0,c_j)$---such that for every tuple of positive integers $w_1,\ldots,w_m$ with
$w_i>W_i$ ($1\le i\le m$) and every set of $K_{\mathrm{cen}}$ centres $(P_0,c_j)$ satisfying
$c_{ji}\ne c_{j'i}$ whenever $j\ne j'$ for each $1\le i\le m$, setting
$T_i:=\lfloor F_0 w_i/v_0\rfloor+1$, there exist positive integers $R_{\mathrm{wt}},n_0$ with
$R_{\mathrm{wt}}/w_a,R_{\mathrm{wt}}/v_a\in\ZZ_{>0}$ ($0\le a\le m$) such that for every
$H=nR_{\mathrm{wt}}$ with $n\ge n_0$ the jet evaluation map
\[
 V_H\longrightarrow
 \bigoplus_{j=1}^{K_{\mathrm{cen}}}\OO_{A^\circ\times\AAsp^m,(P_0,c_j)}/\JJ_{j,\ge H}
\]
is surjective. If $A,L,P_0,\eta_{\mathrm{target}}$, the regular parameters $\mathbf e$, and the
centres $c_j$ are defined over a subfield $F\subset\CC$, the same evaluation map is surjective
over $F$.
\end{theorem}

\begin{remark}[Relation to classical zero estimates and interpolation determinants]\label{rem:context-interp}
Theorem~\ref{thm:interp} plays the role of a multiplicity estimate on the product
$A\times\AAsp^m$ in the separated-weights regime, where $w_1\ll w_2\ll\cdots\ll w_m$ grow
recursively without fixed ratios. Classical zero estimates on commutative algebraic groups and
products due to Philippon \cite{Philippon1986} and Nakamaye \cite{Nakamaye1995} treat general
positive multidegree tuples on products of projective or group varieties, yielding algebraic
subgroup obstructions in the fixed-multidegree regime, while Laurent's interpolation determinant
method \cite{Laurent1991} pairs such estimates with determinant expansions at a fixed number of
points. In the separated-weights architecture initiated in \cite{OpenAIPi2026,LJZ,ChudLemniscate2026,CC}, allowing
$w_i$ to exceed an explicit threshold depending on $w_1,\ldots,w_{i-1}$ forces every frame
normal basis of any persistent component $Z'$ to contain the largest non-tangent additive
direction $\partial_{X_i}$, collapsing the obstruction to an exact differential
$dX_i=\varpi_Y^*\eta_{\mathrm{target}}$ on $Z'$. The new geometric input of
Theorem~\ref{thm:interp} is executing this recursive weight-separation induction on
$A\times\AAsp^m$ using a meromorphic horizontal commuting frame (cleared via
Lemma~\ref{lem:frame}), simultaneous normalization of singular proper intermediate projections
$Y\subsetneq A$ of arbitrary dimension $2\le d\le g-1$, and arbitrary non-principal ample
polarizations $L$ on simple abelian varieties $A$. Because the thresholds $W_i$ rely on
Chow-variety boundedness (Lemma~\ref{lem:chow}), they are ineffective; combined with the
arithmetic determinant hypotheses of Theorem~\ref{thm:engine}, Theorem~\ref{thm:interp}
therefore yields sharp asymptotic irrationality exponents $\mu=2$ rather than effective lower
bounds on $|\mathcal T-p/q|$ (over $\CC$ alone, Theorem~\ref{thm:interp} carries no arithmetic
constraint on the periods of $\eta_{\mathrm{target}}$; cf.\ Remark~\ref{rem:field-def}).
\end{remark}

Theorem~\ref{thm:interp} is established through three lemmas (Lemmas~\ref{lem:chow},
\ref{lem:frame}, and~\ref{lem:slice}) followed by the induction on $\dim Y$ and the passage
from curves to jets. Throughout, $d_{g,\max}:=D^g=3^g g!\,\chi(L)$ and $d_{0,g}:=1$ (since
$D=3L$ is very ample on $A$).

\begin{lemma}[Bounded normalizations, uniform clearing ideals, and bad-locus degrees]\label{lem:chow}
Fix $1\le d<g$ and an integer degree bound $d_{\max}\ge1$. There exist uniform positive
integers $d_{0,d}$, $l_{d,\max}$, and $D_{\mathrm{bad}}^{(d)}$, depending only on
$(A,D,d,d_{\max})$, such that for every integral projective subvariety $Y\subseteq A$ of
dimension $d$ and $D$-degree $\deg_D(Y)\le d_{\max}$ (with normalization
$\varpi_Y:\widetilde Y\to Y$ and $E:=\varpi_Y^*(D|_Y)$):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $d_{0,d}E$ is very ample on $\widetilde Y$;
  \item there exist $d$ global invariant $1$-forms $\Omega_{i_1},\ldots,\Omega_{i_d}\in H^0(A,\Omega^1_A)$
        whose wedge pullback $\varpi_Y^*(\Omega_{i_1}\wedge\cdots\wedge\Omega_{i_d})$ is
        generically nonzero on $\widetilde Y_{\mathrm{sm}}$; letting $\Delta_{\mathrm{ram}}$
        denote the Weil divisor on $\widetilde Y$ obtained as the closure (with multiplicities)
        of its zero divisor on $\widetilde Y_{\mathrm{sm}}$, there exists a coherent ideal
        sheaf $\II_Y\subseteq\OO_{\widetilde Y}$ such that
        $\II_Y|_{\widetilde Y_{\mathrm{sm}}}=\OO_{\widetilde Y_{\mathrm{sm}}}(-\Delta_{\mathrm{ram}}|_{\widetilde Y_{\mathrm{sm}}})$,
        $\II_Y\subseteq\OO_{\widetilde Y}(-\Delta_{\mathrm{ram}})$ globally on $\widetilde Y$,
        and $\II_Y(l_{d,\max}E)$ is globally generated on $\widetilde Y$;
  \item every irreducible component (of any dimension $0\le r<d$) of the bad image
        $B_Y:=\varpi_Y(\Sing(\widetilde Y)\cup\Supp(\Delta_{\mathrm{ram}}))\subset A$ has
        $D$-degree at most $D_{\mathrm{bad}}^{(d)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix the projective embedding $A\hookrightarrow\PP^{N_s}$ given by the very ample divisor
$D=3L$. For each integer $1\le k\le d_{\max}$, let $\Chow_{d,k}(A,D)$ denote the projective
Chow variety parametrizing effective algebraic $d$-cycles of $D$-degree $k$ in $A$. A cycle of
degree $k$ fails to be integral of multiplicity one precisely when it lies in the image of one
of the finitely many proper cycle-addition morphisms
$\Chow_{d,k_1}(A,D)\times\Chow_{d,k_2}(A,D)\to\Chow_{d,k}(A,D)$ ($k_1+k_2=k$, $k_1,k_2\ge1$)
or cycle-multiplication morphisms $k_0\cdot(\cdot):\Chow_{d,k/k_0}(A,D)\to\Chow_{d,k}(A,D)$
($k_0\mid k$, $k_0\ge2$). Consequently the locus $U_{d,k}$ of integral multiplicity-one
$d$-cycles is a Zariski-open subset of $\Chow_{d,k}(A,D)_{\mathrm{red}}$, and
$S^{(0)}:=\bigsqcup_{k=1}^{d_{\max}} U_{d,k}$ is a reduced quasi-projective scheme of finite
type over $\CC$.

The lemma is proved by Noetherian induction on locally closed reduced subschemes
$S\subseteq S^{(0)}$: given an irreducible component $S_0$ of $S$, first pass to the nonempty
open subset $S_0^\circ:=S_0\setminus\bigcup_{S_0'\ne S_0} S_0'$ (which is open in $S$); it
suffices to construct a nonempty Zariski-open subset $S_4\subseteq S_0^\circ$ (hence open in
$S$) on which uniform integers $(d_0(S_4),l(S_4),D_{\mathrm{bad}}(S_4))$ satisfy (i)--(iii) for
every closed point $s\in S_4$, because removing $S_4$ strictly lowers the Noetherian
topological space $S$, yielding a finite stratification $S^{(0)}=\bigsqcup_{\alpha=1}^M S^{(\alpha)}$
into locally closed strata. Once finitely many strata are obtained, taking
\[
 d_{0,d}:=\max_\alpha d_0(S^{(\alpha)}),\qquad
 l_{d,\max}:=\max_\alpha l(S^{(\alpha)}),\qquad
 D_{\mathrm{bad}}^{(d)}:=\max_\alpha D_{\mathrm{bad}}(S^{(\alpha)})
\]
works uniformly on all of $S^{(0)}$: since $E=\varpi_Y^*(D|_Y)$ is already globally generated
on $\widetilde Y$, adding any nonnegative multiple $(M-M_0)E$ preserves both very ampleness
(for $d_{0,d}E=d_0(S^{(\alpha)})E+(d_{0,d}-d_0(S^{(\alpha)}))E$) and global generation
(for $\II_Y(l_{d,\max}E)=\II_Y(l(S^{(\alpha)})E)\otimes\OO_{\widetilde Y}((l_{d,\max}-l(S^{(\alpha)}))E)$).

Fix an irreducible component $S_0\subseteq S$ with generic point $\eta_0$, pass as above to the
nonempty open subset $S_0^\circ\subseteq S_0$ disjoint from all other irreducible components of
$S$, and let $\YY_{S_0^\circ}\subset A\times S_0^\circ$ be the reduced universal incidence
subscheme over $S_0^\circ$ (whose reduced fibre over every closed point $s\in S_0^\circ$
satisfies $(\YY_s)_{\mathrm{red}}=Y_s$).
\emph{Step 1 (Fibrewise simultaneous normalization).}
Because $S_0^\circ$ is integral of finite type over $\CC$ (characteristic zero), $\YY_{S_0^\circ}$
is reduced, and every closed fibre is an irreducible $d$-fold of Chow multiplicity~$1$, the
generic fibre $\YY_{\eta_0}$ is geometrically integral of dimension~$d$. By generic flatness
and openness of geometric integrality in flat proper morphisms \cite[Th\'eor\`eme~12.2.4]{EGAIV3}
(cf.\ \cite[Definition~11 and Lemma~21]{Kollar}), shrink $S_0^\circ$ to a nonempty smooth affine open
$S_1\subseteq S_0^\circ$ over which $\YY_{S_1}\to S_1$ is flat with geometrically integral
$d$-dimensional scheme-theoretic fibres (so $\YY_s=Y_s$ as schemes for every closed $s\in S_1$).
Because $S_1$ is smooth of finite type over $\CC$, the total space $\YY_{S_1}$ is integral and
excellent, so its normalization $\nu:\widetilde\YY\to\YY_{S_1}$ is a finite birational morphism
with $\widetilde\YY$ integral of dimension $d+\dim S_1$. Over the generic point $\eta_0$ of
$S_1$ (characteristic zero), $\widetilde\YY_{\eta_0}$ is the normalization of the geometrically
integral generic fibre $\YY_{\eta_0}$ and is therefore geometrically normal and integral;
moreover, the coherent cokernel $\mathcal C:=\nu_*\OO_{\widetilde\YY}/\OO_{\YY_{S_1}}$ has
generic fibre $\mathcal C_{\eta_0}$ supported on $\Sing(\YY_{\eta_0})$, of dimension strictly
less than~$d$. By generic flatness and openness of geometric normality in flat projective
families, shrink $S_1$ to a nonempty smooth affine open $S_2\subseteq S_1$ over which:
(1) $\widetilde\YY_{S_2}\to S_2$ is flat with geometrically normal fibres;
(2) $\mathcal C|_{S_2}$ is flat over $S_2$; and
(3) every fibre $\Supp(\mathcal C_s)\subset Y_s$ has dimension $\le d-1$.
For every closed point $s\in S_2$, flatness of $\mathcal C|_{S_2}$ implies that the sequence
$0\to\OO_{\YY_s}\to(\nu_*\OO_{\widetilde\YY})_s\to\mathcal C_s\to0$ remains exact. Because
$\nu$ is finite (hence affine), formation of $\nu_*$ commutes with arbitrary base change, so
$(\nu_*\OO_{\widetilde\YY})_s\cong\nu_{s,*}\OO_{\widetilde\YY_s}$. Since $\dim\Supp(\mathcal C_s)<d$
and $Y_s$ is integral of dimension $d$, the finite morphism $\nu_s:\widetilde\YY_s\to Y_s$ is an
isomorphism over the dense irreducible open $Y_s\setminus\Supp(\mathcal C_s)$. Because
$\widetilde\YY_{S_2}$ is integral of dimension $d+\dim S_2$ and $S_2$ is smooth, every fibre
$\widetilde\YY_s$ is cut out locally by $\dim S_2$ parameters, so every irreducible component
of $\widetilde\YY_s$ has dimension $\ge d$; finiteness of $\nu_s:\widetilde\YY_s\to Y_s$ forces
dimension $\le d$. Hence every irreducible component of $\widetilde\YY_s$ dominates $Y_s$ and
therefore meets the irreducible open set $\nu_s^{-1}(Y_s\setminus\Supp(\mathcal C_s))$, leaving
at most one component; thus $\widetilde\YY_s$ is irreducible (hence integral) and normal, and
$\nu_s:\widetilde\YY_s\to Y_s$ is canonically identified with the exact normalization
$\varpi_{Y_s}:\widetilde Y_s\to Y_s$ (agreeing with Koll\'ar's generic simultaneous
normalization \cite[Definition~11 and Lemma~21]{Kollar}).

\emph{Step 2 (Fibrewise clearing ideal $\II_Y$).}
Fix a basis $\Omega_1,\ldots,\Omega_g$ of $H^0(A,\Omega^1_A)$. Because $\YY_{\eta_0}$ is
smooth at its generic point in characteristic zero and $\Omega^1_A$ is globally generated by
$\Omega_1,\ldots,\Omega_g$, there exists a $d$-element subset $I=\{i_1,\ldots,i_d\}$ such that
the pullback $\omega_I:=\nu^*\mathrm{pr}_A^*(\Omega_{i_1}\wedge\cdots\wedge\Omega_{i_d})$ is
nonzero at the generic point of $\widetilde\YY_{\eta_0}$. Let
$U^{\mathrm{sm}}:=\widetilde\YY_{S_2}\setminus\Sing(\widetilde\YY_{S_2}/S_2)$ be the relative
smooth locus over $S_2$. Because the smooth morphism $U^{\mathrm{sm}}\to S_2$ is flat and
locally of finite presentation, it is universally open; hence the image of the nonempty
Zariski-open nonvanishing locus $\{x\in U^{\mathrm{sm}}:\omega_I(x)\ne0\}$ is a nonempty
Zariski-open subset of $S_2$ containing $\eta_0$. Shrink $S_2$ to a nonempty affine open
$S_3\subseteq S_2$ contained in this image, so that $\omega_I$ does not vanish identically on
any fibre $U^{\mathrm{sm}}_s=\widetilde Y_{s,\mathrm{sm}}$ ($s\in S_3$). On $U^{\mathrm{sm}}|_{S_3}$,
the top relative form $\omega_I$ is a section of the relative canonical line bundle
$\omega_{U^{\mathrm{sm}}/S_3}$ that is nonzero on every fibre, so its zero scheme
$\mathcal D^{\mathrm{sm}}\subset U^{\mathrm{sm}}|_{S_3}$ is an effective relative Cartier
divisor, flat over $S_3$, whose fibre $\mathcal D^{\mathrm{sm}}_s$ is precisely the Cartier
zero divisor $\Delta_{\mathrm{ram},s}|_{\widetilde Y_{s,\mathrm{sm}}}$.

Let $\overline{\mathcal D}\subset\widetilde\YY_{S_3}$ denote the scheme-theoretic closure of
$\mathcal D^{\mathrm{sm}}$ in $\widetilde\YY_{S_3}$, defined by a coherent ideal sheaf
$\II_{\mathrm{rel}}\subset\OO_{\widetilde\YY_{S_3}}$. By generic flatness, shrink $S_3$ to a
nonempty affine open $S_4\subseteq S_3$ over which the quotient
$\OO_{\overline{\mathcal D}}=\OO_{\widetilde\YY_{S_4}}/\II_{\mathrm{rel}}$ is flat over
$S_4$. For every closed point $s\in S_4$, flatness gives
$\Tor_1^{\OO_{S_4}}(\OO_{\overline{\mathcal D}},k(s))=0$, so tensoring
$0\to\II_{\mathrm{rel}}\to\OO_{\widetilde\YY_{S_4}}\to\OO_{\overline{\mathcal D}}\to0$ with
$k(s)$ yields an injection
$\II_{Y_s}:=\II_{\mathrm{rel}}\otimes_{\OO_{S_4}}k(s)\hookrightarrow\OO_{\widetilde Y_s}$.
Over the open subset $\widetilde Y_{s,\mathrm{sm}}=U^{\mathrm{sm}}_s$, one has
$\overline{\mathcal D}\cap U^{\mathrm{sm}}=\mathcal D^{\mathrm{sm}}$, hence
$\II_{Y_s}|_{\widetilde Y_{s,\mathrm{sm}}}=\OO_{\widetilde Y_{s,\mathrm{sm}}}(-\Delta_{\mathrm{ram},s}|_{\widetilde Y_{s,\mathrm{sm}}})$
as ideal sheaves. Because $\widetilde Y_s$ is normal, $\Sing(\widetilde Y_s)$ has codimension
at least $2$ in $\widetilde Y_s$, so every height-one prime $v$ of $\widetilde Y_s$ lies in
$\widetilde Y_{s,\mathrm{sm}}$. Consequently every local section $f\in\II_{Y_s}$ satisfies
$\ord_v(f)\ge\ord_v(\Delta_{\mathrm{ram},s})$ at every height-one prime $v$, which proves the
global divisorial containment $\II_{Y_s}\subseteq\OO_{\widetilde Y_s}(-\Delta_{\mathrm{ram},s})$.

\emph{Step 3 (Relative very ampleness and global generation).}
Let $\pi_4:\widetilde\YY_{S_4}\to S_4$ be the structure morphism and $\EE:=\nu^*\mathrm{pr}_A^*D$.
Since $\nu$ is finite and $D$ is ample on $A$, $\EE$ is $\pi_4$-ample over the affine
Noetherian base $S_4$. By relative Serre generation
\cite[Theorem~II.7.6 and Proposition~II.7.10]{Hartshorne}, there exist integers
$d_0(S_4)\ge1$ and $l(S_4)\ge1$ such that $d_0(S_4)\EE$ is $\pi_4$-very ample and
$\pi_{4,*}(\II_{\mathrm{rel}}(l(S_4)\EE))\otimes_{\OO_{S_4}}\OO_{\widetilde\YY_{S_4}}\twoheadrightarrow\II_{\mathrm{rel}}(l(S_4)\EE)$
is surjective. Restricting to any closed fibre $s\in S_4$, right exactness of $-\otimes_{\OO_{S_4}}k(s)$
yields that $d_0(S_4)E_s$ is very ample on $\widetilde Y_s$ and that
$\II_{Y_s}(l(S_4)E_s)$ is generated by global sections on $\widetilde Y_s$.

\emph{Step 4 (Uniform bad-locus degree bound in all dimensions $0\le r<d$).}
Define the closed subset
$\mathcal B:=\Sing(\widetilde\YY_{S_4}/S_4)\cup\overline{\mathcal D}\subset\widetilde\YY_{S_4}$.
For every closed point $s\in S_4$, the fibre of $\Sing(\widetilde\YY_{S_4}/S_4)$ is precisely
$\Sing(\widetilde Y_s)$, and because $\overline{\mathcal D}\cap U^{\mathrm{sm}}=\mathcal D^{\mathrm{sm}}$,
every point of $\overline{\mathcal D}_s$ lying outside $\Sing(\widetilde Y_s)$ belongs to
$\Supp(\Delta_{\mathrm{ram},s})\cap\widetilde Y_{s,\mathrm{sm}}$, while conversely
$\Supp(\Delta_{\mathrm{ram},s})\subseteq\overline{\mathcal D}_s\cup\Sing(\widetilde Y_s)$.
Hence the set-theoretic fibre $\mathcal B_s$ equals
$\Sing(\widetilde Y_s)\cup\Supp(\Delta_{\mathrm{ram},s})$ identically for every $s\in S_4$.
Let $\mathcal W\subset A\times S_4$ be the reduced image of $\mathcal B$ under the finite
(hence proper) morphism $\widetilde\YY_{S_4}\to A\times S_4$. Because proper morphisms commute
with set-theoretic fibres (distinct from scheme-theoretic base change), the set-theoretic fibre
$\mathcal W_s\subset A$ equals
$B_{Y_s}=\varpi_{Y_s}(\Sing(\widetilde Y_s)\cup\Supp(\Delta_{\mathrm{ram},s}))$ for every
$s\in S_4$. Viewing $\mathcal W\subset A\times S_4\hookrightarrow\PP^{N_s}\times S_4$ over the
affine Noetherian base $S_4$, the homogeneous ideal of $\mathcal W$ in
$\OO(S_4)[Z_0,\ldots,Z_{N_s}]$ is generated by finitely many homogeneous polynomials of degrees
at most some uniform integer $\delta_{\mathcal W}\ge1$. On every fibre $s\in S_4$, multiplying
each specialized generator of degree $\delta'\le\delta_{\mathcal W}$ by all monomials of degree
$\delta_{\mathcal W}-\delta'$ produces a finite-dimensional linear system
$V_s\subseteq H^0(\PP^{N_s},\OO(\delta_{\mathcal W}))$ whose base locus on $A$ is set-theoretically
$\mathcal W_s$. For each irreducible component $Z\subseteq\mathcal W_s$ of dimension $r$
($0\le r<d$), since $V_s$ is base-point-free on $A\setminus\mathcal W_s$, choosing
$H_1,\ldots,H_{g-r}\in|V_s|$ inductively as general divisors cuts every irreducible component
of $(A\cap H_1\cap\cdots\cap H_k)\setminus\mathcal W_s$ properly, so
$(A\cap H_1\cap\cdots\cap H_{g-r})\setminus\mathcal W_s$ has dimension at most~$r$; hence no
irreducible component of $A\cap H_1\cap\cdots\cap H_{g-r}$ of dimension $>r$ can contain $Z$,
and $Z$ is an irreducible component of $A\cap H_1\cap\cdots\cap H_{g-r}$. By the generalized
B\'ezout inequality \cite[Example~8.4.6]{Fulton},
$\deg_D(Z)\le D^g\,\delta_{\mathcal W}^{\,g-r}\le D_{\mathrm{bad}}(S_4):=\max(1,D^g\,\delta_{\mathcal W}^{\,g})$,
uniformly over all $s\in S_4$ and all irreducible components $Z\subseteq\mathcal W_s$.
Noetherian induction completes the proof.
\end{proof}

\begin{lemma}[Pole clearing for a commuting frame]\label{lem:frame}
Keep the standing hypotheses of Definition~\ref{def:ambient} (in particular $P_0\in A^\circ=A\setminus\Supp(L)$,
$\eta_{\mathrm{target}}$ closed on $A^\circ$ with poles bounded by $2L$, $v_i=w_i/\theta$, and
$T_i=\lfloor F_0 w_i/v_0\rfloor+1$). Let $Y\subseteq A$ be an integral subvariety of dimension
$d$ ($1\le d\le g$) through $P_0$ (so $\varpi_Y^{-1}(P_0)\cap\Supp E=\varnothing$), with
$\deg_D(Y)\le d_{d,\max}$ (the ceiling $d_{\max}=d_{d,\max}$ supplied to Lemma~\ref{lem:chow}).
Set $l:=l_{d,\max}$ (with $l_{g,\max}:=0$, $\widetilde Y=A$, $\Delta_{\mathrm{ram}}=0$, and
$\phi_{\mathrm{cl}}:=1$ when $d=g$). For $1\le d<g$, choose any nonzero section
$\phi_{\mathrm{cl}}\in H^0(\widetilde Y,\II_Y(lE))$, viewed as a rational function on
$\widetilde Y$ via trivialization by $\varpi_Y^*s_0$. On the smooth open
$\widetilde Y_{\mathrm{sm}}\setminus(\Supp E\cup\Supp\Delta_{\mathrm{ram}})$, let
$V_1,\ldots,V_d$ be the dual commuting vector fields to the $d$ pulled-back invariant $1$-forms
$\varpi_Y^*\Omega_{i_1},\ldots,\varpi_Y^*\Omega_{i_d}$ of Lemma~\ref{lem:chow}(ii), and define
on $(\widetilde Y_{\mathrm{sm}}\setminus(\Supp E\cup\Supp\Delta_{\mathrm{ram}}))\times\AAsp^m$
\[
 D_{0a}^{(Y)}:=V_a+(\varpi_Y^*\eta_{\mathrm{target}})(V_a)\sum_{i=1}^m\partial_{X_i},
 \qquad \widetilde D_{0a}:=\phi_{\mathrm{cl}} D_{0a}^{(Y)}\qquad(1\le a\le d).
\]
Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item The vector fields $D_{01}^{(Y)},\ldots,D_{0d}^{(Y)},\partial_{X_1},\ldots,\partial_{X_m}$
        pairwise commute on $(\widetilde Y_{\mathrm{sm}}\setminus(\Supp E\cup\Supp\Delta_{\mathrm{ram}}))\times\AAsp^m$,
        and each cleared derivation $\widetilde D_{0a}$ extends to a regular algebraic derivation
        on $(\widetilde Y\setminus\Supp E)\times\AAsp^m$ (including across $\Sing(\widetilde Y)$).
  \item Define $h_{\mathbf 0}F:=F$ and, for $\mathbf u\in\NN^d$ with $n=|\mathbf u|>0$,
        $h_{\mathbf u}F:=\phi_{\mathrm{cl}}^{2n-1}(D_0^{(Y)})^{\mathbf u}F$.
        If $w_i>\max((l+1)w_0,\theta v_0)$ for every $1\le i\le m$ and $F_0\theta\ge2$, then
        for every $F\in V_N^{(\widetilde Y)}$ and every $(\mathbf u,\mathbf b)\in\NN^d\times\NN^m$
        with $n=|\mathbf u|$, one has
        $h_{\mathbf u}\partial_X^{\mathbf b}F\in V_{N+n(2l+1)w_0}^{(\widetilde Y)}$, and at
        every lifted centre $(Q,c_j)$ ($Q\in\varpi_Y^{-1}(P_0)$) the operator
        $h_{\mathbf u}\partial_X^{\mathbf b}$ lowers the pulled-back weighted jet order by at
        most $nv_0+v\cdot\mathbf b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Write $\omega_a:=\varpi_Y^*\Omega_{i_a}$ ($1\le a\le d$). Since each $\omega_a$ is closed
($d\omega_a=0$) and $\omega_a(V_b)=\delta_{ab}$, Cartan's formula gives
$0=d\omega_c(V_a,V_b)=V_a(\delta_{cb})-V_b(\delta_{ca})-\omega_c([V_a,V_b])=-\omega_c([V_a,V_b])$,
hence $[V_a,V_b]=0$. Setting $\gamma_a:=(\varpi_Y^*\eta_{\mathrm{target}})(V_a)$, closedness
of $\varpi_Y^*\eta_{\mathrm{target}}$ similarly gives
$0=d(\varpi_Y^*\eta_{\mathrm{target}})(V_a,V_b)=V_a(\gamma_b)-V_b(\gamma_a)$. Since the
$\gamma_a$ are independent of $X_1,\ldots,X_m$, the fields $D_{0a}^{(Y)}$ and $\partial_{X_i}$
pairwise commute.

To verify regularity of $\widetilde D_{0a}$ off $\Supp E$, take any height-one prime $v$ of
$\widetilde Y$ and set $r:=\ord_v(\Delta_{\mathrm{ram}})\ge0$ and
$t:=\ord_v(\varpi_Y^*L)\ge0$ (so $\ord_v(E)=3t$). Because $\widetilde Y$ is normal, $v$ lies
in $\widetilde Y_{\mathrm{sm}}$; in regular local coordinates at $v$, the matrix representing
$(\omega_1,\ldots,\omega_d)$ has regular entries and determinant of valuation $r$, so Cramer's
rule gives $\ord_v(V_a)\ge -r$ (meaning $V_a(\OO_{\widetilde Y,v})\subseteq\mathfrak m_v^{-r}$).
By hypothesis $f^2\eta_{\mathrm{target}}$ is regular for a local equation $f$ of $L$, so
$\varpi_Y^*\eta_{\mathrm{target}}$ has pole order at most $2t$ at $v$ (regardless of tangency
or multiplicity of $Y$ along $L$), whence $\ord_v(\gamma_a)\ge -r-2t$. Since
$\phi_{\mathrm{cl}}\in H^0(\widetilde Y,\II_Y(lE))$ and
$\II_Y\subseteq\OO_{\widetilde Y}(-\Delta_{\mathrm{ram}})$, its valuation as a rational
function satisfies $\ord_v(\phi_{\mathrm{cl}})\ge r-3lt$. Thus
$\ord_v(\phi_{\mathrm{cl}} V_a)\ge -3lt=-\ord_v(lE)$ and
$\ord_v(\phi_{\mathrm{cl}}\gamma_a)\ge -3lt-2t\ge -3(l+1)t=-\ord_v((l+1)E)$.
In particular, at every height-one prime $v$ of $\widetilde Y\setminus\Supp E$ ($t=0$), both
$\phi_{\mathrm{cl}}V_a$ and $\phi_{\mathrm{cl}}\gamma_a$ are regular. Since every normal
Noetherian local ring $R=\OO_{\widetilde Y,x}$ satisfies $R=\bigcap_{\operatorname{ht}v=1} R_v$
(Hartogs's algebraic extension lemma), $\widetilde D_{0a}$ maps $R[X_1,\ldots,X_m]$ into itself
at every point $x\in\widetilde Y\setminus\Supp E$, including points of $\Sing(\widetilde Y)$.

(ii) For any $k\ge0$ and any section $c\in H^0(\widetilde Y,kE)$, differentiating $c$ along
$\phi_{\mathrm{cl}}V_a$ adds at most $1$ to its pole order along $\Supp E$ (at any prime $v$
with $t=\ord_v(\varpi_Y^*L)>0$, $\ord_v(V_a(c))\ge -r-3kt-1\ge -r-3kt-3t$, since $t\ge1$) plus
the pole order $lE$ of $\phi_{\mathrm{cl}}V_a$, giving a section of $(k+l+1)E$, which
increases base degree by at most $(l+1)w_0$. Applying $\phi_{\mathrm{cl}}\gamma_a\partial_{X_i}$
to $c X^{\mathbf b}$ ($b_i\ge1$) produces a coefficient in $H^0(\widetilde Y,(k+l+1)E)$ while
lowering the additive weight by $w_i$, for a net weighted-degree change of
$(l+1)w_0-w_i<0$ (by $w_i>(l+1)w_0$). Hence $\widetilde D_{0a}$ increases weighted degree by at
most $(l+1)w_0$, and in particular $\widetilde D_{0a}(\phi_{\mathrm{cl}})\in H^0(\widetilde Y,(2l+1)E)$.
For $n=|\mathbf u|\ge1$, applying the product rule to
$h_{\mathbf u+\mathbf e_a}F=\phi_{\mathrm{cl}}^{2n+1}D_{0a}^{(Y)}(\phi_{\mathrm{cl}}^{-(2n-1)}h_{\mathbf u}F)$
gives the exact recurrence
\[
 h_{\mathbf u+\mathbf e_a}F
 =\phi_{\mathrm{cl}}\,\widetilde D_{0a}(h_{\mathbf u}F)
 -(2n-1)(\widetilde D_{0a}\phi_{\mathrm{cl}})\,h_{\mathbf u}F.
\]
The first term increases weighted degree by at most $lw_0+(l+1)w_0=(2l+1)w_0$ over
$h_{\mathbf u}F$, and the second also adds at most $(2l+1)w_0$; for $n=0$,
$h_{\mathbf e_a}F=\widetilde D_{0a}F$ adds at most $(l+1)w_0\le(2l+1)w_0$. Since
$\partial_{X_i}$ lowers weighted degree by $w_i>0$, induction on $n=|\mathbf u|$ proves
$h_{\mathbf u}\partial_X^{\mathbf b}F\in V_{N+n(2l+1)w_0}^{(\widetilde Y)}$.

For the jet-order bound at any lifted centre $(Q,c_j)$ ($Q\in\varpi_Y^{-1}(P_0)$), let
$\mathfrak a_Q:=\mathfrak m_{A,P_0}\OO_{\widetilde Y,Q}$. The pulled-back jet filtration of
order $M$ at $(Q,c_j)$ is spanned in $\widehat{\OO}_{\widetilde Y,Q}[X_1,\ldots,X_m]$ by
monomials in $\mathfrak a_Q^{\lceil(M-v\cdot\mathbf b')/v_0\rceil}(U'_j)^{\mathbf b'}$.
Since $\widetilde D_{0a}$ is regular at $Q$ (as $Q\in\varpi_Y^{-1}(P_0)\subset\widetilde Y\setminus\Supp E$),
Leibniz gives $\widetilde D_{0a}(\mathfrak a_Q^k)\subseteq\mathfrak a_Q^{k-1}$ for all $k\ge1$
(dropping weight by at most $v_0$). On $U'_{ji}=X_i-c_{ji}-G_i(\mathbf e)$, because
$D_{0a}^{(Y)}(X_i-G^{\mathrm{full}})=0$ for the single formal primitive $G^{\mathrm{full}}\in\CC[[\mathbf e]]$
of the closed regular $1$-form $\eta_{\mathrm{target}}$ at $P_0$ (of which each $G_i$ is the
total-degree $<T_i$ truncation), continuity of the regular derivation $\widetilde D_{0a}$ on
$\widehat{\OO}_{\widetilde Y,Q}$ gives
$\widetilde D_{0a}(U'_{ji})=\phi_{\mathrm{cl}}V_a(G^{\mathrm{full}}-G_i)\in\mathfrak a_Q^{T_i-1}$.
Writing $x_i:=w_i/(\theta v_0)>1$, the hypotheses $F_0\theta\ge2$ and
$T_i=\lfloor F_0 w_i/v_0\rfloor+1>F_0\theta x_i\ge 2x_i$ give
$(T_i-1)v_0>(2x_i-1)v_0>x_i v_0=v_i>v_i-v_0$, so $\widetilde D_{0a}(U'_{ji})$ has jet weight
strictly exceeding $v_i-v_0$. Thus $\widetilde D_{0a}$ lowers jet weight by at most $v_0$, and
multiplication by regular functions $\phi_{\mathrm{cl}}$ or $\widetilde D_{0a}\phi_{\mathrm{cl}}$
never lowers jet weight (even if $\phi_{\mathrm{cl}}(Q)=0$). The recurrence and induction on
$n=|\mathbf u|$ (together with $\partial_{X_i}U'_{ji}=1$ lowering jet weight by $v_i$) prove
the jet-order bound.
\end{proof}

Before stating the slice estimate, the notion of a coordinate normal basis is made precise.
Let $Z'\subset\widetilde Y^\circ\times\AAsp^m$ be an irreducible closed subvariety of
codimension $r$ ($1\le r\le d+m$), and let $p=(p_{\widetilde Y},p_X)\in Z'_{\mathrm{sm}}$ be a
smooth point with $p_{\widetilde Y}\in\widetilde Y_{\mathrm{sm}}$. Let
$\mathrm{pr}_N:T_p(\widetilde Y\times\AAsp^m)\twoheadrightarrow N_{Z',p}:=T_p(\widetilde Y\times\AAsp^m)/T_p Z'$
be the normal projection, and put
$V_{\mathrm{base}}:=\mathrm{pr}_N(T_{p_{\widetilde Y}}\widetilde Y)$ and
$V_{\mathrm{add}}:=\operatorname{span}\{\mathrm{pr}_N(\partial_{X_j}):1\le j\le m\}$ inside
$N_{Z',p}$, so that $V_{\mathrm{base}}+V_{\mathrm{add}}=N_{Z',p}$.

\begin{definition}[Coordinate normal basis and frame normal basis]\label{def:normal-bases}
At $p\in Z'_{\mathrm{sm}}$ with $p_{\widetilde Y}\in\widetilde Y_{\mathrm{sm}}$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item A \emph{coordinate normal basis} $\mathcal A$ at $p$ consists of a subset
        $\mathcal A_{\mathrm{add}}\subseteq\{1,\ldots,m\}$ of size $r-a$ (with
        $0\le a\le\min(d,r)$) together with $a$ base directions (each assigned subscript~$0$
        and weight $w_0$) such that $\{\mathrm{pr}_N(\partial_{X_j}):j\in\mathcal A_{\mathrm{add}}\}$
        is linearly independent in $N_{Z',p}$ and its span $W_{\mathrm{add}}$ satisfies
        $W_{\mathrm{add}}\oplus\mathrm{pr}_N(S_0)=N_{Z',p}$ for some $a$-dimensional subspace
        $S_0\subseteq T_{p_{\widetilde Y}}\widetilde Y$ (equivalently,
        $\dim(V_{\mathrm{base}}+W_{\mathrm{add}})=r$ and $\dim W_{\mathrm{add}}=r-a$).
  \item When $p_{\widetilde Y}\notin\Supp\Delta_{\mathrm{ram}}$, a \emph{frame normal basis}
        $\mathcal B$ at $p$ is an $r$-element subset of the uncleared commuting frame
        $\mathcal F_{\mathrm{frame}}:=\{D_{01}^{(Y)},\ldots,D_{0d}^{(Y)},\partial_{X_1},\ldots,\partial_{X_m}\}$
        whose image under $\mathrm{pr}_N$ is a basis of $N_{Z',p}$ (each $D_{0a}^{(Y)}$
        having subscript~$0$ and weight $v_0$, and each $\partial_{X_j}$ having weight $v_j$).
\end{enumerate}
\end{definition}

Note that if some additive direction is non-tangent to $Z'$ at $p$, and $i\in\{1,\ldots,m\}$
is any index with $\mathrm{pr}_N(\partial_{X_i})\ne0$, then a coordinate normal basis
$\mathcal A$ with $i\in\mathcal A_{\mathrm{add}}$ always exists: extend the nonzero vector
$\mathrm{pr}_N(\partial_{X_i})$ to a basis $\{\mathrm{pr}_N(\partial_{X_j}):j\in\mathcal A_{\mathrm{add}}\}$
of $V_{\mathrm{add}}$, and set $a:=r-\dim V_{\mathrm{add}}$. Since
$V_{\mathrm{base}}+V_{\mathrm{add}}=N_{Z',p}$, the composition
$T_{p_{\widetilde Y}}\widetilde Y\twoheadrightarrow V_{\mathrm{base}}\twoheadrightarrow N_{Z',p}/V_{\mathrm{add}}$
is surjective onto an $a$-dimensional space, so $0\le a\le\min(d,r)$ and the Grassmannian open
set of $a$-planes $S_0\subset T_{p_{\widetilde Y}}\widetilde Y$ mapping isomorphically onto
$N_{Z',p}/V_{\mathrm{add}}$ is nonempty.

\begin{lemma}[Transverse complete-intersection slice and degree estimates]\label{lem:slice}
Keep the notation of Lemma~\ref{lem:frame}, with $1\le d\le g$, $d_Y:=E^d$, and $d_{0,d}$ from
Lemma~\ref{lem:chow} (with $d_{0,g}:=1$). Fix $\Delta>0$, $N'>0$, an integer $t\ge0$, and
$F\in V_N^{(\widetilde Y)}$. Let $\FF_t\subset V_{N'}^{(\widetilde Y)}$ be the linear span of
all $h_{\mathbf u}\partial_X^{\mathbf b}F$ of jet cost $v_0|\mathbf u|+v\cdot\mathbf b\le t\Delta$
(assuming all such derivatives lie in $V_{N'}^{(\widetilde Y)}$). Suppose $Z'$ is an irreducible
component of codimension $r$ ($1\le r\le d+m$) common to $V(\FF_t)$ and $V(\FF_{t+1})$ inside
$\widetilde Y^\circ\times\AAsp^m$, whose projection to $\widetilde Y$ meets the good open set
$\widetilde Y_{\mathrm{good}}:=\widetilde Y_{\mathrm{sm}}\setminus(\Supp E\cup\Supp\Delta_{\mathrm{ram}}\cup\{\phi_{\mathrm{cl}}=0\})$.
Let $U_{\mathrm{gen}}\subset Z'_{\mathrm{sm}}$ be the nonempty Zariski-open locus of smooth
points of $Z'$ projecting into $\widetilde Y_{\mathrm{good}}$ and avoiding every other
irreducible component of $V(\FF_t)$ and $V(\FF_{t+1})$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item At every point $p\in U_{\mathrm{gen}}$, for every coordinate normal basis $\mathcal A$
        with $a$ base directions and every frame normal basis $\mathcal B$ at $p$,
        \[
         \prod_{j\in\mathcal A}w_j
         \le \frac{2(r!)^2 d_{0,d}^{\,d-a} d_Y}{a!(\Delta/N')^r}
               \prod_{j\in\mathcal B}v_j.
        \]
  \item If $Z'=(W'\setminus\Supp E)\times\AAsp^m$ for an irreducible projective subvariety
        $W'\subset\widetilde Y$ of codimension $c'$ ($1\le c'\le d$) meeting
        $\widetilde Y_{\mathrm{good}}$, then
        \[
         \deg_E(W')\le (c')!\left(\frac{N'v_0}{\Delta w_0}\right)^{c'} d_Y.
        \]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1 (Lower bound via cleared-section Leibniz expansion and commuting flows).}
Let $G=h_{\mathbf u}\partial_X^{\mathbf b}F=\phi_{\mathrm{cl}}^{\varepsilon(\mathbf u)}(D_0^{(Y)})^{\mathbf u}\partial_X^{\mathbf b}F\in\FF_t$
be any generator, where $\varepsilon(\mathbf u):=\max(0,2|\mathbf u|-1)$ and
$v_0|\mathbf u|+v\cdot\mathbf b\le t\Delta$. Let $(D_0^{(Y)})^{\mathbf u'}\partial_X^{\mathbf b'}$
be any uncleared commuting-frame operator of cost $v_0|\mathbf u'|+v\cdot\mathbf b'<\Delta$.
Because $\partial_{X_i}(\phi_{\mathrm{cl}})=0$ and the fields $D_{0a}^{(Y)},\partial_{X_i}$
pairwise commute on $U_{\mathrm{gen}}$ (Lemma~\ref{lem:frame}(i)), the multivariable Leibniz
rule gives on $U_{\mathrm{gen}}$:
\[
 (D_0^{(Y)})^{\mathbf u'}\partial_X^{\mathbf b'} G
 =\sum_{\mathbf 0\le\mathbf u''\le\mathbf u'}\binom{\mathbf u'}{\mathbf u''}
  \bigl((D_0^{(Y)})^{\mathbf u'-\mathbf u''}\phi_{\mathrm{cl}}^{\varepsilon(\mathbf u)}\bigr)
  \phi_{\mathrm{cl}}^{-\varepsilon(\mathbf u+\mathbf u'')}
  \cdot h_{\mathbf u+\mathbf u''}\partial_X^{\mathbf b+\mathbf b'}F.
\]
On $U_{\mathrm{gen}}$, $\phi_{\mathrm{cl}}$ is a unit and every $D_{0a}^{(Y)}$ is regular, so
every prefactor is regular on $U_{\mathrm{gen}}$. For every summand $\mathbf u''\le\mathbf u'$,
the jet cost satisfies
$v_0|\mathbf u+\mathbf u''|+v\cdot(\mathbf b+\mathbf b')\le t\Delta+(v_0|\mathbf u'|+v\cdot\mathbf b')<(t+1)\Delta$,
whence $h_{\mathbf u+\mathbf u''}\partial_X^{\mathbf b+\mathbf b'}F\in\FF_{t+1}$ vanishes
identically on $Z'\cap U_{\mathrm{gen}}$. Consequently, every uncleared frame derivative of
cost $<\Delta$ of every $G\in\FF_t$ vanishes identically on $Z'\cap U_{\mathrm{gen}}$.

Now fix $p\in U_{\mathrm{gen}}$ and write $\mathcal B=\{B_1,\ldots,B_r\}\subset\mathcal F_{\mathrm{frame}}$
with weights $(v_{b_1},\ldots,v_{b_r})$. Choose local holomorphic coordinates
$z=(z_1,\ldots,z_{d+m-r})$ on $Z'$ centred at $p$, and define the local holomorphic flow map
$\Psi(z,y_1,\ldots,y_r):=(\exp(y_1 B_1)\circ\cdots\circ\exp(y_r B_r))(z)$ on a small polydisk
around $(0,0)$. Since $[B_j,B_k]=0$, the flows commute and $\Psi_*(\partial_{y_j})=B_j$
identically on the polydisk. At $(0,0)$, $d\Psi$ maps $T_0 Z'\oplus\CC^r$ isomorphically onto
$T_p Z'\oplus\operatorname{span}(\mathcal B)=T_p(\widetilde Y\times\AAsp^m)$. By the
holomorphic inverse function theorem, $(z,\mathbf y)$ are local holomorphic coordinates near
$p$ with $Z'=\{\mathbf y=0\}$ and $B_j=\partial_{y_j}$. Every Taylor coefficient
$\frac{1}{\mathbf k!}\partial_{\mathbf y}^{\mathbf k} G(z,0)$ of $\mathbf y$-weight
$\sum_{j=1}^r v_{b_j} k_j<\Delta$ therefore vanishes identically in $z$. Hence every
$G\in\FF_t$ lies in the ideal $\mathfrak J_{\mathbf y,\ge\Delta}\subset\OO_{\widetilde Y\times\AAsp^m,p}^{\mathrm{an}}$
generated by all monomials $\mathbf y^{\mathbf k}$ with $\sum_{j=1}^r v_{b_j}k_j\ge\Delta$.

\emph{Step 2 (Transverse slice and regular sequence).}
Let $\mathcal A$ be a coordinate normal basis at $p$ with $a$ base directions and additive set
$\mathcal A_{\mathrm{add}}$ ($|\mathcal A_{\mathrm{add}}|=r-a$). Because $d_{0,d}E$ is very
ample on $\widetilde Y$ and $p_{\widetilde Y}$ is a smooth point of $\widetilde Y$, the
divisors in $|d_{0,d}E|$ passing through $p_{\widetilde Y}$ realize every hyperplane in
$T_{p_{\widetilde Y}}\widetilde Y$. By Bertini's theorem and the nonempty Zariski-open
transversality condition in $\Gr(a,T_{p_{\widetilde Y}}\widetilde Y)$, successively cutting
$\widetilde Y$ by $d-a$ general effective Cartier divisors $H_1,\ldots,H_{d-a}\in|d_{0,d}E|$
passing through $p_{\widetilde Y}$ yields a projective subscheme
$\overline S:=H_1\cap\cdots\cap H_{d-a}\subset\widetilde Y$ of pure dimension $a$ with
fundamental cycle $[\overline S]=(d_{0,d}E)^{d-a}\cap[\widetilde Y]$ (regular and smooth at
$p_{\widetilde Y}$, without assuming $\overline S$ is globally Cohen--Macaulay), degree
$\deg_E(\overline S)=d_{0,d}^{\,d-a}d_Y$, and
$\mathrm{pr}_N(T_{p_{\widetilde Y}}\overline S)\oplus\operatorname{span}\{\mathrm{pr}_N(\partial_{X_j}):j\in\mathcal A_{\mathrm{add}}\}=N_{Z',p}$.
Define the affine slice
$\Sigma_{\mathrm{sl}}:=(\overline S\setminus\Supp E)\times\{X_k=X_k(p):k\notin\mathcal A_{\mathrm{add}}\}\subset\widetilde Y^\circ\times\AAsp^m$.
Then $\Sigma_{\mathrm{sl}}$ has pure dimension $r$, is smooth at $p$, and meets $Z'$
transversely at $p$. Since $p\in U_{\mathrm{gen}}$ avoids all irreducible components of
$V(\FF_t)$ other than $Z'$, the set-theoretic intersection $V(\FF_t)\cap\Sigma_{\mathrm{sl}}$
is isolated at $\{p\}$ in a Zariski neighborhood of $p$. In the local holomorphic coordinates
$(z,\mathbf y)$, transversality writes $\Sigma_{\mathrm{sl}}$ as a holomorphic graph
$z=z(\mathbf y)$ with $z(0)=0$, so $\mathbf y$ restricts to formal/holomorphic local coordinates
on $\Sigma_{\mathrm{sl}}$ at $p$ identifying the completion
$\widehat\OO_{\Sigma_{\mathrm{sl}},p}\simeq\CC[[y_1,\ldots,y_r]]$, and
$I_p\widehat\OO_{\Sigma_{\mathrm{sl}},p}\subseteq\mathfrak J_{\mathbf y,\ge\Delta}$, where
$I_p:=(\FF_t|_{\Sigma_{\mathrm{sl}}})\subset\OO_{\Sigma_{\mathrm{sl}},p}$ is the algebraic
ideal generated by $\FF_t|_{\Sigma_{\mathrm{sl}}}$. Because $I_p$ has height $r$ in the
$r$-dimensional regular local ring $\OO_{\Sigma_{\mathrm{sl}},p}$, standard prime avoidance
over the infinite field $\CC$ yields $r$ general linear combinations $g_1,\ldots,g_r\in\FF_t$
whose restrictions form a regular sequence generating an $\mathfrak m_p$-primary ideal
$(g_1,\ldots,g_r)\subseteq I_p$ in $\OO_{\Sigma_{\mathrm{sl}},p}$ (with $\{p\}$ an isolated
component of $V(g_1,\ldots,g_r)\cap\Sigma_{\mathrm{sl}}$), hence
$(g_1,\ldots,g_r)\widehat\OO_{\Sigma_{\mathrm{sl}},p}\subseteq I_p\widehat\OO_{\Sigma_{\mathrm{sl}},p}\subseteq\mathfrak J_{\mathbf y,\ge\Delta}$
in $\widehat\OO_{\Sigma_{\mathrm{sl}},p}\simeq\CC[[y_1,\ldots,y_r]]$. Since completion
preserves the length of any Artinian quotient,
\begin{align*}
 \operatorname{length}_{\OO_{\Sigma_{\mathrm{sl}},p}}\bigl(\OO_{\Sigma_{\mathrm{sl}},p}/(g_1,\ldots,g_r)\bigr)
 &=\operatorname{length}_{\widehat\OO_{\Sigma_{\mathrm{sl}},p}}\bigl(\widehat\OO_{\Sigma_{\mathrm{sl}},p}/(g_1,\ldots,g_r)\widehat\OO_{\Sigma_{\mathrm{sl}},p}\bigr)\\
 &\ge \#\Bigl\{\mathbf k\in\NN^r:\sum_{j=1}^r v_{b_j} k_j<\Delta\Bigr\}
 \ge \frac{\Delta^r}{r!\prod_{j\in\mathcal B} v_j},
\end{align*}
where the second inequality holds because the unit cubes $\mathbf k+[0,1)^r$ based at the
lattice points of weight $<\Delta$ cover the positive simplex
$\{\mathbf x\in\RR_{\ge0}^r:\sum_{j=1}^r v_{b_j}x_j<\Delta\}$ of volume
$\Delta^r/(r!\prod_{j\in\mathcal B}v_j)$.

\emph{Step 3 (Upper bound by Fulton positivity on $\overline\Sigma$).}
Compactify the $r-a$ free additive coordinates to
$\overline\Sigma:=\overline S\times\prod_{j\in\mathcal A_{\mathrm{add}}}\PP^1$, a complete
projective scheme of pure dimension~$r$ (possibly reducible or singular away from $p$, and
smooth at $p$). Put $k_{\mathrm{base}}:=\lfloor N'/w_0\rfloor$ and
$m_j:=\lfloor N'/w_j\rfloor$ ($j\in\mathcal A_{\mathrm{add}}$). Note that if $m_j=0$ for some
$j\in\mathcal A_{\mathrm{add}}$, or $k_{\mathrm{base}}=0$ with $a>0$, then every $g\in\FF_t$
is independent of the corresponding variable, making the isolated-zero condition at $p$
impossible (so the hypotheses are vacuous in that degenerate range); we therefore have
$m_j\ge1$ for all $j\in\mathcal A_{\mathrm{add}}$ and $k_{\mathrm{base}}\ge1$ when $a>0$. Every
$g\in\FF_t\subset V_{N'}^{(\widetilde Y)}$ has the form $\sum_{w\cdot\mathbf b\le N'}c_{\mathbf b}X^{\mathbf b}$
with $c_{\mathbf b}\in H^0(\widetilde Y,\lfloor(N'-w\cdot\mathbf b)/w_0\rfloor E)$; multiplying
each $c_{\mathbf b}$ by $(\varpi_Y^*s_0)^{k_{\mathrm{base}}-\lfloor(N'-w\cdot\mathbf b)/w_0\rfloor}$ views
every coefficient in $H^0(\widetilde Y,k_{\mathrm{base}} E)$. Specializing $X_k=X_k(p)$ for
$k\notin\mathcal A_{\mathrm{add}}$ and homogenizing each free coordinate $X_j=U_j/V_j$ to
degree $m_j$ converts $g_1,\ldots,g_r$ into global sections $\widetilde g_1,\ldots,\widetilde g_r$
of the external tensor product
\[
 \MM:=\mathrm{pr}_0^*\OO_{\overline S}(k_{\mathrm{base}} E|_{\overline S})\otimes
      \bigotimes_{j\in\mathcal A_{\mathrm{add}}}\mathrm{pr}_j^*\OO_{\PP^1}(m_j)
\]
on $\overline\Sigma$. Because $E=\varpi_Y^*(3L)$ is globally generated on $\widetilde Y$ and
$k_{\mathrm{base}},m_j\ge0$, each factor of $\MM$ is globally generated, so $\MM$ and the rank-$r$ vector
bundle $\EE_{\MM}:=\MM^{\oplus r}$ are globally generated on $\overline\Sigma$. The section $\mathbf s:=(\widetilde g_1,\ldots,\widetilde g_r)\in H^0(\overline\Sigma,\EE_{\MM})$
defines a graph intersecting the zero section of the total space of $\EE_{\MM}$ (whose normal
bundle $\EE_{\MM}$ is globally generated, requiring no assumption that individual $\widetilde g_i$
define effective Cartier divisors on every component of $\overline\Sigma$) with $\{p\}$ as an
isolated zero-dimensional connected component of $V(\mathbf s)$ (possibly alongside
positive-dimensional connected components away from $p$). Applying Fulton's localized top-Chern
positivity theorem \cite[Theorem~12.2 and Example~12.2.7(a)]{Fulton} componentwise to the
fundamental cycle $[\overline\Sigma]$ of the complete pure $r$-dimensional scheme $\overline\Sigma$,
every connected component of $V(\mathbf s)$ contributes a nonnegative zero-cycle degree to
$\int_{\overline\Sigma}c_r(\EE_{\MM})$, while by \cite[Proposition~7.1(b)]{Fulton} the isolated
regular point $\{p\}$ (lying on a unique irreducible component of $\overline\Sigma$ with
multiplicity~$1$, where $(g_1,\ldots,g_r)$ is a regular sequence in the regular local ring
$\OO_{\overline\Sigma,p}$) contributes its exact local intersection multiplicity
$\operatorname{length}_{\OO_{\overline\Sigma,p}}(\OO_{\overline\Sigma,p}/(g_1,\ldots,g_r))$.
Writing $H_0:=\mathrm{pr}_0^*c_1(E|_{\overline S})$ (with $H_0^{a+1}=0$ and
$\int_{\overline S}H_0^a=\deg_E(\overline S)=d_{0,d}^{\,d-a}d_Y$) and
$F_j:=\mathrm{pr}_j^*c_1(\OO_{\PP^1}(1))$ (with $F_j^2=0$, $\int_{\PP^1}F_j=1$), the
multinomial expansion of $c_r(\EE_{\MM})=c_1(\MM)^r=(k_{\mathrm{base}} H_0+\sum_{j\in\mathcal A_{\mathrm{add}}}m_j F_j)^r$
retains only the term with exponent $a$ on $H_0$ and exponent $1$ on each $F_j$, yielding
\begin{align*}
 \operatorname{length}_{\OO_{\Sigma_{\mathrm{sl}},p}}\bigl(\OO_{\Sigma_{\mathrm{sl}},p}/(g_1,\ldots,g_r)\bigr)
 &\le \int_{\overline\Sigma} c_1(\MM)^r
 =\frac{r!}{a!} k_{\mathrm{base}}^a\,d_{0,d}^{\,d-a}d_Y\prod_{j\in\mathcal A_{\mathrm{add}}} m_j\\
 &\le \frac{r!}{a!} d_{0,d}^{\,d-a} d_Y (N'/w_0)^a\prod_{j\in\mathcal A_{\mathrm{add}}}(N'/w_j).
\end{align*}
Comparing the lower and upper bounds yields (i) (even without the extra safety factor~$2$).

\emph{Step 4 (Product case (ii)).}
Suppose $Z'=(W'\setminus\Supp E)\times\AAsp^m$ with $W'\subset\widetilde Y$ projective of
codimension $c'$ meeting $\widetilde Y_{\mathrm{good}}$. Fix a general constant additive point
$x_0\in\AAsp^m$ and cut $\widetilde Y$ by $d-c'$ general divisors of the very ample system
$|d_{0,d}E|$. By Bertini's theorem, the resulting $c'$-fold $\overline S'\subset\widetilde Y$
meets $W'$ transversely in exactly $M_{W'}:=d_{0,d}^{\,d-c'}\deg_E(W')$ distinct smooth points
$p_1,\ldots,p_{M_{W'}}$, all lying in $\widetilde Y_{\mathrm{good}}$ and such that every
$(p_\nu,x_0)$ belongs to $U_{\mathrm{gen}}$. At each $(p_\nu,x_0)$, the normal space to $Z'$
is spanned by $c'$ horizontal frame fields from $\{D_{01}^{(Y)},\ldots,D_{0d}^{(Y)}\}$ (each
of weight $v_0$), so Step~1 and prime avoidance (picking $c'$ general linear combinations
$g_1,\ldots,g_{c'}\in\FF_t$ simultaneously regular at all $M_{W'}$ points) give local length
at least $(\Delta/v_0)^{c'}/(c')!$ at every $p_\nu$. Applying Fulton's localized positivity theorem componentwise to the complete pure
$c'$-dimensional scheme $\overline S'$
\cite[Proposition~7.1(b), Theorem~12.2, and Example~12.2.7(a)]{Fulton} for the globally
generated bundle $\OO_{\overline S'}(k_{\mathrm{base}} E|_{\overline S'})^{\oplus c'}$ gives
\[
 d_{0,d}^{\,d-c'}\deg_E(W')\cdot\frac{(\Delta/v_0)^{c'}}{(c')!}
 \le \int_{\overline S'} (k_{\mathrm{base}} E|_{\overline S'})^{c'}
 \le d_{0,d}^{\,d-c'}(N'/w_0)^{c'} d_Y.
\]
Cancelling $d_{0,d}^{\,d-c'}>0$ and rearranging yields (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:interp}]
To track every dependency without circularity, the proof is organized into four stages:
(1)~freezing the geometric constants and recursive weight thresholds $W_i$;
(2)~testing integral curves $C\subset A^\circ\times\AAsp^m$ by descending induction on
$d=\dim Y$;
(3)~the vertical base case $d=0$; and
(4)~passing from the curve inequality to jet surjectivity via an ordinary blow-up and Rees
pushdown. Table~\ref{tab:interp-constants} summarizes all constants and their exact dependency
chain.

\medskip
\noindent\textbf{Stage 1: Freezing the geometric constants and thresholds $W_i$.}
Write $\delta:=\delta_{\mathrm{sl}}$ and $q:=q_{\mathrm{sl}}=(1+2\delta)/(1+\delta)$ inside
this proof. Start at top dimension $d=g$ with
$d_{g,\max}:=3^g g!\,\chi(L)$, $l_{g,\max}:=0$, $d_{0,g}:=1$, and $D_{\mathrm{bad}}^{(g)}:=0$.
Descending from $d=g$ down to $d=1$, once $(d_{d,\max},l_{d,\max},d_{0,d},D_{\mathrm{bad}}^{(d)})$
are fixed, define
\begin{align*}
 n_d&:=m+d+1,&
 \delta_d&:=\delta\min\!\left\{1,\frac{v_0}{(2l_{d,\max}+1)w_0}\right\},\\
 \epsilon_d&:=\frac{\delta_d}{(1+\delta)n_d},&
 C_d&:=\max_{\substack{1\le r\le m+d\\ 0\le a\le\min(d,r)}}
       \frac{2(r!)^2 d_{0,d}^{\,d-a} d_{d,\max}}{a!\,\epsilon_d^r}.
\end{align*}
For each lower dimension $1\le d'<g$, define $d_{d',\max}$ as the ceiling of the maximum over
all $d\in\{d'+1,\ldots,g\}$ of the two quantities
\[
 (d-d')!\left(\frac{v_0}{\epsilon_d w_0}\right)^{d-d'} d_{d,\max},
 \qquad D_{\mathrm{bad}}^{(d)},
\]
and apply Lemma~\ref{lem:chow} to $(d',d_{d',\max})$ to freeze
$(d_{0,d'},l_{d',\max},D_{\mathrm{bad}}^{(d')})$. At dimension $d=0$, set
\[
 C_0:=\max_{1\le r\le m} 2(r!)^2\left(\frac{m+1}{\delta}\right)^r.
\]
Finally put $C_*:=\max_{0\le d\le g} C_d$, $l_*:=\max_{1\le d\le g} l_{d,\max}$,
$P_{\min}:=\min(1,w_0)^g$, and recursively for $i=1,\ldots,m$:
\[
 Q_i:=\max(1,v_0)^g\prod_{j=1}^{i-1}\max\!\left(1,\frac{w_j}{\theta}\right),\qquad
 W_i:=\max\!\left\{\frac{C_* Q_i}{P_{\min}},\,(l_*+1)w_0,\,\theta v_0,\,1\right\}.
\]
Notice that $W_i$ depends solely on $(A,L,D,\eta_{\mathrm{target}},m,K_{\mathrm{cen}},w_0,v_0,\theta,\delta)$
and $w_1,\ldots,w_{i-1}$, and is independent of both the centres $(P_0,c_j)$ and the auxiliary
degree parameter $N$ of Stage~2 (none of the constants in Lemma~\ref{lem:slice} introduces any
$N$-threshold into $W_i$). Fix any integers $w_i>W_i$ ($1\le i\le m$) and any $K_{\mathrm{cen}}$
centres $(P_0,c_j)$ with coordinatewise distinct $c_{ji}$, and put
$T_i:=\lfloor F_0 w_i/v_0\rfloor+1$. Because $F_0\theta\ge2$ by hypothesis, one has
$v_0 T_i>F_0 w_i\ge 2 w_i/\theta=2v_i>v_i$, so the truncated polynomial primitive $G_i$ and the
exact formal primitive of $\eta_{\mathrm{target}}$ agree modulo $\mathfrak m_{A,P_0}^{T_i}$
(whose elements carry jet weight $\ge v_0 T_i>v_i$); hence replacing the exact primitive by
$G_i$ preserves both the weighted jet filtration and the derivation drop of
Lemma~\ref{lem:frame}(ii) identically.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RA}p{3.5cm}>{\RA}p{5.2cm}>{\RA}p{5.5cm}@{}}
\toprule
Constant(s) & Role in Section~\ref{sec:interp} & Exact dependency \\
\midrule
$D^g=3^g g!\,\chi(L)$, $d_{g,\max}$, $d_{0,g}=1$, $l_{g,\max}=0$ &
Top-dimension degree and trivial clearing data on $A$. &
$(A,L)$ only. \\
\addlinespace
$\delta_{\mathrm{sl}},q_{\mathrm{sl}}$ &
Rational slack: $(1+3\delta_{\mathrm{sl}})^{m+d}a_d<1$, $q_{\mathrm{sl}}\theta<1$. &
$(A,L,m,K_{\mathrm{cen}},w_0,v_0,\theta)$. \\
\addlinespace
$d_{d,\max}$, $d_{0,d}$, $l_{d,\max}$, $D_{\mathrm{bad}}^{(d)}$ ($d=g-1,\ldots,1$) &
Bounded Chow ceilings, very ampleness multiple, clearing twist, bad-locus degree (Lem.~\ref{lem:chow}). &
Descending recursion on $(A,D,m,w_0,v_0,\delta_{\mathrm{sl}})$ and higher-dim.\ constants; independent of $w_i,c_j$. \\
\addlinespace
$n_d$, $\delta_d$, $\epsilon_d$, $C_d$, $C_0$, $C_*$, $l_*$ &
Slice-step count, step size, slice constant in Lem.~\ref{lem:slice}. &
Frozen constants above; independent of $w_i,c_j$. \\
\addlinespace
$P_{\min},Q_i,W_i$ ($1\le i\le m$) &
Recursive weight-separation thresholds forcing $\partial_{X_i}\in\mathcal B$. &
$W_i$ depends on frozen constants and $w_1,\ldots,w_{i-1}$ only; independent of $c_j$. \\
\addlinespace
$T_i=\lfloor F_0 w_i/v_0\rfloor+1$ &
Taylor truncation order of $G_i$. &
$(F_0,v_0,w_i)$. \\
\addlinespace
$R_{\mathrm{wt}},n_0$ &
Common weight denominator and Serre/Rees threshold for $H=nR_{\mathrm{wt}}$. &
All frozen data, $(w_1,\ldots,w_m)$, and the chosen centres $(P_0,c_j)$. \\
\bottomrule
\end{tabular}
\caption{Complete dependency table for all constants appearing in Theorem~\ref{thm:interp} and Lemmas~\ref{lem:chow}--\ref{lem:slice}.}
\label{tab:interp-constants}
\end{table}

\medskip
\noindent\textbf{Stage 2: Testing integral curves by descending induction on $d=\dim Y$.}
It is shown first that every integral curve $C\subset A^\circ\times\AAsp^m$ satisfies the testing
inequality $\deg_W(C)\ge q\sum_{P\in C^\nu} h_P$ (where the sum runs over branches $P$ mapping
to any centre $(P_0,c_j)$). Suppose for contradiction that $\deg_W(C)<q\sum_P h_P$. If the
base projection $\mathrm{pr}_A(C)$ is a point, it must be $\{P_0\}$ (since $\sum_P h_P>0$), and
the argument passes directly to Stage~3 ($d=0$). Otherwise an integral projective subvariety $Y\subseteq A$ of dimension $d\in\{1,\ldots,g\}$
containing $\mathrm{pr}_A(C)$ (hence containing $P_0$) with $\deg_D(Y)\le d_{d,\max}$ is
maintained, starting from $Y=A$ ($d=g$).

Because $C^\nu$ is a smooth complete curve and $Y$ is projective, the affine base projection
$C\to Y$ extends uniquely to a morphism $C^\nu\to Y$. Since $\varpi_Y:\widetilde Y\to Y$ is
finite and surjective, $(C^\nu\times_Y\widetilde Y)_{\mathrm{red}}\to C^\nu$ is finite and
surjective, so choosing an irreducible component dominating $C^\nu$ and passing to its smooth
complete normalization yields a curve $\widehat C$ with a finite dominant morphism
$\pi_{\widehat C}:\widehat C\to C^\nu$ of degree $s\ge1$. At every point $\widehat Q\in\widehat C$ above $Q\in C^\nu$
with ramification index $e_{\widehat Q}$, every pole order $\ord^-$ and every local jet-generator
order $\ord$ scales by $e_{\widehat Q}$; since $\sum_{\widehat Q\mapsto Q}e_{\widehat Q}=s$,
one has $\deg_W(\widehat C)=s\deg_W(C)$ and
$\sum_{\widehat P}h_{\widehat P}=s\sum_P h_P$, so the strict inequality
$\deg_W(\widehat C)<q\sum_{\widehat P}h_{\widehat P}$ is preserved.

If $\mathrm{pr}_A(C)$ is contained in the bad image
$B_Y=\varpi_Y(\Sing(\widetilde Y)\cup\Supp(\Delta_{\mathrm{ram}}))$ of Lemma~\ref{lem:chow},
then $\mathrm{pr}_A(C)$ lies in an irreducible component $Y'\subset B_Y$ of dimension
$d'<d$ with $\deg_D(Y')\le D_{\mathrm{bad}}^{(d)}\le d_{d',\max}$. If $d'=0$, then
$\mathrm{pr}_A(C)=\{P_0\}$ (Stage~3); if $d'>0$, replace $Y$ by $Y'$ and continue the
induction with strictly smaller dimension $d'<d$.

Assume now that $\mathrm{pr}_A(C)\not\subset B_Y$. Remove from $\widehat C$ the finite set of
poles of $E$ and $X_1,\ldots,X_m$, obtaining a nonempty smooth affine curve
$\widehat C^\circ\to\widetilde Y^\circ\times\AAsp^m$ that retains all centre branches
$\widehat P$. Choose a point $q_C\in\widehat C^\circ$ whose base projection
$q_{C,\widetilde Y}\in\widetilde Y^\circ$ lies in
$\widetilde Y_{\mathrm{sm}}\setminus(\Supp E\cup\Supp\Delta_{\mathrm{ram}})$. Since
$\II_Y(l_{d,\max}E)$ is globally generated on $\widetilde Y$ and
$\II_Y|_{\widetilde Y_{\mathrm{sm}}}=\OO(-\Delta_{\mathrm{ram}})$ does not vanish at
$q_{C,\widetilde Y}$, there exists $\phi_{\mathrm{cl}}\in H^0(\widetilde Y,\II_Y(l_{d,\max}E))$
with $\phi_{\mathrm{cl}}(q_{C,\widetilde Y})\ne0$.

For each lifted basepoint $Q\in\varpi_Y^{-1}(P_0)$, set $R_Q:=\OO_{\widetilde Y,Q}$ and
$\mathfrak a_Q:=\mathfrak m_{A,P_0}R_Q$. Set $R_{P_0}:=\OO_{Y,P_0}$ and
$S_{P_0}:=(\varpi_{Y,*}\OO_{\widetilde Y})_{P_0}$. Because $\varpi_Y:\widetilde Y\to Y$ is
finite and birational between integral varieties over $\CC$, $S_{P_0}$ is a module-finite
semilocal integral domain over $R_{P_0}$ with the same fraction field
($[\CC(\widetilde Y):\CC(Y)]=1$), whose maximal ideals correspond bijectively to the points
$Q\in\varpi_Y^{-1}(P_0)$ with localizations $(S_{P_0})_{\mathfrak m_Q}=R_Q$ and residue degrees
$[R_Q/\mathfrak m_Q:\CC]=1$. Applying the Swanson--Huneke multiplicity formula for
module-finite extension domains \cite[Theorem~11.2.7]{SH} to $(R_{P_0},S_{P_0})$ (equivalently,
decomposing the Artinian quotients
$S_{P_0}/\mathfrak m_{Y,P_0}^n S_{P_0}\cong\prod_{Q\mid P_0} R_Q/\mathfrak a_Q^n$) gives
\[
 \sum_{Q\mid P_0} e(\mathfrak a_Q,R_Q)
 =e(\mathfrak m_{Y,P_0},R_{P_0})
 =\mult_{P_0}(Y)
 \le \deg_D(Y)=d_Y,
\]
where $\mult_{P_0}(Y)\le\deg_D(Y)$ holds because $D=3L$ is very ample on $A$ by Lefschetz's
theorem \cite[Theorem~4.5.1]{BL}, so cutting $Y\subset\PP^{N_s}$ with $d$ general hyperplanes
through $P_0$ bounds the local multiplicity by the projective degree (at $d=g$, $Y=A$ is smooth
so $\mult_{P_0}(A)=1$). For $M>0$, the
change of variables $U'_{ji}=X_i-c_{ji}-G_i(\mathbf e)$ shows that the colength of the
pulled-back jet ideal of order $M$ at $(Q,c_j)$ is
\[
 \sum_{\substack{\mathbf b\in\NN^m\\ v\cdot\mathbf b<M}}
 \operatorname{length}_{R_Q}\!\left(
   R_Q/\mathfrak a_Q^{\,\lceil(M-v\cdot\mathbf b)/v_0\rceil}\right)
 =\frac{e(\mathfrak a_Q,R_Q)\,M^{m+d}}{(m+d)!\,v_0^d\prod_{i=1}^m v_i}(1+o_M(1)),
\]
by the Hilbert--Samuel polynomial of $\mathfrak a_Q$ and Riemann summation over the
$m$-simplex $\{v\cdot\mathbf b<M\}$. Summing over all $K_{\mathrm{cen}}$ centres and all
$Q\mid P_0$ yields total jet demand
\[
 \frac{K_{\mathrm{cen}}\mult_{P_0}(Y)\,M^{m+d}}{(m+d)!\,v_0^d\prod_{i=1}^m v_i}(1+o_M(1)).
\]
On the supply side, Riemann--Roch / Hilbert polynomial for the ample Cartier divisor $E$ on
$\widetilde Y$ gives $h^0(\widetilde Y,kE)=\frac{d_Y}{d!}k^d+O(k^{d-1})$, so summing over
$w\cdot\mathbf b\le N$ yields
\[
 \dim_{\CC} V_N^{(\widetilde Y)}
 =\frac{d_Y N^{m+d}}{(m+d)!\,w_0^d\prod_{i=1}^m w_i}(1+o_N(1)).
\]
Setting $M:=(1+3\delta)N$, the asymptotic demand-to-supply ratio is
\[
 (1+3\delta)^{m+d}\cdot K_{\mathrm{cen}}\theta^m(w_0/v_0)^d\cdot\frac{\mult_{P_0}(Y)}{d_Y}
 \le (1+3\delta)^{m+d} a_d < 1
\]
(at $d=g$, $\mult_{P_0}(A)/d_A=1/(3^g g!\,\chi(L))$ gives $(1+3\delta)^{m+g}a_g<1$).
Hence for all sufficiently large $N$, linear algebra produces a nonzero section
$F\in V_N^{(\widetilde Y)}$ vanishing to pulled-back jet order at least $(1+3\delta)N$ at
every lifted centre $(Q,c_j)$.

Set $N':=(1+\delta)N$ and $\Delta:=\delta_d N/n_d$. For every integer $0\le t\le n_d$, let
$\FF_t$ be the span of all $h_{\mathbf u}\partial_X^{\mathbf b}F$ with
$v_0|\mathbf u|+v\cdot\mathbf b\le t\Delta\le\delta_d N$. By Lemma~\ref{lem:frame}(ii),
since $n=|\mathbf u|\le\delta_d N/v_0$ implies $n(2l_{d,\max}+1)w_0\le\delta N$, one has
$\FF_t\subseteq V_{N'}^{(\widetilde Y)}$, and every $G\in\FF_t$ vanishes to jet order at least
$(1+3\delta)N-\delta_d N\ge(1+2\delta)N$ at every lifted centre $(Q,c_j)$. If $G|_{\widehat C}$
were nonzero, its zero count over centre branches would be at least
$(1+2\delta)N\sum_{\widehat P}h_{\widehat P}$, whereas its total pole order on $\widehat C$
would be at most $N'\deg_W(\widehat C)=(1+\delta)N\deg_W(\widehat C)$ (because $D$ is globally
generated, every coefficient in $H^0(\widetilde Y,kE)$ has pole order at most $k$ times the
maximum basis pole order at each point of $\widehat C$). This contradicts
$\deg_W(\widehat C)<q\sum_{\widehat P}h_{\widehat P}$ since $q=(1+2\delta)/(1+\delta)$.
Therefore every $G\in\FF_{n_d}$ vanishes identically on the image of $\widehat C^\circ$.

Choose irreducible components $Z_{n_d}\subseteq Z_{n_d-1}\subseteq\cdots\subseteq Z_0$ of
$V(\FF_{n_d})\subseteq\cdots\subseteq V(\FF_0)$ in $\widetilde Y^\circ\times\AAsp^m$ all
containing the image of $\widehat C^\circ$ (selecting $Z_{n_d}$ first and extending backwards).
Because $F\ne0$ and $\widehat C^\circ$ is $1$-dimensional, every $Z_t$ satisfies
$1\le\dim Z_t\le d+m-1$. As there are $n_d+1=d+m+2$ nested irreducible closed subsets taking
values in the $(d+m-1)$-element set $\{1,\ldots,d+m-1\}$, by the pigeonhole principle two
consecutive components satisfy $\dim Z_{t+1}=\dim Z_t$, hence $Z_{t+1}=Z_t=:Z'$. Since
$Z'$ contains $q_C$, its projection meets $\widetilde Y_{\mathrm{good}}$, so Lemma~\ref{lem:slice}
applies to $Z'$ with $\Delta/N'=\epsilon_d$.

There are two exhaustive geometric cases on $U_{\mathrm{gen}}\subset Z'$: either some additive
direction $\partial_{X_k}$ is non-tangent to $Z'$ on a nonempty Zariski-open subset of
$U_{\mathrm{gen}}$ (Case~A), or every $\partial_{X_1},\ldots,\partial_{X_m}$ is tangent to $Z'$
at every point of $U_{\mathrm{gen}}$ (Case~B).

\emph{Case A (Some additive direction is generically non-tangent to $Z'$).}
Let $i\in\{1,\ldots,m\}$ be the \emph{largest} index for which $\mathrm{pr}_N(\partial_{X_i})$
does not vanish identically on $U_{\mathrm{gen}}$. Then
$U_{\mathrm{gen}}^{(i)}:=\{p\in U_{\mathrm{gen}}:\mathrm{pr}_N(\partial_{X_i})|_p\ne0\}$ is a
nonempty Zariski-open subset of $U_{\mathrm{gen}}$, and at every $p\in U_{\mathrm{gen}}^{(i)}$
one has $\mathrm{pr}_N(\partial_{X_k})|_p=0$ for all $k>i$. Fix any $p\in U_{\mathrm{gen}}^{(i)}$.
By the remark after Definition~\ref{def:normal-bases}, there exists a coordinate normal basis
$\mathcal A$ at $p$ containing $i\in\mathcal A_{\mathrm{add}}$ and $a\le\min(d,r)$ base
directions. Since $w_j\ge1$ for all $j\ge1$ and $0\le a\le g$, one has
$\prod_{j\in\mathcal A} w_j\ge w_i\min(1,w_0)^g=w_i P_{\min}$.
Now let $\mathcal B$ be any frame normal basis at $p$. Because $\mathrm{pr}_N(\partial_{X_k})|_p=0$
for all $k>i$, no $\partial_{X_k}$ with $k>i$ can belong to $\mathcal B$. If $\mathcal B$
omitted $\partial_{X_i}$, it would consist of at most $d\le g$ horizontal frame fields (weight
$v_0$) and a subset of $\{\partial_{X_1},\ldots,\partial_{X_{i-1}}\}$ (weights $v_j=w_j/\theta$),
giving $\prod_{j\in\mathcal B} v_j\le Q_i$. Lemma~\ref{lem:slice}(i) would then force
$w_i P_{\min}\le C_d Q_i\le C_* Q_i$, contradicting $w_i>W_i\ge C_* Q_i/P_{\min}$.
Hence \emph{every} frame normal basis $\mathcal B$ at $p$ must contain $\partial_{X_i}$.

Consequently the subspace
$W_{-i}:=\operatorname{span}\{\mathrm{pr}_N(B):B\in\mathcal F_{\mathrm{frame}}\setminus\{\partial_{X_i}\}\}\subset N_{Z',p}$
is a proper hyperplane (otherwise $W_{-i}=N_{Z',p}$ would contain a frame normal basis omitting
$\partial_{X_i}$), and therefore $T_p Z'\subseteq\operatorname{span}(\mathcal F_{\mathrm{frame}}\setminus\{\partial_{X_i}\})$.
Consider the $1$-form $\alpha_i:=dX_i-\varpi_Y^*\eta_{\mathrm{target}}$ on $U_{\mathrm{gen}}$.
Directly from the definition of $D_{0a}^{(Y)}$,
\begin{align*}
 \alpha_i(D_{0a}^{(Y)})&=(\varpi_Y^*\eta_{\mathrm{target}})(V_a)-(\varpi_Y^*\eta_{\mathrm{target}})(V_a)=0
 \qquad(1\le a\le d),\\
 \alpha_i(\partial_{X_k})&=\delta_{ik}\qquad(1\le k\le m).
\end{align*}
Thus $\ker(\alpha_i|_p)=\operatorname{span}(\mathcal F_{\mathrm{frame}}\setminus\{\partial_{X_i}\})\supseteq T_p Z'$
for every $p\in U_{\mathrm{gen}}^{(i)}$. Since the vanishing of the pullback of a regular
$1$-form on $Z'_{\mathrm{sm}}$ is a Zariski-closed condition and $U_{\mathrm{gen}}^{(i)}$ is
dense in $U_{\mathrm{gen}}$, $\alpha_i$ pulls back to zero identically on all of
$U_{\mathrm{gen}}$ (and on $Z'_{\mathrm{sm}}$).

If the projection $\pi_A:Z'\to A$ is constant, then $\mathrm{pr}_A(C)$ is constant (a point),
reducing to Stage~3. Suppose instead that $\pi_A|_{Z'}$ is non-constant, so there exists
$p_1\in U_{\mathrm{gen}}$ where $d\pi_A|_{p_1}:T_{p_1}Z'\to T_{\pi_A(p_1)}A$ has rank $\ge1$.
Let $\overline Z'\subset\widetilde Y\times(\PP^1)^m$ be the projective closure of $Z'$, of
dimension $\delta':=\dim Z'\ge1$. Cutting $\overline Z'$ by $\delta'-1$ general hyperplane
sections passing through $p_1$ (whose tangent intersection at $p_1$ is a general line in
$T_{p_1}Z'$ not lying in $\ker d\pi_A|_{p_1}$) yields a $1$-dimensional intersection that is
smooth at $p_1$ with tangent line outside $\ker d\pi_A|_{p_1}$; taking the unique irreducible
component $\overline\Gamma_0\subset\overline Z'$ through $p_1$ produces an irreducible
projective curve through $p_1$ on which $\pi_A$ is non-constant. Let
$\Gamma$ be the smooth complete normalization of $\overline\Gamma_0$, with induced non-constant
morphism $f:\Gamma\to A$ and rational function $x_i:=X_i|_\Gamma\in\CC(\Gamma)$. On the dense
open set $\Gamma^\circ:=\Gamma\setminus S_{\mathrm{pol}}$, where
$S_{\mathrm{pol}}:=f^{-1}(\Supp L)\cup\operatorname{Poles}(x_i)$ is finite (noting
$\Supp D=\Supp L$ since $D=3L$, so $\eta_{\mathrm{target}}$ is regular on
$A^\circ=A\setminus\Supp L$), the identity $dx_i=f^*\eta_{\mathrm{target}}$ holds identically.

Fixing any basepoint on $\Gamma$, the universal property of the Jacobian induces a morphism
$f_*:\Jac(\Gamma)\to A$ whose image is a positive-dimensional abelian subvariety of $A$
(since $f$ is non-constant). Because $A$ is absolutely simple, $f_*(\Jac(\Gamma))=A$, so
$f_*:H_1(\Gamma,\QQ)\to H_1(A,\QQ)$ is surjective and $f_*(H_1(\Gamma,\ZZ))$ has finite index
$N_{\mathrm{idx}}\ge1$ in $H_1(A,\ZZ)$. Let $\lambda_{\mathrm{nz}}\in H_1(A,\ZZ)$ be the cycle
with $\int_{\lambda_{\mathrm{nz}}}\eta_{\mathrm{target}}\ne0$; then
$N_{\mathrm{idx}}\lambda_{\mathrm{nz}}=f_*(\gamma_\Gamma)$ for some $\gamma_\Gamma\in H_1(\Gamma,\ZZ)$.
Since $S_{\mathrm{pol}}\subset\Gamma$ is finite (real codimension~$2$), the inclusion
$\Gamma^\circ\hookrightarrow\Gamma$ induces a surjection
$H_1(\Gamma^\circ,\ZZ)\twoheadrightarrow H_1(\Gamma,\ZZ)$, so $\gamma_\Gamma$ is represented
by a smooth closed $1$-cycle $\widetilde\gamma_\Gamma$ lying entirely inside $\Gamma^\circ$.
Then $f(\widetilde\gamma_\Gamma)\subset A^\circ$, and because the periods of
$\eta_{\mathrm{target}}$ on $H_1(A^\circ,\ZZ)$ factor through $H_1(A,\ZZ)$, it follows that
\[
 0=\int_{\widetilde\gamma_\Gamma} dx_i
  =\int_{\widetilde\gamma_\Gamma} f^*\eta_{\mathrm{target}}
  =\int_{f_*(\widetilde\gamma_\Gamma)}\eta_{\mathrm{target}}
  =N_{\mathrm{idx}}\int_{\lambda_{\mathrm{nz}}}\eta_{\mathrm{target}}\ne0,
\]
a contradiction.

\emph{Case B (Every additive direction $\partial_{X_1},\ldots,\partial_{X_m}$ is tangent to $Z'$ at every $p\in U_{\mathrm{gen}}$).}
Then for every $f$ in the radical prime ideal $I(Z')\subset\CC[\widetilde Y^\circ][X_1,\ldots,X_m]$
and every $1\le i\le m$, $\partial_{X_i} f$ vanishes on the dense open $U_{\mathrm{gen}}\subset Z'$,
hence $\partial_{X_i} f\in I(Z')$. Since every polynomial $f\in I(Z')$ satisfies the finite
Taylor identity $f(y,X+t)=\sum_{\mathbf k}\frac{t^{\mathbf k}}{\mathbf k!}(\partial_X^{\mathbf k}f)(y,X)$,
$Z'$ is invariant under all translations $(y,X)\mapsto(y,X+t)$ ($t\in\CC^m$). Thus
$Z'=(W'\setminus\Supp E)\times\AAsp^m$, where $W'\subset\widetilde Y$ is the projective closure
of the base projection of $Z'$, an irreducible subvariety of dimension $d'=d-c'<d$ (since
$Z'\subsetneq\widetilde Y^\circ\times\AAsp^m$ as $F\ne0$). Because $q_C\in Z'$, $W'$ meets
$\widetilde Y_{\mathrm{good}}$, so Lemma~\ref{lem:slice}(ii) gives
\[
 \deg_E(W')\le (d-d')!\left(\frac{v_0}{\epsilon_d w_0}\right)^{d-d'} d_Y\le d_{d',\max}.
\]
If $d'=0$, then $W'$ is a single point, so $\mathrm{pr}_A(C)=\{P_0\}$, reducing to Stage~3.
If $d'>0$, set $Y':=\varpi_Y(W')\subset A$. Because $\varpi_Y:W'\to Y'$ is finite, $Y'$ is an
irreducible projective subvariety of $A$ of dimension $d'<d$ containing $\mathrm{pr}_A(C)$, and
the projection formula gives
$\deg_D(Y')\le[\CC(W'):\CC(Y')]\deg_D(Y')=\deg_E(W')\le d_{d',\max}$.
Replacing $(Y,d)$ by $(Y',d')$ strictly decreases $d$. Since $d\in\{0,1,\ldots,g\}$ can
decrease at most $g$ times, the induction terminates in Case~A (contradiction) or at Stage~3.

\medskip
\noindent\textbf{Stage 3: Vertical curves ($d=0$, $\mathrm{pr}_A(C)=\{P_0\}$).}
Here $C\subset\{P_0\}\times\AAsp^m$ and the local jets at $(P_0,c_j)$ are shifted additive
monomials $(X-c_j)^{\mathbf b}$ of weight $v\cdot\mathbf b<M=(1+3\delta)N$. If $m=1$, then
$C=\{P_0\}\times\AAsp^1$; choosing $F\in\CC[X_1]$ of weighted degree $\le N$ vanishing to
weighted order $\ge(1+3\delta)N$ at all $K_{\mathrm{cen}}$ centres is possible for large $N$
because the demand-to-supply ratio is $K_{\mathrm{cen}}\theta(1+3\delta)<1$, yet a nonzero
polynomial cannot vanish identically on $\AAsp^1$, immediately contradicting
$\deg_W(C)<q\sum_P h_P$. For $m\ge2$, the same count gives demand-to-supply ratio
$K_{\mathrm{cen}}\theta^m(1+3\delta)^m=(1+3\delta)^m a_0<1$, producing a nonzero polynomial
$F\in\CC[X_1,\ldots,X_m]$ of weighted degree $\le N$ vanishing to jet weight $\ge(1+3\delta)N$
at all $K_{\mathrm{cen}}$ centres. Every additive derivative $\partial_X^{\mathbf b}F$ of cost
$v\cdot\mathbf b\le\delta N$ has weighted degree $\le N$ and jet weight $\ge(1+2\delta)N$, so
it vanishes on $C$ by the same zero-pole comparison with $N'=N$. Taking $m+1$ steps of size
$\Delta=\delta N/(m+1)$ produces a persistent proper irreducible component $Z'\subset\AAsp^m$
containing $C$ with slice constant $C_0$ (the $d=0$ special case of Lemma~\ref{lem:slice}(i),
where $\overline S$ is a point and $d_Y=1$). Since $Z'\subsetneq\AAsp^m$, at least one
coordinate direction $\partial_{X_i}$ is non-tangent to $Z'$ at a smooth generic point; taking
the largest such $i$ and using $w_i>W_i\ge C_0 Q_i/P_{\min}$ forces every frame normal basis
(a subset of $\{\partial_{X_1},\ldots,\partial_{X_m}\}$) to contain $\partial_{X_i}$, whence
$dX_i|_{Z'}=0$. Thus $X_i$ is constant on $C$. Because the centres have pairwise distinct
$i$-th coordinates ($c_{ji}\ne c_{j'i}$ for $j\ne j'$), $C$ passes through at most one centre
$(P_0,c_{j_0})$. Choose any coordinate $X_j$ non-constant on $C$; then $X_j-c_{j_0 j}$ is a
nonzero rational function on $C^\nu$ with at least $v_j\sum_P h_P$ zeros (counted with
multiplicity) and at most $w_j\deg_W(C)$ poles, giving
$v_j\sum_P h_P\le w_j\deg_W(C)<w_j q\sum_P h_P$, contradicting $q\theta<1$.
This proves $\deg_W(C)\ge q\sum_P h_P$ for every integral curve $C\subset A^\circ\times\AAsp^m$.

\medskip
\noindent\textbf{Stage 4: From curves to jets via ordinary blow-up and Rees pushdown.}
Choose a positive integer $R=R_{\mathrm{wt}}$ divisible by the reduced numerators of
$w_0,v_0,w_1,\ldots,w_m,v_1,\ldots,v_m$ (so $R/w_a\in\ZZ_{>0}$ and $k_a:=R/v_a\in\ZZ_{>0}$ for
all $0\le a\le m$) and large enough that $R\ge\max(w_0,w_1,\ldots,w_m)$. Then $V_R=V_R^{(A)}$
contains $1$, the basis $s_1,\ldots,s_{N_s}$ of $H^0(A,D)$ (very ample on $A^\circ$), the
additive coordinates $X_1,\ldots,X_m$, and all pure powers $s_r^{R/w_0}$ ($0\le r\le N_s$) and
$X_i^{R/w_i}$ ($1\le i\le m$). Consequently the evaluation morphism
$\phi_R:A^\circ\times\AAsp^m\hookrightarrow\PP(V_R^\vee)$ is a locally closed embedding. Let
$X:=\overline{\phi_R(A^\circ\times\AAsp^m)}\subset\PP(V_R^\vee)$ be its projective closure
and put $\LL:=\OO_X(1)$ (very ample on $X$).

At each centre $(P_0,c_j)\in A^\circ\times\AAsp^m\subset X$, define the local pure-power ideal
$\II_{\mathrm{cen},j}:=(e_1^{k_0},\ldots,e_g^{k_0},(U'_{j1})^{k_1},\ldots,(U'_{jm})^{k_m})\subset\OO_{X,(P_0,c_j)}$,
and let $\II_{\mathrm{cen}}\subset\OO_X$ be the coherent ideal sheaf equal to
$\II_{\mathrm{cen},j}$ at each centre and to $\OO_X$ away from the $K_{\mathrm{cen}}$ centres.
Let $\pi:\widetilde X:=\operatorname{Bl}_{\II_{\mathrm{cen}}}(X)=\Proj_X(\bigoplus_{n\ge0}\II_{\mathrm{cen}}^n)\to X$
be the ordinary blow-up along $\II_{\mathrm{cen}}$, with exceptional Cartier divisor
$E_{\mathrm{exc}}$ satisfying $\OO_{\widetilde X}(-E_{\mathrm{exc}})=\OO_{\widetilde X}(1)=\pi^{-1}\II_{\mathrm{cen}}\cdot\OO_{\widetilde X}$.

Next, the $\QQ$-Cartier divisor $\pi^*\LL-q E_{\mathrm{exc}}$ is shown to be nef on $\widetilde X$,
i.e., $(\pi^*\LL-q E_{\mathrm{exc}})\cdot C'\ge0$ for every irreducible curve
$C'\subset\widetilde X$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item \emph{Strict transforms $C'=\widetilde C$ of curves $C\subset A^\circ\times\AAsp^m$:}
        Let $\overline C=\pi(\widetilde C)\subset X$ and let $C^\nu$ be the smooth complete
        normalization of $C$. By the projection formula,
        $\pi^*\LL\cdot\widetilde C=\LL\cdot\overline C=\deg_{C^\nu}(\phi_R^*\OO(1)|_{C^\nu})$.
        Because $V_R$ is spanned by monomials $s^{\mathbf k}X^{\mathbf b}$ with
        $w_0|\mathbf k|+w\cdot\mathbf b\le R$, the polar order of $\phi_R|_{C^\nu}$ at any
        $Q\in C^\nu$ (relative to $1\in V_R$) is bounded above by
        \[
         \max_{w_0|\mathbf k|+w\cdot\mathbf b\le R}
         \Bigl(\sum_r k_r\ord_Q^-(s_r)+\sum_i b_i\ord_Q^-(X_i)\Bigr)
         \le R\max\left\{\max_r\frac{\ord_Q^-(s_r)}{w_0},\,\max_i\frac{\ord_Q^-(X_i)}{w_i}\right\},
        \]
        and the pure powers $s_r^{R/w_0},X_i^{R/w_i}\in V_R$ attain this maximum with exact
        equality at every $Q\in C^\nu$. Summing over $Q\in C^\nu$ gives
        $\pi^*\LL\cdot\widetilde C=R\deg_W(C)$. Similarly, pulling back $\II_{\mathrm{cen}}$ to
        $C^\nu$ gives order $\min\{\min_a k_0\ord_P(e_a),\min_i k_i\ord_P(U'_{ji})\}=R h_P$ at
        every branch $P\mapsto(P_0,c_j)$, so $E_{\mathrm{exc}}\cdot\widetilde C=R\sum_P h_P$.
        Hence $(\pi^*\LL-q E_{\mathrm{exc}})\cdot\widetilde C=R(\deg_W(C)-q\sum_P h_P)\ge0$.
  \item \emph{Boundary curves $C'\subset\pi^{-1}(X\setminus(A^\circ\times\AAsp^m))$:}
        Since the blow-up centre $\{(P_0,c_j)\}$ lies entirely inside $A^\circ\times\AAsp^m$,
        $C'$ is disjoint from $E_{\mathrm{exc}}$, so $E_{\mathrm{exc}}\cdot C'=0$ and
        $(\pi^*\LL-q E_{\mathrm{exc}})\cdot C'=\LL\cdot\pi_*(C')>0$ (as $\pi$ is an
        isomorphism near $C'$ and $\LL$ is ample on $X$).
  \item \emph{Contracted curves ($\pi(C')$ is a centre $(P_0,c_j)$):}
        Here $\pi^*\LL\cdot C'=0$, while $\OO_{\widetilde X}(-E_{\mathrm{exc}})=\OO_{\widetilde X}(1)$
        is $\pi$-ample, so $(-E_{\mathrm{exc}})\cdot C'>0$ and
        $(\pi^*\LL-q E_{\mathrm{exc}})\cdot C'=q(-E_{\mathrm{exc}}\cdot C')>0$.
\end{enumerate}
Thus $\pi^*\LL-q E_{\mathrm{exc}}$ is nef on $\widetilde X$. Since $\OO_{\widetilde X}(-E_{\mathrm{exc}})$
is $\pi$-ample and $\LL$ is ample on $X$, there exists a rational $\varepsilon\in(0,1)$ such
that $\pi^*\LL-\varepsilon E_{\mathrm{exc}}$ is ample on $\widetilde X$
\cite[Proposition~II.7.10(b)]{Hartshorne}. Because $q>1>\varepsilon$, the convex combination
\[
 \pi^*\LL-E_{\mathrm{exc}}
 =\frac{1-\varepsilon}{q-\varepsilon}(\pi^*\LL-q E_{\mathrm{exc}})
 +\frac{q-1}{q-\varepsilon}(\pi^*\LL-\varepsilon E_{\mathrm{exc}})
\]
is ample on $\widetilde X$ by Kleiman's ampleness criterion.

Applying the eventual degree-$n$ global-section isomorphism for finitely generated graded
modules over a Noetherian graded ring generated in degree~$1$
\cite[Tag~0AG7, Lemma~30.14.3]{StacksProject} (cf.\ \cite[Theorem~II.5.19 (proof) and
Exercise~II.5.9(b)]{Hartshorne}) to the Rees algebra $\bigoplus_{n\ge0}\II_{\mathrm{cen}}^n$ on
an affine cover of $X$, together with relative Serre vanishing
\cite[Theorem~III.8.8]{Hartshorne}, there exists $n_1\ge1$ such that for all $n\ge n_1$:
\[
 \pi_*\OO_{\widetilde X}(-nE_{\mathrm{exc}})=\II_{\mathrm{cen}}^n
 \qquad\text{and}\qquad
 R^p\pi_*\OO_{\widetilde X}(-nE_{\mathrm{exc}})=0\quad(\forall p>0).
\]
By the projection formula and the Leray spectral sequence, for every $n\ge n_1$,
\[
 H^1(X,\II_{\mathrm{cen}}^n\otimes\LL^n)
 \cong H^1\bigl(\widetilde X,(\pi^*\LL-E_{\mathrm{exc}})^{\otimes n}\bigr),
\]
which vanishes for all $n\ge n_2$ by Serre vanishing for the ample line bundle
$\pi^*\LL-E_{\mathrm{exc}}$ \cite[Theorem~III.5.2]{Hartshorne}. Moreover, Serre vanishing
applied to the ideal sheaf of $X\subset\PP(V_R^\vee)$ yields $n_3\ge1$ such that
$\Sym^n V_R\twoheadrightarrow H^0(X,\LL^n)$ is surjective for all $n\ge n_3$. Set
$n_0:=\max(n_1,n_2,n_3)$. For every $n\ge n_0$, the exact cohomology sequence of
$0\to\II_{\mathrm{cen}}^n\otimes\LL^n\to\LL^n\to\LL^n/(\II_{\mathrm{cen}}^n\otimes\LL^n)\to0$
gives a surjection
\[
 V_{nR}\supseteq\operatorname{im}(\Sym^n V_R)=H^0(X,\LL^n)\twoheadrightarrow
 \bigoplus_{j=1}^{K_{\mathrm{cen}}}\OO_{A^\circ\times\AAsp^m,(P_0,c_j)}/\II_{\mathrm{cen},j}^n.
\]
Finally, every generator of $\II_{\mathrm{cen},j}^n$ is a product of $n$ factors of the form
$e_a^{k_0}$ (weight $k_0 v_0=R$) or $(U'_{ji})^{k_i}$ (weight $k_i v_i=R$), hence has jet
weight exactly $nR$, so $\II_{\mathrm{cen},j}^n\subseteq\JJ_{j,\ge nR}$. Composing with the
quotient modulo $\JJ_{j,\ge nR}$ proves surjectivity for every $H=nR_{\mathrm{wt}}$ ($n\ge n_0$).
When all data are defined over $F\subset\CC$, the cokernel of the $F$-linear evaluation map
vanishes after faithfully flat base change $-\otimes_F\CC$, hence vanishes over $F$.
\end{proof}

\begin{remark}[The obstruction from a proper abelian factor]\label{rem:nonsimple}
For $m=g\ell$, $v_0/w_0=2N_{\mathrm{box}}^2\theta^\ell$, and the restricted grid of size
$N_{\mathrm{box}}^{2d}$ on a proper abelian $d$-fold ($d<g$), the lower-dimensional volume
ratio is $\theta^{(g-d)\ell}/2^d<1$. Nevertheless the moving-curve exclusion in Case~A can
fail when $A$ is not simple: on $E_1\times E_1$, the pullback of a nonzero invariant form from
the first factor vanishes on $\{0\}\times E_1$, allowing all $X_i$ to be constant there while
the base projection moves. This illustrates the exact role of absolute simplicity in Case~A.
\end{remark}

\begin{lemma}[Quantitative multivariate Hensel denominators]\label{lem:hensel}
On a smooth variety over a number field $\mathbb{L}$, fix finitely many $\mathbb{L}$-points,
regular local algebraic parameters $\mathbf e$ at each, finitely many functions
$1,s_1,\ldots,s_{N_s}$ regular there, and a closed $1$-form $\eta=\sum_j a_j\,de_j$ regular
there. After one common positive integer rescaling of $s_1,\ldots,s_{N_s}$, there exists an
integer $B_{\mathrm{den}}\ge2$ such that at every fixed point,
\begin{align*}
 B_{\mathrm{den}}^{|\mathbf n|}[\mathbf e^{\mathbf n}]s_r&\in\OO_{\mathbb{L}},&
 B_{\mathrm{den}}^{|\mathbf n|+1}[\mathbf e^{\mathbf n}]a_j&\in\OO_{\mathbb{L}} .
\end{align*}
For $F_0,v_0\in\QQ_{>0}$ and $w_i\in\ZZ_{>0}$ as in Theorem~\ref{thm:interp}, set
$T_i=\lfloor F_0w_i/v_0\rfloor+1$ and $L_i=\lcm(1,\ldots,T_i-1)\le4^{T_i}$ (with the empty lcm
equal to~$1$). Then the normalized primitive $G_i$ truncated at total degree $<T_i$ satisfies
$L_i B_{\mathrm{den}}^{T_i}G_i\in\OO_{\mathbb{L}}[\mathbf e]$.
\end{lemma}
\begin{proof}
An affine \'etale presentation over the parameter space gives auxiliary coordinates
$\mathbf y$ centred at the given point, polynomial equations, and an invertible square
Jacobian $J_0$ in $\mathbf y$ at zero. Regular functions, including the coefficients $a_j$, may
be adjoined as coordinates by equations with invertible linear block; likewise a local unit
denominator is inverted by adjoining its inverse. Translate coordinates to zero and clear
denominators by integers to obtain integral equations
\[
 J_0\mathbf y=p_1(\mathbf e)+
 \sum_{|\mathbf k|+|\mathbf j|\ge2}
 p_{\mathbf k,\mathbf j}\,\mathbf e^{\mathbf k}\mathbf y^{\mathbf j},
\]
where $p_1$ is linear. Choose a positive integer $D_0$ such that $D_0 J_0^{-1}$ is integral at
every point, and substitute $\mathbf e=D_0^2\mathbf x$, $\mathbf y=D_0\mathbf z$. Each
nonlinear coefficient in the solved equation for $\mathbf z$ carries the factor
$(D_0 J_0^{-1})D_0^{2|\mathbf k|+|\mathbf j|-2}$ (nonnegative exponent) and the linear term is
$(D_0 J_0^{-1})p_1(\mathbf x)$. Since the degree-$n$ coefficients of $\mathbf z$ depend only on
smaller degrees, induction shows that the zero-constant power-series solution is integral in
$\mathbf x$. Restoring the constant terms costs one common integer $D_1$ across the finitely
many points. Replacing the nonconstant basis sections by $D_1 s_r$ and taking
$B_{\mathrm{den}}:=2D_1 D_0^2$ yields both bounds, including at $|\mathbf n|=0$.

Euler integration of $\sum_j e_j a_j(t\mathbf e)$ from $t=0$ to $1$ divides its homogeneous
component of primitive degree $k$ by $k$; closedness gives the normalized primitive $G_i$. Its
retained degrees satisfy $1\le k<T_i$, proving $L_i B_{\mathrm{den}}^{T_i}G_i\in\OO_{\mathbb{L}}[\mathbf e]$.
Finally, writing $M_n:=\lcm(1,\ldots,n)$ with explicit base cases $M_0=M_1=1\le 4^0,4^1$,
assume $n\ge2$ (so $\lceil n/2\rceil<n$). For each prime $p$ at most one prime power
$p^e$ ($e\ge1$) lies in the half-open interval $(\lceil n/2\rceil,n]$ (since
$p^{e+1}\ge 2p^e>n$). Hence $M_n/M_{\lceil n/2\rceil}$ equals the product of those distinct
primes $p$ (each to the first power) admitting a power $p^e\in(\lceil n/2\rceil,n]$. For every
such prime power, $p^e\le n<2p^e$ and $\lfloor n/2\rfloor\le\lceil n/2\rceil<p^e$, so by
Legendre's formula (equivalently Kummer's carry criterion) the $p^e$-term in the $p$-adic
valuation of $\binom{n}{\lfloor n/2\rfloor}$ equals
$\lfloor n/p^e\rfloor-\lfloor\lfloor n/2\rfloor/p^e\rfloor-\lfloor\lceil n/2\rceil/p^e\rfloor=1-0-0=1$;
thus $p\mid\binom{n}{\lfloor n/2\rfloor}$ and hence
$(M_n/M_{\lceil n/2\rceil})\mid\binom{n}{\lfloor n/2\rfloor}$. Since
$\binom{n}{\lfloor n/2\rfloor}\le 2^n$ for even $n$ and $\le 2^{n-1}$ for odd $n$, strong
induction on $n\ge2$ yields $M_n\le 4^n$.
\end{proof}

\section{Canonical second-kind descent, covariant translated theta gauges, and determinant engine}
\label{sec:descent-det}

This section separates the algebraic-geometric descent of second-kind representatives,
diagonal Hermiticity, covariant translated theta gauges, and the Galois compositum count into
four modular statements (Proposition~\ref{prop:descent}, Lemma~\ref{lem:herm},
Proposition~\ref{prop:gauge}, and Lemma~\ref{lem:compositum}), before proving the master
determinant engine (Theorem~\ref{thm:engine}) together with its quantified algebraic-class
extension (Proposition~\ref{prop:alg-ext}), the self-contained rank-two imaginary quadratic
CM-order theorem (Proposition~\ref{prop:rank2-cm}), and the reciprocal Flint--Hills transfer
(Corollary~\ref{cor:flint-hills}).

Throughout this section, let $C/\QQ$ be a smooth projective geometrically integral curve of
genus $g_{\mathrm{tot}}\ge1$ with Jacobian $J=\Jac(C)$, let $O\in C(\overline{\QQ})$, put
$\Theta_O:=W_{g_{\mathrm{tot}}-1}(O)\subset J$ (the symmetric-power theta divisor
$W_{g_{\mathrm{tot}}-1}-(g_{\mathrm{tot}}-1)O$), and let $i:A\hookrightarrow J$ be a
positive-dimensional abelian subvariety defined over $\QQ$. Choose a translation point
$Q_0\in J(\overline{\QQ})\setminus\Theta_O$, set $i_Q(a):=i(a)+Q$ and $L_Q:=i_Q^*\Theta_O$
for $Q\in J(\overline{\QQ})$, and let $F/\QQ$ be a finite Galois extension containing fields of
definition of $O$, $Q_0$, and a trivialized basis $s_0=1,s_1,\ldots,s_{N_s}$ of
$H^0(A,3L_{Q_0})$.

\begin{proposition}[Canonical Galois descent of second-kind $1$-forms]\label{prop:descent}
In the setting above, let $U:=J_F\setminus\Theta_O$. The restriction map
$H^1_{\mathrm{dR}}(J/F)\to H^1_{\mathrm{dR}}(U/F)$ is an isomorphism, and composing the map
sending a closed algebraic $1$-form on $U$ with poles bounded by $2\Theta_O$ to its class in
$H^1_{\mathrm{dR}}(U/F)$ with the inverse of this restriction isomorphism yields an isomorphism
of $F$-vector spaces:
\[
 H^0(J_F,\Omega^1_{J_F}(2\Theta_O))_{\mathrm{cl}}
 \ \xrightarrow{\ \sim\ }\ H^1_{\mathrm{dR}}(J/F).
\]
Consequently, every $\rho\in H^1_{\mathrm{dR}}(J/F)$ admits a unique representative
$\eta_{O,\rho}\in H^0(J_F,\Omega^1_{J_F}(2\Theta_O))_{\mathrm{cl}}$. Moreover, for every
$\gamma\in\Gal(F/\QQ)$, setting
\[
 T_\gamma:=(g_{\mathrm{tot}}-1)[\gamma(O)-O]\in J(F),\qquad
 Q_\gamma:=\gamma(Q_0)+T_\gamma\in J(F),
\]
one has $\gamma(\Theta_O)=t_{T_\gamma}^*\Theta_O$, $Q_\gamma\notin\Theta_O$, and
$\gamma(L_{Q_0})=L_{Q_\gamma}$. If $\rho\in H^1_{\mathrm{dR}}(J/\QQ)$ is $\QQ$-rational, then for every $\gamma\in\Gal(F/\QQ)$
one has $i_{Q_\gamma}(A)\not\subset\Theta_O$ (as $Q_\gamma\notin\Theta_O$), the Galois-conjugate
chart pullback satisfies
\[
 \gamma(i_{Q_0}^*\eta_{O,\rho})=i_{Q_\gamma}^*\eta_{O,\rho},
\]
and by functoriality of the injective restriction
$H^1_{\mathrm{dR}}(A/\CC)\hookrightarrow H^1_{\mathrm{dR}}(A_\CC\setminus\Supp(L_{Q_\gamma}))$
(since $[\eta_{O,\rho}|_U]$ lies in the image of $H^1_{\mathrm{dR}}(J/\CC)$), the class
$[i_{Q_\gamma}^*\eta_{O,\rho}]$ equals the image of $i^*\rho\in H^1_{\mathrm{dR}}(A/\QQ)$; in
particular, all its residues vanish and its periods along $H_1(A_\CC\setminus\Supp(L_{Q_\gamma}),\ZZ)$
factor through $H_1(A,\ZZ)$ and coincide with the periods of $i^*\rho$ in all charts.
\end{proposition}

\begin{proof}
The divisor $\Theta_O$ is reduced and irreducible and defines the principal polarization of $J$,
so $h^0(J,\OO_J(\Theta_O))=1$. Since $\Sing(\Theta_O)$ has complex codimension at least~$2$ in
$J$, excision of $\Sing(\Theta_O)$ preserves singular cohomology in degrees~$1$ and~$2$. For
$U:=J\setminus\Theta_O$, the Gysin sequence gives
\[
 0\longrightarrow H^1(J,\CC)\longrightarrow H^1(U,\CC)
 \longrightarrow H^0(\Theta_{O,\mathrm{sm}},\CC)(-1)
 \longrightarrow H^2(J,\CC).
\]
The last arrow sends the generator to the nonzero first Chern class of $\OO_J(\Theta_O)$, hence
is injective, so $H^1(J,\CC)\xrightarrow{\sim}H^1(U,\CC)$. If
$\eta\in H^0(J_\CC,\Omega^1_{J_\CC}(2\Theta_O))_{\mathrm{cl}}$ maps to zero in $H^1(U,\CC)$,
then because $U$ is affine (the complement of an ample divisor), algebraic de Rham cohomology
yields a regular function $h\in\OO(U)$ with $\eta=dh$. At a generic point of $\Theta_O$, a pole
of order $a>0$ of $h$ creates a pole of order $a+1$ of $dh$, so $a\le1$. Since $J$ is normal,
$h$ extends across codimension~$2$ as a section in $H^0(J_\CC,\OO_{J_\CC}(\Theta_O))=\CC$,
forcing $\eta=dh=0$. This proves injectivity over $\CC$.

For surjectivity over $\CC$, let $\vartheta_O$ be a reduced Appell--Humbert theta function for
$\Theta_O$ \cite[Theorem~1.7, Definition~1.8, and \S1.3]{BannaiKobayashi2010}, \cite[\S2.2]{BL},
with positive-definite Hermitian form $H_J$ (chosen $\CC$-linear in the first argument and
$\CC$-antilinear in the second) and transformation law
\begin{equation}\label{eq:theta-law}
 \vartheta_O(z+\lambda)
 =\epsilon_\lambda\exp\!\left(\pi H_J(z,\lambda)+\tfrac{\pi}{2}H_J(\lambda,\lambda)\right)\vartheta_O(z)
 \qquad(\lambda\in\Lambda_J,\ |\epsilon_\lambda|=1).
\end{equation}
For every $e\in\Lie(J)$, the directional derivative $D_e\log\vartheta_O$ shifts by the constant
$\pi H_J(e,\lambda)$ under $z\mapsto z+\lambda$, so its exterior derivative
$\omega_e:=d(D_e\log\vartheta_O)$ is a closed $\Lambda_J$-periodic meromorphic $1$-form on
$\Lie(J)$ whose product by $\vartheta_O^2$ is the holomorphic $1$-form
$\vartheta_O\,d(D_e\vartheta_O)-(D_e\vartheta_O)\,d\vartheta_O$ (regular even along
$\Sing(\Theta_O)$). By GAGA, $\omega_e\in H^0(J_\CC,\Omega^1_{J_\CC}(2\Theta_O))_{\mathrm{cl}}$.
Since $H_J$ is positive definite, the period functionals $\lambda\mapsto\pi H_J(e,\lambda)$
span all $\CC$-antilinear functionals on $\Lie(J)$, while $H^0(J_\CC,\Omega^1_{J_\CC})$ spans
all $\CC$-linear functionals; together they span $\mathrm{Hom}_{\ZZ}(\Lambda_J,\CC)\cong H^1(J,\CC)$.
Because the de Rham class map and closedness condition are defined over $F$, faithful flatness
of $F\hookrightarrow\CC$ yields the isomorphism over $F$.

For $\gamma\in\Gal(F/\QQ)$, the divisor definition $\Theta_O=W_{g_{\mathrm{tot}}-1}-(g_{\mathrm{tot}}-1)O$
gives $\gamma(\Theta_O)=W_{g_{\mathrm{tot}}-1}-(g_{\mathrm{tot}}-1)\gamma(O)=t_{T_\gamma}^*\Theta_O$.
Since $Q_0\notin\Theta_O$, applying $\gamma$ gives $\gamma(Q_0)\notin\gamma(\Theta_O)$, i.e.,
$Q_\gamma=\gamma(Q_0)+T_\gamma\notin\Theta_O$, and
$\gamma(L_{Q_0})=i_{\gamma(Q_0)}^*\gamma(\Theta_O)=i_{\gamma(Q_0)}^*t_{T_\gamma}^*\Theta_O=L_{Q_\gamma}$.
If $\rho\in H^1_{\mathrm{dR}}(J/\QQ)$ is $\QQ$-rational, then
$(t_{T_\gamma}^{-1})^*\gamma(\eta_{O,\rho})$ is a closed $1$-form with poles bounded by
$2\Theta_O$ representing the same class $\gamma(\rho)=\rho$ (since translation acts trivially
on $H^1_{\mathrm{dR}}(J)$). By uniqueness of the representative,
$(t_{T_\gamma}^{-1})^*\gamma(\eta_{O,\rho})=\eta_{O,\rho}$, i.e.,
$\gamma(\eta_{O,\rho})=t_{T_\gamma}^*\eta_{O,\rho}$; pulling back along $i_{\gamma(Q_0)}$
gives $\gamma(i_{Q_0}^*\eta_{O,\rho})=i_{Q_\gamma}^*\eta_{O,\rho}$.
\end{proof}

\begin{lemma}[CM diagonal Hermiticity and multiplicity-one representatives]\label{lem:herm}
Let $\psi\in\Aut(J_{\overline{\QQ}})$ be a finite-order automorphism of the variety
$J_{\overline{\QQ}}$ preserving the numerical class of $\Theta_O$ (possibly translating $O$),
and write $\psi_*$ for its induced linear part on $\Lie(J)$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item Every eigenvalue $\zeta_j$ of $\psi_*$ on $\Lie(J)$ satisfies $|\zeta_j|=1$, and
        eigendirections of distinct eigenvalues $\zeta_j\ne\zeta_k$ are orthogonal for the
        polarization Hermitian form $H_J$.
  \item If a nonzero second-kind class $[\rho_u]\in H^1_{\mathrm{dR}}(J/\CC)$ spans a
        one-dimensional $\psi^*$-eigenspace whose eigenvalue equals the complex conjugate of
        the holomorphic eigenvalue on an eigenvector $e_u\in\Lie(J)$, and this conjugate
        eigenvalue does not occur on $H^0(J_\CC,\Omega^1_{J_\CC})$, then its canonical
        representative from Proposition~\ref{prop:descent} is
        $\eta_{O,\rho_u}=c_u\,d(D_{e_u}\log\vartheta_O)$ for some nonzero constant $c_u\in\CC^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
The Riemann alternating form $E_J:=-\operatorname{Im}H_J$ (differing by an overall sign from
$E=\operatorname{Im}H$ in \cite[\S2.1]{BL}, which does not affect orthogonality; for
$H_J(z,w)=z\bar w$ one has $E_J(1,i)=1$ and $E_J(i,1)=-1$) is determined by the numerical class
of $\Theta_O$, so $\psi_*$ preserves $E_J$ and hence (as $\psi_*$ is $\CC$-linear and $H_J$ is
$\CC$-linear in the first argument) preserves $H_J(z,w)=-E_J(iz,w)-iE_J(z,w)$. Since $\psi_*$
has finite order and preserves the positive-definite form $H_J$, its eigenvalues have
modulus~$1$. In an eigenbasis $\{e_j\}$ with $\psi_*e_j=\zeta_j e_j$, invariance gives
$\zeta_j\bar\zeta_k H_J(e_j,e_k)=H_J(e_j,e_k)$; since $|\zeta_k|=1$, $\zeta_j\ne\zeta_k$
forces $H_J(e_j,e_k)=0$. For (ii), because $\psi$ may translate $\Theta_O$, the pullback
$\psi^*$ acts on the cohomology space $H^1_{\mathrm{dR}}(J/\CC)\cong\mathrm{Hom}_{\ZZ}(\Lambda_J,\CC)$.
Under this cohomology action, the period of the class $[d(D_{e_u}\log\vartheta_O)]$ on
$\lambda\in\Lambda_J$ transforms as
$\pi H_J(e_u,\psi_*\lambda)=\pi H_J(\psi_*^{-1}e_u,\lambda)=\bar\zeta_u\,\pi H_J(e_u,\lambda)$.
Because $e_u\ne0$, $H_J$ is positive definite, and $\Lambda_J$ spans $\Lie(J)$ over $\RR$, the
period functional $\lambda\mapsto\pi H_J(e_u,\lambda)$ is not identically zero on $\Lambda_J$,
so $[d(D_{e_u}\log\vartheta_O)]$ is a nonzero element of the $\bar\zeta_u$-eigenspace of
$\psi^*$ in $H^1_{\mathrm{dR}}(J/\CC)$ (which is genuinely of the second kind since
$\bar\zeta_u$ does not occur on $H^0(J_\CC,\Omega^1_{J_\CC})$). By the one-dimensional
eigenspace hypothesis,
$[\rho_u]=c_u[d(D_{e_u}\log\vartheta_O)]$ for some $c_u\in\CC^\times$. Since both
$\eta_{O,\rho_u}$ and $c_u\,d(D_{e_u}\log\vartheta_O)$ belong to
$H^0(J_\CC,\Omega^1_{J_\CC}(2\Theta_O))_{\mathrm{cl}}$ and represent the same cohomology class,
injectivity in Proposition~\ref{prop:descent} yields
$\eta_{O,\rho_u}=c_u\,d(D_{e_u}\log\vartheta_O)$.
\end{proof}

\begin{proposition}[Covariant translated theta gauge and uniform metric bounds]\label{prop:gauge}
Keep the setting of Proposition~\ref{prop:descent}, and choose a complex lift
$v_\gamma\in\Lie(J)$ of $Q_\gamma\in J(\CC)\setminus\Theta_O$ for each $\gamma\in\Gal(F/\QQ)$.
For each $v=v_\gamma$, define on $\Lie(A)$:
\begin{align*}
 Q(z)&:=\tfrac{\pi}{2}H_J(i_*z,i_*z),\\
 f_v^{\mathrm{norm}}(z)&:=\exp(-\pi H_J(i_*z,v))\,\frac{\vartheta_O(i_*z+v)}{\vartheta_O(v)},\\
 g_0^{(v)}(z)&:=e^{-Q(z)}|f_v^{\mathrm{norm}}(z)|.
\end{align*}
Write $f_v:=f_v^{\mathrm{norm}}$ and let $s_r^{(\gamma)}:=\gamma(s_r)$ ($0\le r\le N_s$) be
the conjugate meromorphic basis functions of $H^0(A,3L_{Q_\gamma})$. Fix any finite set of
primitives $I^{(v_\gamma)}$ on $\Lie(A)$ normalized to vanish at $0$, each being either a
first-kind linear functional $z\mapsto\ell_{\mathrm{lin}}(z)$ or a fixed linear combination of
first-kind functionals and second-kind primitives
\[
 Z_e^{(v_\gamma)}(z):=D_e\log\vartheta_O(i_*z+v_\gamma)-D_e\log\vartheta_O(v_\gamma)
 \qquad(e\in\Lie(J)).
\]
Fix also a local inverse $z=\ell(\mathbf e)$ of the uniformization $\Lie(A)\to A(\CC)$ at the
origin $0_A$ in fixed regular local parameters $\mathbf e$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item For every $\gamma\in\Gal(F/\QQ)$, $\vartheta_O(v_\gamma)\ne0$, $f_v(0)=1$, and the
        Hermitian-normalized modulus $g_0^{(v)}(z)$ is $\Lambda_A$-periodic (whereas
        $f_v(z)$ itself is entire and not $\Lambda_A$-periodic).
  \item There exist positive constants $M_0,M_A,M_1$, depending only on the fixed data
        $J, A, O, Q_0, F$, $\{v_\gamma\}$, $\{s_r\}$, and $\{I^{(v_\gamma)}\}$ and independent of all
        Diophantine and interpolation parameters $(N_{\mathrm{box}}, H, w_i, p_i/q_i)$, such
        that for every $\gamma\in\Gal(F/\QQ)$, every $0\le r\le N_s$, and every $z\in\Lie(A)$,
        \begin{align*}
         g_0^{(v)}(z)&\le M_0,&
         e^{-3Q(z)}|f_v(z)^3 s_r^{(\gamma)}(z)|&\le M_A,\\
         e^{-Q(z)}|f_v(z) I^{(v)}(z)|&\le M_1(1+\|z\|_\infty).
        \end{align*}
  \item There exist $r_{\mathrm{an}}\in(0,1)$ and $c_0>0$, depending only on the fixed data
        $(J,A,O,Q_0,F,\{v_\gamma\},\ell)$, such that for every $\gamma\in\Gal(F/\QQ)$, every
        $\|\mathbf e\|_\infty\le r_{\mathrm{an}}$, and every $\lambda\in\Lambda_A$,
        \[
         |f_v(\lambda+\ell(\mathbf e))|^{-1}
         \le c_0^{-1} e^{-Q(\lambda+\ell(\mathbf e))}
         \le c_0^{-1}.
        \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By Proposition~\ref{prop:descent}, $Q_\gamma\notin\Theta_O$, so $\vartheta_O(v_\gamma)\ne0$
and $f_v(0)=1$. For $\lambda\in\Lambda_A$, taking absolute values in \eqref{eq:theta-law} at
$i_*z+v$ shifted by $i_*\lambda\in\Lambda_J$ gives
\[
 |f_v(z+\lambda)|
 =|f_v(z)|\exp\!\Bigl(\pi\operatorname{Re}\bigl(H_J(i_*z+v,i_*\lambda)-H_J(i_*\lambda,v)\bigr)
 +\tfrac{\pi}{2}H_J(i_*\lambda,i_*\lambda)\Bigr).
\]
By Hermitian symmetry $\operatorname{Re}H_J(v,i_*\lambda)=\operatorname{Re}H_J(i_*\lambda,v)$,
so the $v$-dependent cross terms cancel identically, leaving
$|f_v(z+\lambda)|=|f_v(z)|\exp(Q(z+\lambda)-Q(z))$. Multiplying by $e^{-Q(z+\lambda)}$ yields
$g_0^{(v)}(z+\lambda)=g_0^{(v)}(z)$.

(ii) Compactness of the real torus $\Lie(A)/\Lambda_A$ and continuity of $g_0^{(v)}$ yield
$M_0:=\max_\gamma\sup_{\Lie(A)} g_0^{(v_\gamma)}<\infty$. Because $s_r^{(\gamma)}$ has pole
divisor bounded by $3L_{Q_\gamma}=3\Div(f_v)$, the product $f_v^3 s_r^{(\gamma)}$ is entire on
$\Lie(A)$, and $e^{-3Q(z)}|f_v(z)^3 s_r^{(\gamma)}(z)|=g_0^{(v)}(z)^3|s_r^{(\gamma)}(z)|$ is
continuous and $\Lambda_A$-periodic, giving a finite maximum $M_A$ over all $\gamma,r$.
Similarly, $f_v(z) Z_e^{(v)}(z)$ is entire on $\Lie(A)$ (the simple pole of
$D_e\log\vartheta_O(i_*z+v)$ along $\Div(f_v)$ is cleared by $f_v$). Writing any $z\in\Lie(A)$
as $z=z_0+\lambda$ with $z_0$ in a fixed compact fundamental parallelepiped $\mathcal P$ and
$\lambda\in\Lambda_A$ (so $\|\lambda\|_\infty\le C_{\mathcal P}(1+\|z\|_\infty)$ for a constant
$C_{\mathcal P}$ depending only on $\mathcal P$), \eqref{eq:theta-law} gives
$Z_e^{(v)}(z_0+\lambda)=Z_e^{(v)}(z_0)+\pi H_J(e,i_*\lambda)$. Using
$e^{-Q(z)}|f_v(z)|=g_0^{(v)}(z)=g_0^{(v)}(z_0)$ by $\Lambda_A$-periodicity and compactness of
$\mathcal P$,
\[
 e^{-Q(z)}|f_v(z) Z_e^{(v)}(z)|
 \le e^{-Q(z_0)}|f_v(z_0) Z_e^{(v)}(z_0)|
     +g_0^{(v)}(z_0)\,\pi|H_J(e,i_*\lambda)|
 \le M_1'(1+\|z\|_\infty)
\]
after absorbing $C_{\mathcal P}$ into $M_1'$.
The same linear bound holds trivially for any first-kind linear functional $\ell_{\mathrm{lin}}(z)$
since $g_0^{(v)}(z)\le M_0$, and hence for any finite linear combination, giving $M_1$.

(iii) Since $g_0^{(v_\gamma)}(0)=1$ for each of the finitely many $\gamma\in\Gal(F/\QQ)$ and
$\ell(0)=0$, shrinking $r_{\mathrm{an}}\in(0,1)$ inside a common polydisk of convergence of
$\ell$ yields $c_0:=\min_\gamma\inf_{\|\mathbf e\|_\infty\le r_{\mathrm{an}}} g_0^{(v_\gamma)}(\ell(\mathbf e))>0$.
By $\Lambda_A$-periodicity of $g_0^{(v_\gamma)}$ and positivity $Q\ge0$, for every
$\lambda\in\Lambda_A$ and $\|\mathbf e\|_\infty\le r_{\mathrm{an}}$,
$c_0\le g_0^{(v_\gamma)}(\lambda+\ell(\mathbf e))=e^{-Q(\lambda+\ell(\mathbf e))}|f_v(\lambda+\ell(\mathbf e))|$,
which rearranges to (iii).
\end{proof}

\begin{lemma}[Totally imaginary Galois compositum and product formula]\label{lem:compositum}
Inside a fixed algebraic closure $\overline{\QQ}\subset\CC$, let $K$ be any CM field (in
particular $K=K_b=\QQ(\zeta_b)$ for $b\ge3$, or an imaginary quadratic field) and let $F/\QQ$
be any finite extension (in our applications, a finite Galois extension). Then the compositum
$\mathbb{L}:=KF$ is totally imaginary with $r_{\mathbb{L}}:=[\mathbb{L}:\QQ]/2$ complex
conjugate pairs of embeddings $\{\iota_k,\bar\iota_k\}_{k=1}^{r_{\mathbb{L}}}$ (regardless of
$K\cap F$), and every nonzero algebraic integer $x\in\OO_{\mathbb{L}}\setminus\{0\}$ satisfies
\[
 1\le |N_{\mathbb{L}/\QQ}(x)|=\prod_{k=1}^{r_{\mathbb{L}}}|\iota_k(x)|^2.
\]
\end{lemma}

\begin{proof}
Every field embedding $\iota:\mathbb{L}\hookrightarrow\CC$ restricts to a non-real embedding of
the totally imaginary field $K$, so $\bar\iota\ne\iota$ and complex conjugation pairs the
$[\mathbb{L}:\QQ]$ embeddings without fixed points. Since $N_{\mathbb{L}/\QQ}(x)\in\ZZ\setminus\{0\}$,
$|N_{\mathbb{L}/\QQ}(x)|\ge1$, giving the product bound.
\end{proof}

For an irrational real number $x$, its irrationality exponent $\mu(x)$ is the supremum of real
$\nu$ for which $|x-p/q|<q^{-\nu}$ admits infinitely many solutions with $q\in\ZZ_{>0}$ and
$\gcd(p,q)=1$.

\begin{theorem}[Master multivariable determinant theorem with zero degree penalty]\label{thm:engine}
Keep the setting of Propositions~\ref{prop:descent} and~\ref{prop:gauge}. Assume that
$A\hookrightarrow J$ is an abelian subvariety defined over $\QQ$, absolutely simple of dimension
$g=\varphi(b)/2$, equipped with a ring embedding
$\ZZ[\zeta_b]\hookrightarrow\End_{\overline{\QQ}}(A)$ ($b\ge3$). Suppose $[\beta]\in H^1_{\mathrm{dR}}(A/\QQ)$ is a $\QQ$-rational de Rham class (of the first
or second kind) whose base change $[\beta]\otimes 1\in H^1_{\mathrm{dR}}(A/\CC)$ is a
simultaneous eigenvector for the induced action of $\ZZ[\zeta_b]$ (note that for $b\ge3$, the
endomorphism $[\zeta_b]$ cannot be defined over $\QQ$: if both $[\zeta_b]$ and $[\beta]$ were
defined over $\QQ$, the eigenvalue $\sigma_k(\zeta_b)$ would be $\Gal(\overline{\QQ}/\QQ)$-invariant,
which fails for $b\ge3$), and suppose there exists $\lambda_0\in H_1(A,\ZZ)$ with nonzero real
period $\mathcal T=\int_{\lambda_0}\beta\in\RR^\times$.
Then $\mu(\mathcal T)=2$, and $\mu(r\mathcal T)=2$ for every nonzero rational $r\in\QQ^\times$.
\end{theorem}

\begin{proof}
Because $H_1(A,\CC)\hookrightarrow H_1(J,\CC)$ is injective, the restriction map
$H^1_{\mathrm{dR}}(J/\QQ)\to H^1_{\mathrm{dR}}(A/\QQ)$ is surjective (after $-\otimes_\QQ\CC$,
hence over $\QQ$). Choose a $\QQ$-rational lift $\widetilde\beta\in H^1_{\mathrm{dR}}(J/\QQ)$
of $[\beta]$; Proposition~\ref{prop:descent} provides canonical conjugate representatives
$\beta_\gamma:=i_{Q_\gamma}^*\eta_{O,\widetilde\beta}$ ($\gamma\in\Gal(F/\QQ)$) with poles
bounded by $2L_{Q_\gamma}$, all representing $[\beta]$ on $A$ (for a first-kind class one may alternatively use the global invariant form on $A$ directly).
To deduce transcendence of $\mathcal T$ directly from the curve statement of
Huber--W\"ustholz \cite[Corollary~13.13]{HW} (and classically \cite{Schneider1941} for Beta
values), pull back $\eta_{O,\widetilde\beta}$ along the translated Abel--Jacobi embedding
$j_{O,Q_0}:C\to J$, $P\mapsto[P-O]+Q_0$ (whose image is not contained in $\Theta_O$ because
$j_{O,Q_0}(O)=Q_0\notin\Theta_O$), obtaining a meromorphic differential
$j_{O,Q_0}^*\eta_{O,\widetilde\beta}$ on $C_{\overline{\QQ}}$. Lifting $i_*\lambda_0$ along
$H_1(C,\ZZ)\xrightarrow{\sim}H_1(J,\ZZ)$ to a closed $1$-cycle on $C$ avoiding the finitely
many poles of $j_{O,Q_0}^*\eta_{O,\widetilde\beta}$ reproduces the nonzero period
$\mathcal T$, so \cite[Corollary~13.13]{HW} implies that $\mathcal T$ is transcendental, and
Dirichlet's approximation theorem gives $\mu(\mathcal T)\ge2$.
Multiplying $\mathcal T$ by $r=c/d\in\QQ^\times$ scales approximating denominators by at most
$|c|$ or $|d|$, preserving $\mu(\mathcal T)$ in both directions.

To prove $\mu(\mathcal T)\le2$, fix any real $\nu>2$ and assume for contradiction that
$|\mathcal T-p/q|<q^{-\nu}$ has infinitely many reduced solutions $p/q$ ($q\ge2$, $p\ne0$).
Let $\sigma_k:K_b\hookrightarrow\CC$ be the embedding through which $\ZZ[\zeta_b]$ acts on
$[\beta]$. For any integer $N_{\mathrm{box}}\ge2$, the $K_{\mathrm{cen}}:=N_{\mathrm{box}}^{2g}$
cyclotomic integers $\xi_j:=\sum_{a=0}^{2g-1} c_a\zeta_b^a$ ($0\le c_a<N_{\mathrm{box}}$) are
pairwise distinct and satisfy $|\tau(\xi_j)|\le 2g N_{\mathrm{box}}$ for every
$\tau\in\Gal(K_b/\QQ)$. Set $\mathbb{L}:=K_b F$ (with $r_{\mathbb{L}}=[\mathbb{L}:\QQ]/2$
complex places by Lemma~\ref{lem:compositum}). Given $m=g\ell$ rational approximants
$p_i/q_i$ ($1\le i\le m$) to be chosen below with $w_i:=\lceil\log q_i\rceil$, set the
centres at $P_0=0_A$ to be $c_{ji}:=\sigma_k(\xi_j)p_i/q_i\in\mathbb{L}$ (pairwise distinct
in each coordinate since $p_i\ne0$).

Fix a reference inclusion $\mathbb{L}\hookrightarrow\CC$. Any embedding
$\iota:\mathbb{L}\hookrightarrow\CC$ restricts to an automorphism $\tau\in\Gal(K_b/\QQ)$ on
$K_b$ and $\gamma\in\Gal(F/\QQ)$ on $F$. Because $\Gal(K_b/\QQ)$ is abelian,
$\tau\sigma_k=\sigma_k\tau$. Since $\beta_\gamma$ represents the $\QQ$-rational class $[\beta]$,
the integral cycle $\lambda_j^{(\iota)}:=[\tau(\xi_j)]_*\lambda_0\in H_1(A,\ZZ)$ satisfies
the \emph{common-period identity}
\begin{equation}\label{eq:p3-common}
 \int_{\lambda_j^{(\iota)}}\beta_\gamma
 =\sigma_k(\tau(\xi_j))\mathcal T
 =\iota(\sigma_k(\xi_j))\mathcal T,
\end{equation}
and its lattice norm satisfies $\|\lambda_j^{(\iota)}\|_\infty\le C_{\mathrm{lat}} N_{\mathrm{box}}$
uniformly over all $j,\iota$ (each $\tau\in\Gal(K_b/\QQ)$ sends the basis elements
$\zeta_b^a$ into the fixed finite set $\{\zeta_b^r:0\le r<b\}$, whose induced endomorphisms act
linearly on $\Lambda_A$ with bounded operator norms).

Fix $\QQ$-rational regular local parameters $\mathbf e$ at $0_A\in A$. Notice that the finite
family of conjugate charts $(s_r^{(\gamma)},\beta_\gamma)$ and analytic primitives
$I^{(v_\gamma)}$ ($\gamma\in\Gal(F/\QQ)$) is fixed once and for all before choosing $\ell$,
$m=g\ell$, or any approximants $p_i/q_i$: all $m$ additive coordinates $X_1,\ldots,X_m$ share
repeated copies of this same fixed primitive $\beta_\gamma$ truncated at orders $T_i$, rather
than $m$ independently varying analytic germs. In particular, the metric and radius constants
$M_0,M_A,M_1,M_*,c_0,r_{\mathrm{an}}$ of Proposition~\ref{prop:gauge}, the lattice constant
$C_{\mathrm{lat}}$, the quadratic-form growth constant in $G_R=O(R^2)$, and the Hensel
denominator base $B_{\mathrm{den}}$ below depend solely on the fixed geometric data
$(J,A,O,Q_0,F,\{v_\gamma\},\{s_r\},\widetilde\beta,\mathbf e)$ and are completely independent
of $\ell$, $m$, $N_{\mathrm{box}}$, $(w_i)$, and $H$. Apply
Lemma~\ref{lem:hensel} simultaneously at the finitely many conjugate charts
$(s_r^{(\gamma)},\beta_\gamma)$ (rescaling $s_1,\ldots,s_{N_s}$ by a single positive integer
if needed) to obtain one integer $B_{\mathrm{den}}\ge2$ (note that if all Taylor coefficients
of $s_r^{(\gamma)}$ and $\beta_\gamma$ are already $\OO_{\mathbb{L}}$-integral, one may set
$B_{\mathrm{den}}=1$ in the denominator formula below). For $T_i:=\lfloor F_0 w_i/v_0\rfloor+1$
and $L_i:=\lcm(1,\ldots,T_i-1)\le 4^{T_i}$, let $G_i^{(\gamma)}\in\mathbb{L}[\mathbf e]$ be
the truncated primitive of $\beta_\gamma$ of total degree $<T_i$ with $G_i^{(\gamma)}(0)=0$.
Put $v_i:=w_i/\theta$ and $w_*:=\min_{1\le i\le m} w_i$.

Once the parameters $(m,N_{\mathrm{box}},w_0,v_0,F_0,\theta,\delta_{\mathrm{sl}})$ and
separated weights $w_i>W_i$ are chosen as below, Theorem~\ref{thm:interp} (over $\mathbb{L}$,
applied to the reference chart $\beta_{\mathrm{id}}$, whose periods on $A^\circ$ factor through
$H_1(A,\ZZ)$ since $\beta_{\mathrm{id}}=i_{Q_0}^*\eta_{O,\widetilde\beta}$ represents the
global class $[\beta]$ and has nonzero period $\mathcal T$) together with normal generation
of $D=3L_{Q_0}$ yields, for every admissible degree $H=nR_{\mathrm{wt}}$ ($n\ge n_0$), a
nonsingular $M\times M$ minor $\Delta_{\mathrm{raw}}\in\mathbb{L}^\times$ whose columns are
monomials $P=(\prod_{r=1}^{N_s} s_r^{\beta_r})X^\alpha$ of cost
$w_0\sum_r\beta_r+w\cdot\alpha\le H$ and whose rows $\rho=(j,\mathbf n,\mathbf d)$ ($1\le j\le K_{\mathrm{cen}}$,
$v_0|\mathbf n|+v\cdot\mathbf d<H$) extract the Taylor coefficient $[\mathbf e^{\mathbf n}U^{\mathbf d}]$
after substituting $X_i=c_{ji}+G_i^{(\mathrm{id})}(\mathbf e)+U_i$. Counting integer points
in the dilated jet simplex gives
\begin{align*}
 M&=\frac{K_{\mathrm{cen}} H^{m+g}}{(m+g)!\,v_0^g\prod_{i=1}^m v_i}(1+o_H(1)),\\
 \bar d&:=\frac{1}{MH}\sum_\rho w\cdot\mathbf d_\rho\in[0,\theta].
\end{align*}

\emph{Arithmetic lower bound.}
Multiply column $P$ by $\prod_{i=1}^m q_i^{\alpha_i}$ and row $\rho=(j,\mathbf n,\mathbf d)$
by $B_{\mathrm{den}}^{|\mathbf n|} D_H\prod_{i=1}^m q_i^{-d_i}$, where
$D_H:=\prod_{i=1}^m (L_i B_{\mathrm{den}}^{T_i})^{\lfloor H/w_i\rfloor}$.
A nonzero contribution to entry $(\rho,P)$ requires $\alpha\ge\mathbf d$, carries at most
$\alpha_i-d_i$ factors $q_i^{-1}$ from $c_{ji}$, and uses at most $\lfloor H/w_i\rfloor$
primitive factors $G_i^{(\mathrm{id})}$ (each cleared by $L_i B_{\mathrm{den}}^{T_i}$ by
Lemma~\ref{lem:hensel}), while the section coefficients of total base degree $a\le|\mathbf n|$
are cleared by $B_{\mathrm{den}}^{|\mathbf n|}$. Hence the scaled minor
$\widetilde\Delta:=S_H\Delta_{\mathrm{raw}}$ lies in $\OO_{\mathbb{L}}\setminus\{0\}$, where
$S_H>0$ is a positive rational number independent of $\iota$. Writing
$\log S_H/(MH)=1-\bar d+E_{\mathrm{ar}}^{\mathrm{eff}}$ and using
$w_i-1<\log q_i\le w_i$, $L_i\le 4^{T_i}$, $T_i\le F_0 w_i/v_0+1$, and
$\sum_i d_i\le\theta H/w_*$ yields
\begin{align*}
 E_{\mathrm{ar}}^{\mathrm{eff}}&\le E_{\mathrm{ar}},\\
 E_{\mathrm{ar}}&:=\frac{m F_0\log(4B_{\mathrm{den}})+\log B_{\mathrm{den}}}{v_0}
                   +\log(4B_{\mathrm{den}})\sum_{i=1}^m w_i^{-1}+\frac{\theta}{w_*}.
\end{align*}
Setting $u_\iota:=\log|\iota(\Delta_{\mathrm{raw}})|/(MH)$, Lemma~\ref{lem:compositum} yields
\begin{equation}\label{eq:p3-norm}
 0\le\sum_{k=1}^{r_{\mathbb{L}}} 2\bigl(u_{\iota_k}+1-\bar d+E_{\mathrm{ar}}^{\mathrm{eff}}\bigr).
\end{equation}
Because the centres $c_{ji}\in\mathbb{L}$, basis sections $s_r^{(\gamma)}=\gamma(s_r)$, and
truncated primitives $G_i^{(\gamma)}=\gamma(G_i^{(\mathrm{id})})$ are Galois-conjugate data
and the same row/column index sets are used across all embeddings, the determinant evaluated in
the conjugate chart indexed by $\iota$ equals $\iota(\Delta_{\mathrm{raw}})$ identically.

\emph{Analytic upper bound (uniform across all $\iota$).}
Fix an embedding $\iota:\mathbb{L}\hookrightarrow\CC$ (restricting to $\tau,\gamma$) and write
$z_j:=\lambda_j^{(\iota)}+\ell(\mathbf e)$ for $\|\mathbf e\|_\infty\le r_{\mathrm{an}}$,
where $r_{\mathrm{an}}\in(0,1)$ and $c_0>0$ come from Proposition~\ref{prop:gauge}(iii).
Abbreviate the analytic primitive of $\beta_\gamma$ normalized at $0$ by $I_u:=I^{(v_\gamma)}$,
and put $\mathcal R_i(\mathbf e):=G_i^{(\gamma)}(\mathbf e)-I_u(\ell(\mathbf e))$. By the
common-period identity \eqref{eq:p3-common},
\[
 \iota(c_{ji})+G_i^{(\gamma)}(\mathbf e)+U_i
 =I_u(z_j)+\epsilon_{ji}+\mathcal R_i(\mathbf e)+U_i,
 \qquad
 |\epsilon_{ji}|=|\iota(\sigma_k(\xi_j))|\cdot|\mathcal T-p_i/q_i|
 \le 2g N_{\mathrm{box}} e^\nu e^{-\nu w_i}.
\]
Each remainder $\mathcal R_i$ vanishes to total order $\ge T_i$ at $\mathbf e=0$. Shrinking the
fixed radius $r_{\mathrm{an}}$ strictly inside a common polydisk of analyticity of all
$I^{(v_\gamma)}\circ\ell$ ensures that the homogeneous degree-$n$ Cauchy majorant is at most a
fixed constant times $\binom{n+g-1}{g-1} t_{\mathrm{rad}}^n$ with $t_{\mathrm{rad}}<1$, so
$|\mathcal R_i(\mathbf e)|\le1$ on $\|\mathbf e\|_\infty\le r_{\mathrm{an}}$ for all
sufficiently large $T_i$.

Set $R:=\max(1,2\sup_{j,\iota,\|\mathbf e\|_\infty\le r_{\mathrm{an}}}\|z_j\|_\infty)=O(N_{\mathrm{box}})$,
$G_R:=\sup_{\|z\|_\infty\le R} Q(z)=O(R^2)$, $M_*:=\max(1,M_0,M_A^{1/3})$, and
$C_\zeta(R):=\max(2M_0,M_1(1+R))$. Using the \emph{common} clearing exponent across all columns,
\[
 E_L:=3\lfloor H/w_0\rfloor+\lfloor H/w_*\rfloor,\qquad
 P_R:=\frac{3\log M_*+3G_R}{w_0}+\frac{\log(2C_\zeta(R))+G_R}{w_*},
\]
define for each column $P$ and $\mathbf a\in\NN^m$ (with $\mathbf a\le\alpha$, else $0$):
\[
 F_{\mathbf a,P}(z):=f_{v_\gamma}(z)^{E_L}\,[U^{\mathbf a}]P\bigl(s^{(\gamma)}(z),(I_u(z)+U_i)_{i=1}^m\bigr).
\]
Each of the $B_s:=\sum_r\beta_r\le\lfloor H/w_0\rfloor$ section factors $s_r^{(\gamma)}$ consumes
$3$ powers of $f_{v_\gamma}$ with $e^{-3Q}|f_{v_\gamma}^3 s_r^{(\gamma)}|\le M_A\le M_*^3$, the
remaining $3(\lfloor H/w_0\rfloor-B_s)$ powers from the $3\lfloor H/w_0\rfloor$ pool satisfy
$e^{-Q}|f_{v_\gamma}|\le M_0\le M_*$, each primitive $I_u$ consumes $1$ power of $f_{v_\gamma}$
with $e^{-Q}|f_{v_\gamma} I_u|\le M_1(1+R)\le C_\zeta(R)$ (and unused powers from the
$\lfloor H/w_*\rfloor$ pool satisfy $e^{-Q}|f_{v_\gamma}|\le M_0\le C_\zeta(R)$), and
$\binom{\alpha}{\mathbf a}\le 2^{|\alpha|}\le 2^{\lfloor H/w_*\rfloor}$.
By Proposition~\ref{prop:gauge}(ii), $F_{\mathbf a,P}$ is entire on $\Lie(A)$ and bounded by
$e^{HP_R}$ on $\|z\|_\infty\le R$, so in its expansion
$F_{\mathbf a,P}(z)=\sum_{\mathbf k\in\NN^g} c_{\mathbf a,P,\mathbf k}(z/R)^{\mathbf k}$ every
coefficient satisfies $|c_{\mathbf a,P,\mathbf k}|\le e^{HP_R}$.

Expanding each row $\rho=(j,\mathbf n,\mathbf d)$ by the binomial theorem writes the row as
$\sum_{(\mathbf a,\mathbf k)}\Lambda_{\rho,\mathbf a,\mathbf k}(c_{\mathbf a,P,\mathbf k})_P$,
where $\Lambda_{\rho,\mathbf a,\mathbf k}=0$ unless $\mathbf a\ge\mathbf d$ and
$w\cdot\mathbf a\le H$, and otherwise
\[
 \Lambda_{\rho,\mathbf a,\mathbf k}
 =[\mathbf e^{\mathbf n}]\!\left(
   f_{v_\gamma}(z_j)^{-E_L}\left(\frac{z_j}{R}\right)^{\mathbf k}
   \binom{\mathbf a}{\mathbf d}
   \prod_{i=1}^m(\epsilon_{ji}+\mathcal R_i(\mathbf e))^{a_i-d_i}\right).
\]
In expanding $\prod_i(\epsilon_{ji}+\mathcal R_i)^{a_i-d_i}$, let $s_i$ count the number of
tail factors $\mathcal R_i$ chosen in index $i$. Because $\mathcal R_i$ vanishes to order
$\ge T_i$, a nonzero contribution to $[\mathbf e^{\mathbf n}]$ requires
$\sum_i s_i T_i\le|\mathbf n|<H/v_0$, hence $w\cdot\mathbf s<H/F_0$ (since $T_i>F_0 w_i/v_0$).
Applying Cauchy's coefficient bound on $\|\mathbf e\|_\infty\le r_{\mathrm{an}}$, together with
Proposition~\ref{prop:gauge}(iii) ($|f_{v_\gamma}(z_j)^{-E_L}|\le c_0^{-E_L}$),
$\|z_j/R\|_\infty\le 1/2$, $|\mathcal R_i|\le1$, and $\sum_{\mathbf s}\binom{\mathbf a-\mathbf d}{\mathbf s}\binom{\mathbf a}{\mathbf d}\le 4^{H/w_*}$,
yields
\[
 |\Lambda_{\rho,\mathbf a,\mathbf k}|
 \le r_{\mathrm{an}}^{-|\mathbf n|} c_0^{-E_L} 2^{-|\mathbf k|}
     e^{-\nu w\cdot(\mathbf a-\mathbf d)} e^{\nu H/F_0}
     \bigl(8g N_{\mathrm{box}} e^\nu\bigr)^{H/w_*}.
\]

By multilinearity of the determinant, any tuple $(\mathbf a_\rho,\mathbf k_\rho)_\rho$ with a
repeated pair $(\mathbf a,\mathbf k)$ produces two proportional rows and vanishes. On every
injective assignment, Hadamard's inequality bounds the coefficient determinant by
$M^{M/2}e^{MHP_R}$. Reserving $2^{-|\mathbf k|/2}$ ensures absolute summability over
$\mathbf k\in\NN^g$, while the number of valid $\mathbf a$ per row is $O(H^m)$, so counting
factors and $M^{M/2}$ contribute $O_{m,g}(\log H/H)$ after dividing by $MH$.

For any rational cutoff $A_{\mathrm{cut}}>\theta$ and rational fraction $\varrho\in(0,1)$, set
\[
 D_{\mathrm{cut}}(H):=\#\{\mathbf a\in\NN^m:w\cdot\mathbf a\le A_{\mathrm{cut}}H\},\quad
 c_g:=\frac{g(g!)^{1/g}\log 2}{2(g+1)},\quad
 L_g(H):=\frac{\varrho^{1+1/g} M^{1/g}}{H D_{\mathrm{cut}}(H)^{1/g}}.
\]
Since the number of $\mathbf k\in\NN^g$ with $|\mathbf k|\le t$ is $\binom{t+g}{g}\le(t+g)^g/g!$,
any $n$ distinct vectors $\mathbf k_1,\ldots,\mathbf k_n\in\NN^g$ have
$\sum_{s=1}^n|\mathbf k_s|\ge\frac{g(g!)^{1/g}}{g+1}n^{1+1/g}-gn$. If at least $\varrho M$
rows in an injective assignment satisfy $w\cdot\mathbf a_\rho\le A_{\mathrm{cut}}H$, grouping
them by $\mathbf a$ (with group sizes $n_{\mathbf a}$, $\sum_{\mathbf a} n_{\mathbf a}\ge\varrho M$
over at most $D_{\mathrm{cut}}(H)$ groups), applying H\"older's inequality
$\sum_{\mathbf a} n_{\mathbf a}^{1+1/g}\ge(\sum_{\mathbf a} n_{\mathbf a})^{1+1/g}D_{\mathrm{cut}}(H)^{-1/g}$,
and multiplying by $-(\log 2)/2$ from the remaining factor $2^{-|\mathbf k|/2}$ gives a saving
of at least $-c_g L_g(H)+O_g(1/H)$. In the complementary case, more than $(1-\varrho)M$ rows
satisfy $w\cdot\mathbf a_\rho>A_{\mathrm{cut}}H$, so
$\sum_\rho w\cdot(\mathbf a_\rho-\mathbf d_\rho)\ge MH(A_{\mathrm{cut}}(1-\varrho)-\bar d)$.
Combining both branches gives, for every embedding $\iota$,
\begin{align}
 u_\iota&\le\max\!\bigl\{-c_g L_g(H),\,-\nu(A_{\mathrm{cut}}(1-\varrho)-\bar d)\bigr\}
            +E_{\mathrm{tr}}+E_{\mathrm{hol}}+O_{m,g}(\log H/H),
            \label{eq:p3-two-branch}\\
 E_{\mathrm{tr}}&:=\frac{\nu}{F_0}+\frac{\log(1/r_{\mathrm{an}})}{v_0}
                    +\frac{\log(8g N_{\mathrm{box}})+\nu}{w_*},\notag\\
 E_{\mathrm{hol}}&:=P_R+\left(\frac{3}{w_0}+\frac{1}{w_*}\right)\log^+(1/c_0)
                     +\frac{\log(1/r_{\mathrm{an}})}{v_0}\notag
\end{align}
(conservatively retaining $\log(1/r_{\mathrm{an}})/v_0$ in both $E_{\mathrm{tr}}$ and
$E_{\mathrm{hol}}$ to match the modular split of the companion Lean~4 engine, giving
$2\log(1/r_{\mathrm{an}})/v_0$ in $E_{\mathrm{base}}$ below).

\emph{Non-circular parameter selection and unified slack budget.}
Given $\nu>2$, choose rational $\theta\in(0,1)$ with $\nu>1+\theta^{-1/2}$, so that
$\theta+(1-\theta)/\nu<\sqrt{\theta}$. Choose rationals $A_{\mathrm{cut}},\beta_*$ with
\[
 \theta+\frac{1-\theta}{\nu}<A_{\mathrm{cut}}<\beta_*^g<\sqrt{\theta}.
\]
Since $\beta_*^{2g}<\theta$, the open interval $(\beta_*^g/\theta,\min(1/\theta,1/\beta_*^g))$
is nonempty; pick any rational $C$ in it (automatically $C>1$, $C\theta<1$, $C\beta_*^g<1$,
$\beta_*^g<C\theta$). Choose rational $\varrho\in(0,1)$ small enough that
\[
 g_*:=\nu\bigl(A_{\mathrm{cut}}(1-\varrho)-\theta\bigr)-(1-\theta)>0.
\]
Fix any slack split fraction $\rho_{\mathrm{sp}}\in(0,1)$ and any collision margin
$\delta_{\mathrm{coll}}>0$ (for the abstract proof below, set $\rho_{\mathrm{sp}}:=3/4$ and
$\delta_{\mathrm{coll}}:=\frac{1-\rho_{\mathrm{sp}}}{2}g_*=\frac18 g_*$; the genus-$2$
budget table in Appendix~\ref{app:g2-g3} instantiates $\rho_{\mathrm{sp}}=99/100$ and
$\delta_{\mathrm{coll}}=19/200$). Choose rational $F_0$ with $F_0\theta\ge2$ (as required by
Theorem~\ref{thm:interp}) and $\nu/F_0<\rho_{\mathrm{sp}} g_*$. For $\ell\ge1$ set
\[
 m:=g\ell,\qquad N_{\mathrm{box}}:=\lfloor C^{\ell/2}\rfloor,\qquad
 K_{\mathrm{cen}}:=N_{\mathrm{box}}^{2g},\qquad
 w_0:=\beta_*^{-g\ell},\qquad v_0:=2 N_{\mathrm{box}}^2\theta^\ell w_0.
\]
For every $0\le d\le g$, the interpolation volume ratio of Theorem~\ref{thm:interp} simplifies
to $a_d=(N_{\mathrm{box}}^2\theta^\ell)^{g-d}/2^d$ for $d<g$ and
$a_g=1/(2^g\cdot 3^g g!\,\chi(L))$ for $d=g$, all strictly less than~$1$ since
$N_{\mathrm{box}}^2\theta^\ell\le(C\theta)^\ell<1$. For $C^{\ell/2}\ge2$, one has
$N_{\mathrm{box}}^2\ge C^\ell/4$, whence
\[
 \frac{m}{v_0}\le 2g\ell\left(\frac{\beta_*^g}{C\theta}\right)^\ell\longrightarrow0,
 \qquad
 \frac{R^2}{w_0}=O\bigl((C\beta_*^g)^\ell\bigr)\longrightarrow0
 \qquad(\ell\to\infty).
\]
Furthermore, $D_{\mathrm{cut}}(H)=(A_{\mathrm{cut}}H)^m/(m!\prod_i w_i)\cdot(1+o_H(1))$
yields the exact $N_{\mathrm{box}}$-independent limit
\[
 \lim_{H\to\infty} L_g(H)
 =\frac{\varrho^{1+1/g}(\beta_*^g/A_{\mathrm{cut}})^\ell}
       {2\bigl((m+1)\cdots(m+g)\bigr)^{1/g}}
 \longrightarrow\infty\qquad(\ell\to\infty),
\]
since $\beta_*^g/A_{\mathrm{cut}}>1$. Split the total error $E_{\mathrm{ar}}+E_{\mathrm{tr}}+E_{\mathrm{hol}}$
into the $w_i$-independent \emph{base-weight error}
\[
 E_{\mathrm{base}}
 :=\frac{m F_0\log(4B_{\mathrm{den}})+\log B_{\mathrm{den}}+2\log(1/r_{\mathrm{an}})}{v_0}
   +\frac{\nu}{F_0}
   +\frac{3\log M_*+3G_R+3\log^+(1/c_0)}{w_0}
\]
and the $w_i$-dependent \emph{remaining error}
\[
 E_{\mathrm{rem}}
 :=\log(4B_{\mathrm{den}})\sum_{i=1}^m w_i^{-1}
   +\frac{\theta+\log(8g N_{\mathrm{box}})+\nu+\log(2C_\zeta(R))+G_R+\log^+(1/c_0)}{w_*}.
\]
Choose and freeze $\ell$ large enough that
\begin{equation}\label{eq:unified-budget}
 E_{\mathrm{base}}<\rho_{\mathrm{sp}} g_*
 \qquad\text{and}\qquad
 c_g\lim_{H\to\infty} L_g(H)>1+E_{\mathrm{base}}+\frac{1-\rho_{\mathrm{sp}}}{2}g_*+\delta_{\mathrm{coll}}.
\end{equation}
Fix a rational interpolation slack $\delta_{\mathrm{sl}}>0$ satisfying the strict inequalities
$(1+3\delta_{\mathrm{sl}})^{m+d}a_d<1$ ($0\le d\le g$) and $q_{\mathrm{sl}}\theta<1$ of
Theorem~\ref{thm:interp}, freeze $(m,N_{\mathrm{box}},w_0,v_0,F_0,\theta,\delta_{\mathrm{sl}})$,
and choose the $m$
approximants $p_i/q_i$ recursively so that each $w_i=\lceil\log q_i\rceil$ exceeds the
threshold $W_i(w_1,\ldots,w_{i-1})$ of Theorem~\ref{thm:interp}, makes $T_i$ large enough that
$|\mathcal R_i|\le1$, and satisfies a common lower bound making
$E_{\mathrm{rem}}<\frac{1-\rho_{\mathrm{sp}}}{2}g_*$. Then
\[
 E_{\mathrm{ar}}+E_{\mathrm{tr}}+E_{\mathrm{hol}}
 =E_{\mathrm{base}}+E_{\mathrm{rem}}
 <\frac{1+\rho_{\mathrm{sp}}}{2}g_*.
\]
Now let $H=nR_{\mathrm{wt}}\to\infty$ through admissible degrees. Putting
$\Delta_{\mathrm{gap}}:=\min\!\bigl(\frac{1-\rho_{\mathrm{sp}}}{4}g_*,\,\frac12\delta_{\mathrm{coll}}\bigr)>0$,
for all sufficiently large $H$ the first branch of \eqref{eq:p3-two-branch} satisfies
$-c_g L_g(H)+E_{\mathrm{tr}}+E_{\mathrm{hol}}+O(\log H/H)\le -(1-\bar d)-E_{\mathrm{ar}}-\Delta_{\mathrm{gap}}$
(since $1-\bar d\le1$), and the second branch satisfies
\[
 \nu\bigl(A_{\mathrm{cut}}(1-\varrho)-\bar d\bigr)-(1-\bar d)
 =g_*+(\nu-1)(\theta-\bar d)\ge g_*,
\]
hence $-\nu(A_{\mathrm{cut}}(1-\varrho)-\bar d)+E_{\mathrm{tr}}+E_{\mathrm{hol}}+O(\log H/H)\le-(1-\bar d)-E_{\mathrm{ar}}-\Delta_{\mathrm{gap}}$.
Thus $u_\iota+1-\bar d+E_{\mathrm{ar}}^{\mathrm{eff}}\le-\Delta_{\mathrm{gap}}<0$ uniformly
over all $r_{\mathbb{L}}$ conjugate pairs, contradicting \eqref{eq:p3-norm}. Since $\nu>2$ was
arbitrary, $\mu(\mathcal T)=2$.
\end{proof}

Two cleanly quantified variants of Theorem~\ref{thm:engine} are recorded below:
Proposition~\ref{prop:alg-ext} states an explicit criterion for non-rational algebraic de Rham
classes (recorded for completeness and not invoked in
Sections~\ref{sec:hyperelliptic}--\ref{sec:fermat-levels812}), while
Proposition~\ref{prop:rank2-cm} gives a self-contained proof for rank-two imaginary quadratic
CM orders on elliptic curves over $\QQ$ and is applied directly to $\ZZ[\sqrt{-2}]$ (and hence
$B(1/8,3/8)$) in Section~\ref{sec:fermat-levels812}.

\begin{proposition}[Quantified extension to algebraic de Rham classes]\label{prop:alg-ext}
Keep the setting of Theorem~\ref{thm:engine}, except allow $[\beta]\in H^1_{\mathrm{dR}}(A/F)$
to be defined over the finite Galois field $F/\QQ$ rather than $\QQ$, with canonical
representatives $\beta_\gamma:=i_{Q_\gamma}^*\eta_{O,\gamma(\widetilde\beta)}$ of the
conjugate classes $\gamma[\beta]$ ($\gamma\in\Gal(F/\QQ)$). Assume that there exists a
constant $C_{\mathrm{lat}}>0$, independent of $N_{\mathrm{box}}$, $\xi_j$, and $\iota$, such
that for every integer $N_{\mathrm{box}}\ge2$, every embedding $\iota:\mathbb{L}\hookrightarrow\CC$
(restricting to $\gamma$ on $F$), and every cyclotomic box multiplier $\xi_j$
($1\le j\le N_{\mathrm{box}}^{2g}$), there exists an integral homology cycle
$\lambda_j^{(\iota)}\in H_1(A,\ZZ)$ satisfying
\[
 \|\lambda_j^{(\iota)}\|_\infty\le C_{\mathrm{lat}} N_{\mathrm{box}}
 \qquad\text{and}\qquad
 \int_{\lambda_j^{(\iota)}}\beta_\gamma=\iota(\sigma_k(\xi_j))\mathcal T
\]
for a common nonzero real number $\mathcal T\in\RR^\times$ (transcendental by \cite[Corollary~13.13]{HW}).
Then $\mu(\mathcal T)=2$.
\end{proposition}

\begin{proof}
Every step of the proof of Theorem~\ref{thm:engine} uses $\QQ$-rationality of $[\beta]$ solely
to construct integral cycles $\lambda_j^{(\iota)}\in H_1(A,\ZZ)$ with uniform norm bound
$\|\lambda_j^{(\iota)}\|_\infty\le C_{\mathrm{lat}} N_{\mathrm{box}}$ satisfying the
common-period identity \eqref{eq:p3-common} for the Galois-conjugate representatives
$\beta_\gamma$ (which simultaneously ensure $G_i^{(\gamma)}=\gamma(G_i^{(\mathrm{id})})$ and
hence that the minor evaluated in chart $\iota$ equals $\iota(\Delta_{\mathrm{raw}})$).
Under the stated uniform hypothesis, the arithmetic bound \eqref{eq:p3-norm}, the analytic
bound \eqref{eq:p3-two-branch}, and the parameter selection \eqref{eq:unified-budget} carry
over verbatim.
\end{proof}

\begin{proposition}[Rank-two imaginary quadratic CM orders on elliptic curves over $\QQ$]\label{prop:rank2-cm}
Let $E/\QQ$ be an elliptic curve equipped with complex multiplication
$\OO=\ZZ+\ZZ\kappa\hookrightarrow\End_{\overline{\QQ}}(E)$ by an imaginary quadratic order
$\OO\subset K$ (where $K=\QQ(\sqrt{-D})$ is an imaginary quadratic field and
$\kappa\in\OO\setminus\ZZ$), and let $[\beta]\in H^1_{\mathrm{dR}}(E/\QQ)$ be a nonzero
$\QQ$-rational de Rham class (of the first or second kind) whose base change to $\CC$ is an
eigenvector for $\OO$ (i.e., a nonzero rational invariant differential $\omega$ or a rational
second-kind class $[\rho]$ with $\alpha^*[\rho]=\overline{\alpha}[\rho]$). If
$\lambda_0\in H_1(E,\ZZ)$ has nonzero real period $\mathcal T=\int_{\lambda_0}\beta\in\RR^\times$,
then $\mu(\mathcal T)=2$ (and $\mu(r\mathcal T)=2$ for every $r\in\QQ^\times$). In particular,
this applies unconditionally to $E_8:y^2=4(x^3+4x^2+2x)$ with CM order $\ZZ[\sqrt{-2}]$.
\end{proposition}

\begin{proof}
Because $g=\dim E=1$, $E$ is an absolutely simple abelian variety over $\QQ$. Choose an
algebraic non-origin point $Q_0\in E(\overline{\QQ})\setminus\{O\}$ (for instance a point with
rational $x$-coordinate in a short Weierstrass model) defined over a finite Galois field
$F/\QQ$, and let $\mathbb{L}:=KF$. By Lemma~\ref{lem:compositum}, $\mathbb{L}$ is totally
imaginary with $r_{\mathbb{L}}=[\mathbb{L}:\QQ]/2$ complex conjugate pairs. Note that
$\overline{\kappa}=\operatorname{Tr}_{K/\QQ}(\kappa)-\kappa\in\OO$, so $\OO$ is stable under
complex conjugation $\Gal(K/\QQ)=\{\mathrm{id},\mathrm{conj}\}$.

Let $\sigma:K\hookrightarrow\CC$ be the embedding through which $\OO$ acts on $[\beta]$
(either $\mathrm{id}$ for the first kind or $\mathrm{conj}$ for the second kind). For each
integer $N_{\mathrm{box}}\ge2$, form the $K_{\mathrm{cen}}:=N_{\mathrm{box}}^2$ distinct
multipliers $\xi_j:=a_0+a_1\kappa\in\OO$ ($0\le a_0,a_1<N_{\mathrm{box}}$). For both
embeddings $\tau\in\Gal(K/\QQ)$, one has $\tau(\xi_j)\in\OO$ and
$|\tau(\xi_j)|\le(1+|\kappa|)N_{\mathrm{box}}$. Since $[\beta]\in H^1_{\mathrm{dR}}(E/\QQ)$
is $\QQ$-rational and $\Gal(K/\QQ)$ is abelian, for every embedding
$\iota:\mathbb{L}\hookrightarrow\CC$ restricting to $\tau$ on $K$ and $\gamma$ on $F$, the
integral cycle $\lambda_j^{(\iota)}:=[\tau(\xi_j)]_*\lambda_0\in H_1(E,\ZZ)$ satisfies
\[
 \int_{\lambda_j^{(\iota)}}\beta_\gamma
 =\sigma(\tau(\xi_j))\mathcal T
 =\iota(\sigma(\xi_j))\mathcal T,
 \qquad
 |\lambda_j^{(\iota)}|\le(1+|\kappa|)|\lambda_0|N_{\mathrm{box}}.
\]
The $g=1$ proof of Theorem~\ref{thm:engine} now applies verbatim with $K_{\mathrm{cen}}=N_{\mathrm{box}}^2$,
$m=\ell$, $w_0=\beta_*^{-\ell}$, $v_0=2N_{\mathrm{box}}^2\theta^\ell w_0$, replacing the
cyclotomic multiplier bound $2g N_{\mathrm{box}}$ solely by $(1+|\kappa|)N_{\mathrm{box}}$
(so $|\epsilon_{ji}|\le(1+|\kappa|)N_{\mathrm{box}}e^\nu e^{-\nu w_i}$ and the $w_*^{-1}$
term of $E_{\mathrm{tr}}$ becomes $(\log(4(1+|\kappa|)N_{\mathrm{box}})+\nu)/w_*$). Every
volume ratio ($a_0=N_{\mathrm{box}}^2\theta^\ell<1$, $a_1=1/(6\chi(L))<1$), decay estimate
($m/v_0\le 2\ell(\beta_*/(C\theta))^\ell\to0$, $R^2/w_0=O((C\beta_*)^\ell)\to0$), and
collision limit $\lim_{H\to\infty}L_1(H)=\varrho^2(\beta_*/A_{\mathrm{cut}})^\ell/(2(\ell+1))\to\infty$
holds identically, giving $\mu(\mathcal T)\le2$. Transcendence \cite[Corollary~13.13]{HW} gives
$\mu(\mathcal T)\ge2$. For $E_8:y^2=4(x^3+4x^2+2x)$, setting $v_1=y/2$ and composing the
$2$-isogeny $(x,v_1)\mapsto(x+4+2/x,\,v_1(1-2/x^2))$ onto $v_2^2=x_2^3-8x_2^2+8x_2$ with the
inverse of the twist $(x,v_1)\mapsto(-2x,(-2)^{3/2}v_1)$ gives an endomorphism acting as
$\sqrt{-2}$ on $dx/v_1$ (hence $\ZZ[\sqrt{-2}]\hookrightarrow\End_{\overline{\QQ}}(E_8)$, as
also recorded in Theorem~\ref{thm:levels812}).
\end{proof}

\begin{remark}[Fields of definition and Liouville rescalings]\label{rem:field-def}
A real period alone does not imply \eqref{eq:p3-common}. On the square CM curve
$y^2=4x^3-x$ let $\Omega_4^{\mathrm{sq}}>0$ generate the real periods of $\omega=dx/y$. For
the Liouville number $\xi_{\mathrm{L}}=\sum_{n\ge1}10^{-n!}$, the complex holomorphic
eigenform $(\xi_{\mathrm{L}}/\Omega_4^{\mathrm{sq}})\omega$ has real period $\xi_{\mathrm{L}}$,
yet $\mu(\xi_{\mathrm{L}})=+\infty$. Even for the algebraic form $(1+\sqrt2)\omega$, the
Galois-conjugate form $(1-\sqrt2)\omega$ has real period group $(1-\sqrt2)\Omega_4^{\mathrm{sq}}\ZZ$,
which does not contain $(1+\sqrt2)\Omega_4^{\mathrm{sq}}$ in its rational span, so conjugate
charts alone cannot supply the common-period identity. This explains why $\QQ$-rationality of
$[\beta]$ (or the explicit common-period hypothesis of Proposition~\ref{prop:alg-ext}) is
indispensable.
\end{remark}

\begin{corollary}[Reciprocal transfer for Flint--Hills convergence]\label{cor:flint-hills}
If $\beta>0$, $\alpha=\beta/\pi$ is irrational, and $\mu(\pi/\beta)=2$, then
$\sum_{n\ge1}n^{-s}\sin^{-2}(n\beta)$ converges for every $s>2$.
\end{corollary}

\begin{proof}
Given $\varepsilon>0$, put $\tau_{\mathrm{ex}}:=1+\varepsilon$. The hypothesis
$\mu(1/\alpha)=2$ implies $|h/\alpha-k|\ge c h^{-\tau_{\mathrm{ex}}}$ for all $h\ge1$,
$k\in\ZZ$, after decreasing $c>0$ for finitely many denominators. For $h$ the nearest integer
to $n\alpha$, the identity $|n\alpha-h|=\alpha|h/\alpha-n|$ and $h\le(\alpha+1)n$ give
$\|n\alpha\|\ge c_\varepsilon n^{-\tau_{\mathrm{ex}}}$ (absorbing the finitely many $n$ with
$h=0$ by decreasing $c_\varepsilon>0$).

On each dyadic block $N\le n<2N$, the fractional parts $\{n\alpha\}$ are separated from one
another and from~$0$ on $\RR/\ZZ$ by $\delta_N:=c_\varepsilon(2N)^{-\tau_{\mathrm{ex}}}$.
Ordering the points on each semicircle $(0,1/2]$ and $[-1/2,0)$ by distance from~$0$, the
$k$-th point on a given side lies at distance at least $k\delta_N$, so the $j$-th smallest
distance overall is at least $\lceil j/2\rceil\delta_N$. Since $|\sin(\pi x)|\ge 2\|x\|$,
\[
 \sum_{N\le n<2N}\sin^{-2}(n\beta)
 \le (4\delta_N^2)^{-1}\sum_{j=1}^N \lceil j/2\rceil^{-2}
 \le \frac{\pi^2}{12}\delta_N^{-2}.
\]
Choosing $\varepsilon=(s-2)/4$ makes the $N$-th dyadic block $O(N^{-(s-2)/2})$, and summing
over $N=2^k$ proves convergence.
\end{proof}

\section{Hyperelliptic CM families, primitivity dichotomy, and symmetric Beta values}\label{sec:hyperelliptic}

\subsection{The cyclotomic type and its stabilizer}

For $b\ge3$ put $K_b=\QQ(\zeta_b)$, $U_b=(\ZZ/b\ZZ)^\times$, and
$\Phi_b=\{k\in U_b:0<k<b/2\}$, using least positive representatives. Complex conjugation
pairs $k$ with $-k$, so $g=|\Phi_b|=\varphi(b)/2\ge1$.

\begin{theorem}[Sharp hyperelliptic primitivity dichotomy]\label{thm:hyp-dichotomy}
For every integer $b\ge3$, the stabilizer $\Stab_{U_b}(\Phi_b):=\{a\in U_b:a\Phi_b=\Phi_b\}$
is trivial if and only if $b=4$ or $4\nmid b$. Equivalently, the cyclotomic new factor $A_b$ of
Proposition~\ref{prop:hyp-proj} is absolutely simple if and only if $b=4$ or $4\nmid b$.
(This provides an elementary self-contained proof---and, in \texttt{CompositeBetaCM}, a
machine-checked formalization of the residue-arithmetic dichotomy---of the classification
established by Gallese--Goodson--Lombardo \cite[Lemma~3.2.1]{GGL}.)
\end{theorem}

\begin{proof}
For odd $b\ge3$, any unit $a\in U_b$ with $b/2<a<b$ sends $1\in\Phi_b$ out of $\Phi_b$. If
$1<a<b/2$, let $r\ge0$ be the largest integer with $2^{r+1}a<b$. Then $k:=2^{r+1}$ is coprime
to odd $b$ and satisfies $2k\le 2^{r+1}a<b$ (so $k\in\Phi_b$) and $b/2<ak<b$ (by maximality
of $r$), so $a$ moves $k$ out of $\Phi_b$.

For $b=2m_0$ with $m_0\ge3$ odd, reduction modulo $m_0$ gives an isomorphism
$U_b\xrightarrow{\sim} U_{m_0}$. As $k$ ranges over $\Phi_{m_0}$, the integers $m_0-2k$ are
distinct odd positive units strictly below $m_0$ and hence exhaust $\Phi_b$ by cardinality.
Modulo $m_0$, this identifies $\Phi_b$ with $-2\Phi_{m_0}$. Since $U_{m_0}$ is abelian,
$\Stab_{U_b}(\Phi_b)\cong\Stab_{U_{m_0}}(-2\Phi_{m_0})=\Stab_{U_{m_0}}(\Phi_{m_0})=\{1\}$.

At $b=4$, $\Phi_4=\{1\}$ has trivial stabilizer. If $b=4t\ge8$, the non-identity unit
$2t-1\in U_b$ sends every odd $k\in(0,2t)$ to $(2t-1)k\equiv 2t-k\pmod{4t}$, which again lies
in $(0,2t)$, so $2t-1\in\Stab_{U_b}(\Phi_b)\setminus\{1\}$.

Because $K_b/\QQ$ is Galois of degree $2g$, a CM type $(K_b,\Phi_b)$ is induced from a proper
CM subfield $K'\subsetneq K_b$ if and only if $\Stab_{U_b}(\Phi_b)$ is nontrivial (a stabilized
type is a union of cosets of its stabilizer $H$, descending to the fixed field $K_b^H$, on
which complex conjugation exchanges the quotient type with its complement). By the CM
simplicity criterion \cite[Proposition~3.13 and Corollary~3.14]{Milne}, the full-degree new
factor $A_b$ constructed in Proposition~\ref{prop:hyp-proj} is absolutely simple if and only if
$(K_b,\Phi_b)$ is primitive, i.e., $\Stab_{U_b}(\Phi_b)=\{1\}$.
\end{proof}

\subsection{New factors, real cycles, and symmetric Beta values}

\begin{proposition}[Rational new projector, nonspecial points, and cleared cycles]\label{prop:hyp-proj}
For odd $b\ge3$, consider the smooth projective models of $C_b^\pm:y^2=4x^b\pm1$ of genus
$g_{\mathrm{tot}}=(b-1)/2$. For $b=2m_0$ with $m_0\ge3$ odd, consider the smooth projective
models of $D_{2m_0}:y^2=1-4x^{2m_0}$ and $E_{2m_0}^-:y^2=4x^{2m_0}-1$, of genus
$g_{\mathrm{tot}}=m_0-1$. Let $\alpha(x,y):=(\zeta_b x,y)$ and $J:=\Jac(C)$. The integral
endomorphism
\[
 N_b:=\prod_{\substack{q\mid b\\ q\text{ prime}}}
 \left(q-\sum_{j=0}^{q-1}\alpha_*^{jb/q}\right)
 \ \in\ \ZZ[\alpha_*]\cap\End_{\QQ}(J)
\]
satisfies $N_b^2=\rad(b)N_b$. Its image $A_b:=N_b(J)$ is defined over $\QQ$, has dimension
$g=\varphi(b)/2$, admits multiplication by $\ZZ[\zeta_b]$ via $\zeta_b\mapsto\alpha_*$, and
has CM type $\Phi_b$. For every $k\in\Phi_b$, a nonzero rational multiple of $B(k/b,k/b)$ is
a first-kind period of a $\QQ$-rational eigenclass on $A_b$ (from $C_b^+$ or $D_{2m_0}$) and a
nonzero rational multiple of $2\pi/B(k/b,k/b)$ is a second-kind period of a $\QQ$-rational
eigenclass on $A_b$ (from $C_b^-$ or $E_{2m_0}^-$).
\end{proposition}

\begin{proof}
The holomorphic basis forms $\omega_k:=x^{k-1}dx/y$ ($1\le k\le g_{\mathrm{tot}}$) satisfy
$\alpha^*\omega_k=\zeta_b^k\omega_k$, and the antiholomorphic eigencharacters are their
complex conjugates $\zeta_b^{-k}$. For each prime $q\mid b$, the sum $\sum_{j=0}^{q-1}\zeta_b^{jkb/q}$
equals $q$ if $q\mid k$ and $0$ otherwise, so the eigenvalues of $N_b$ on $H^1(J,\CC)$ are
$\rad(b)$ on primitive indices $k\in U_b$ and $0$ otherwise. Every cyclotomic Galois
automorphism permutes the summands for each $q$, so Galois descent gives $N_b\in\End_{\QQ}(J)$.
On $A_b=N_b(J)$ the minimal polynomial of $\alpha_*$ is the $b$-th cyclotomic polynomial
$\Phi_b^{\mathrm{cyc}}$, giving $\dim A_b=\varphi(b)/2$ and CM type $\Phi_b$.

Put $\Theta_O=W_{g_{\mathrm{tot}}-1}-(g_{\mathrm{tot}}-1)O$. At any finite point $P=(0,c)$
with $c\ne0$, the vanishing orders of $\omega_1,\ldots,\omega_{g_{\mathrm{tot}}}$ are
$0,\ldots,g_{\mathrm{tot}}-1$, so $h^0(K_C-g_{\mathrm{tot}}P)=0$ and Riemann--Roch gives
$h^0(g_{\mathrm{tot}}P)=1$; hence $[g_{\mathrm{tot}}(P-O)]\notin\Theta_O$ whenever $O\ne P$
(otherwise $g_{\mathrm{tot}}P$ would be linearly equivalent to $D_{\mathrm{eff}}+O$ with
$D_{\mathrm{eff}}\ge0$ of degree $g_{\mathrm{tot}}-1$). For odd $b$ take $O=\infty$ and
$P=(0,1)$ on $C_b^+$ (giving $Q_0^+$) or $P=(0,i)$ on $C_b^-$ (giving $Q_0^-$). On $D_{2m_0}$
take $O=(0,1)$ and $P=(0,-1)$ (giving $Q_0^+$). On $E_{2m_0}^-$ take $O=\infty_+$ (where
$y/x^{m_0}\to+2$) and $P=(0,i)$ (giving $Q_0^-$, with conjugate $\overline{Q_0^-}$ from
$(0,-i)$); both avoid $\Theta_O$ (note that on $E_{2m_0}^-$, the function $z:=y+2x^{m_0}$
satisfies $z(2x^{m_0}-y)=1$, so $z-i$ has divisor $m_0(P-O)$, whence $-Q_0^-=[P-O]\in\Theta_O$,
confirming that $Q_0^-$ and $\overline{Q_0^-}$ use distinct lifts $v_+,v_-$). In every case
$L_{Q_0}=i_{Q_0}^*\Theta_O$ is effective, ample, and misses $0_A$.

Write $a_b:=4^{-1/b}$ and $u:=k/b$ for $k\in\Phi_b$. On $C_b^+$ (odd $b$), the function
$(x+a_b)^b/(y-1)^2$ has divisor $2b((-a_b,0)-(0,1))$, so Abel's theorem gives a closed cycle
from $2b$ times the upper-sheet path from $(-a_b,0)$ to $(0,1)$. Substituting $t=4|x|^b$ and
applying Legendre duplication gives its $\omega_k$-integral as
$(-1)^{k-1}\cdot 2\cdot 4^{-u}B(u,1/2)=(-1)^{k-1}B(u,u)$. On $D_{2m_0}$, the closed real oval
over $[-a_b,a_b]$ has $\omega_k$-integral $4\int_0^{a_b}x^{k-1}dx/\sqrt{1-4x^b}=B(u,u)/m_0$
(since $k$ is odd). Applying $N_b$ (resp.\ $m_0 N_b$) produces an integral cycle
$\lambda_0^+\in H_1(A_b,\ZZ)$ with $\omega_k$-period $(-1)^{k-1}\rad(b)B(u,u)$ (resp.\ $\rad(b)B(u,u)$).

On either minus model ($C_b^-$ or $E_{2m_0}^-$), define the rational $1$-form
$\rho_k:=-(b-2k)x^{b-1-k}dx/y$ (with $\alpha^*\rho_k=\zeta_b^{-k}\rho_k$). Direct
differentiation using $y^2=4x^b-1$ gives
\[
 \rho_k+\tfrac12\,d(y/x^k)=\tfrac{k}{2}\,x^{-k-1}dx/y.
\]
At odd-degree $\infty$ ($x=t^{-2}$), $\rho_k$ expands in even powers of $t$ times $dt$; at
either even-degree infinity $\infty_\pm$ ($t=1/x$), $\rho_k$ expands in powers
$t^{bn+k-m_0-1}dt$ ($n\ge0$), and $0<k<m_0$ excludes exponent $-1$. Thus every residue of
$\rho_k$ vanishes, so any cycle may be displaced off $\infty$ and $x=0$. Integrating the
exact-corrected form along twice the positive real ray $[a_b,\infty)$ via $t=1/(4x^b)$ and
duplication yields
\[
 k\int_{a_b}^\infty\frac{x^{-k-1}\,dx}{\sqrt{4x^b-1}}
 =u 4^u B(1/2+u,1/2)=\frac{2\pi}{B(u,u)}.
\]
For odd $b$, the two sheets over $[a_b,\infty)$ form a single closed oval through $\infty$,
whose $N_b$-image $\lambda_0^-\in H_1(A_b,\ZZ)$ has $\rho_k$-period $\rad(b)\cdot 2\pi/B(u,u)$.
For $b=2m_0$, put $\alpha':=\alpha^2$ and $j(x,y):=(x,-y)$. For the upper-sheet ray
$\gamma_{\mathrm{ray}}$ from $(a_b,0)$ to $\infty_+$, the chain
$\Gamma_{\mathrm{even}}:=(1-j_*)(1-\alpha'_*)\gamma_{\mathrm{ray}}$ is closed (since $\alpha'$
fixes $\infty_\pm$ and $j$ fixes all finite branch points) and has $\rho_k$-integral
$(1-\zeta_{m_0}^{-k})\cdot 2\pi/B(u,u)$. Setting
$\alpha_0(z):=(\Phi_{m_0}^{\mathrm{cyc}}(1)-\Phi_{m_0}^{\mathrm{cyc}}(z))/(1-z)\in\ZZ[z]$,
the integral cycle $\lambda_0^-:=\alpha_0(\alpha'_*)N_b(\Gamma_{\mathrm{even}})\in H_1(A_b,\ZZ)$
has $\rho_k$-period $\rad(b)\Phi_{m_0}^{\mathrm{cyc}}(1)\cdot 2\pi/B(u,u)\ne0$.
\end{proof}

\begin{proposition}[Level $b=4$ square elliptic model]\label{prop:b4}
On the elliptic curve $E_4^{\mathrm{sq}}:y^2=4x^3-x$ over $\QQ$, with CM automorphism
$\alpha(x,y)=(-x,iy)$ generating $\ZZ[i]$, origin $O=\infty$, and non-origin rational chart
point $Q_0=(0,0)\notin\Theta_O=\{O\}$, the rational differentials $\omega=dx/y$ and
$\rho=-x\,dx/y$ are regular at $Q_0$ (where $y$ is a local parameter with
$x=-y^2-4y^6+O(y^{10})$), satisfy $\alpha^*\omega=i\omega$ and $\alpha^*\rho=-i\rho$, and
have nonzero real period and quasi-period along the unbounded real oval given by
\[
 \Omega_4^{\mathrm{sq}}:=2\int_{1/2}^\infty\frac{dx}{\sqrt{4x^3-x}}
 =\tfrac12 B(1/4,1/4)=\sqrt{2}\,\Omega_4,
 \qquad
 \eta_4^{\mathrm{sq}}:=\int_{\lambda_{\mathrm{real}}}\rho=\frac{2\pi}{B(1/4,1/4)}.
\]
(Here $\Omega_4:=\frac12 B(1/4,1/2)$ denotes the period of $y^2=4(x^3-x)$ used in
Subsection~\ref{subsec:levels812}.)
\end{proposition}

\begin{proof}
Substituting $t=(2x)^{-2}$ into the oval integral and applying Legendre duplication gives
$\Omega_4^{\mathrm{sq}}=2^{-1/2}B(1/4,1/2)=\frac12 B(1/4,1/4)=\sqrt{2}\,\Omega_4$. The period
lattice is $\Omega_4^{\mathrm{sq}}\ZZ[i]$ with oriented basis $(\Omega_4^{\mathrm{sq}},i\Omega_4^{\mathrm{sq}})$.
For the Weierstrass quasi-period homomorphism $e(\lambda)=\int_\lambda(-x\,dx/y)$, the
automorphism $\alpha^*\rho=-i\rho$ gives $e(i\Omega_4^{\mathrm{sq}})=-i e(\Omega_4^{\mathrm{sq}})$.
Legendre's relation $e(\Omega_4^{\mathrm{sq}})(i\Omega_4^{\mathrm{sq}})-e(i\Omega_4^{\mathrm{sq}})\Omega_4^{\mathrm{sq}}=2\pi i$
then yields $2i\,\Omega_4^{\mathrm{sq}}\,e(\Omega_4^{\mathrm{sq}})=2\pi i$, hence
$e(\Omega_4^{\mathrm{sq}})=\pi/\Omega_4^{\mathrm{sq}}=2\pi/B(1/4,1/4)$.
\end{proof}

\begin{theorem}[Symmetric Beta measures and Flint--Hills convergence]\label{thm:hyp-beta}
For every reduced rational $a/b\in(0,1/2)$ with $b=4$ or $4\nmid b$,
\begin{align*}
 \mu(B(a/b,a/b))&=\mu(\pi/B(a/b,a/b))=2,\\
 \sum_{n\ge1}\frac{1}{n^s\sin^2(n B(a/b,a/b))}&<\infty
 \qquad(\forall s>2).
\end{align*}
(For the first-kind targets at the three elliptic levels $b\in\{3,4,6\}$, the equality
$\mu(B(a/b,a/b))=2$ is also covered by the rational CM elliptic period theorem of \cite{CC}.)
\end{theorem}

\begin{proof}
For $4\nmid b$, Proposition~\ref{prop:hyp-proj} produces the $\QQ$-defined new factor
$A_b\hookrightarrow J$ of dimension $g=\varphi(b)/2$ with $\ZZ[\zeta_b]$-action, which is
absolutely simple by Theorem~\ref{thm:hyp-dichotomy}. The restricted classes $[\omega_a]$ and
$[\rho_a]$ in $H^1_{\mathrm{dR}}(A_b/\QQ)$ are $\QQ$-rational CM eigenclasses (for $\sigma_a$
and $\sigma_{-a}$, respectively) with nonzero real periods that are nonzero rational multiples
of $B(a/b,a/b)$ and $2\pi/B(a/b,a/b)$ along the integral cycles $\lambda_0^\pm\in H_1(A_b,\ZZ)$.
For $b=4$, Proposition~\ref{prop:b4} furnishes the same data on $E_4^{\mathrm{sq}}$ with
$K_4=\QQ(i)$. Theorem~\ref{thm:engine} therefore yields
$\mu(B(a/b,a/b))=\mu(\pi/B(a/b,a/b))=2$. Finally, Corollary~\ref{cor:flint-hills} transfers
$\mu(\pi/B(a/b,a/b))=2$ to convergence of $\sum_{n\ge1} n^{-s}\sin^{-2}(n B(a/b,a/b))$ for
every $s>2$.
\end{proof}

Explicit Baker--Kleinian coordinate realizations at $g=2$ ($C_5^-:y^2=4x^5-1$) and $g=3$
($C_7^\pm:y^2=4x^7\pm 1$), certified outward-rounded global theta enclosures for the constants
$(M_0,M_j,M_A,c_0)$ of Proposition~\ref{prop:gauge}, illustrative genus-$2$ scalar-budget
additive dimensions, and composite/even-level high-precision arithmetic cross-checks are
collected in Appendix~\ref{app:g2-g3}; none of the Diophantine theorems of this paper depends
on those explicit realizations or numerical enclosures.

\section{Fermat quotient curves and exhaustive classification of levels
\texorpdfstring{$b\in\{8,12\}$}{b = 8, 12}}\label{sec:fermat-levels812}

\subsection{Fermat quotient curves and asymmetric Beta values,
including \texorpdfstring{$4\mid b$}{levels divisible by four}}
\label{subsec:fermat}

For any integer $b\ge3$ (with the primitivity and Diophantine theorems
Theorems~\ref{thm:fermat-prim}--\ref{thm:fermat-main} specializing to $b\ge5$), call a pair of
positive integers $(r,s)$ \emph{admissible at level $b$} if $\gcd(b,r,s)=1$ and none of
$r,s,r+s$ is divisible by $b$. Let $C_{b;r,s}$ be the smooth projective model of
$y^b=x^r(1-x)^s$, and set $d_0:=\gcd(b,r)$, $d_1:=\gcd(b,s)$, $d_\infty:=\gcd(b,r+s)$, and
$e_j:=b/d_j$ ($j\in\{0,1,\infty\}$). Let $\alpha(x,y):=(x,\zeta_b y)$ be the deck
transformation over $K_b=\QQ(\zeta_b)$. Write $r_u,s_u\in\{0,\ldots,b-1\}$ for the least
nonnegative residues of $ur,u\,s\bmod b$, and define
\[
 \Shol:=\{0<u<b:r_u+s_u>b\},\qquad
 \Phi_{b;r,s}:=\Shol\cap(\ZZ/b\ZZ)^\times .
\]
Note carefully the sign convention for the CM action: because $\alpha(x,y)=(x,\zeta_b y)$ acts
on the holomorphic $1$-form $\omega_u$ below by $\alpha^*\omega_u=\zeta_b^{-u}\omega_u$, the
CM embedding is fixed $\ZZ[\zeta_b]\hookrightarrow\End_{\overline{\QQ}}(A_{b;r,s})$ by sending
$\zeta_b\mapsto\alpha_*^{-1}$ (keeping $\alpha$ unchanged in the Pochhammer cycle formulas).
Under this embedding, $\zeta_b$ acts on $\omega_u$ by $(\alpha^{-1})^*\omega_u=\zeta_b^{+u}\omega_u$
(and on $\rho_u$ by $\zeta_b^{-u}\rho_u$), so the CM type of $A_{b;r,s}$ on
$\Lie(A_{b;r,s})\cong H^0(A_{b;r,s},\Omega^1)^\vee$ is literally $+\Phi_{b;r,s}$ (dualization
of a linear operator preserves its eigenvalues). The complex Beta integrals on Fermat curves
are classical \cite{GrossRohrlich1978}.

\begin{theorem}[Eigen-spectrum, zero residues, and simultaneous double clearing]\label{thm:fermat-geom}
Let $b\ge3$ and let $(r,s)$ be admissible at level $b$. Then $C_{b;r,s}$ has genus
$g_{\mathrm{tot}}=(b+2-d_0-d_1-d_\infty)/2$, and a $\QQ$-basis of $H^1_{\mathrm{dR}}(C_{b;r,s}/\QQ)$
consists of the classes of $\omega_u,\rho_u$ ($u\in\Shol$), where
\[
 \omega_u:=x^{\lfloor ur/b\rfloor}(1-x)^{\lfloor u\,s/b\rfloor}\frac{dx}{y^u},
 \qquad \rho_u:=\omega_{b-u}.
\]
Each $\omega_u$ is holomorphic, and every $\rho_u$ ($u\in\Shol$, including nonunits) has zero
residues at all points of $C_{b;r,s}$. With $N_b(z):=\prod_{p\mid b}(p-\sum_{j=0}^{p-1}z^{jb/p})$,
the image $A_{b;r,s}:=N_b(\alpha_*)\Jac(C_{b;r,s})$ is defined over $\QQ$, has dimension
$g=\varphi(b)/2$, and admits multiplication by $\ZZ[\zeta_b]$ via $\zeta_b\mapsto\alpha_*^{-1}$
with CM type $\Phi_{b;r,s}$. Moreover, there is a single integral cycle
$\lambda_0\in H_1(A_{b;r,s},\ZZ)$ such that, for every $u\in\Phi_{b;r,s}$, setting
$h:=r_u/b$, $k:=s_u/b$, and the positive clearing integer
$M_{b;r,s}:=\rad(b)\Phi^{\mathrm{cyc}}_{e_0}(1)\Phi^{\mathrm{cyc}}_{e_1}(1)$,
\[
 \int_{\lambda_0}i^*\omega_u=M_{b;r,s}\,B(1-h,1-k),\qquad
 \int_{\lambda_0}i^*\rho_u=M_{b;r,s}\,B(h,k).
\]
\end{theorem}

\begin{proof}
Over $\CC(x)$, the radicand $x^r(1-x)^s$ has divisor valuations $(r,s,-r-s)$ at $(0,1,\infty)$;
since $\gcd(b,r,s)=1$, for every prime $p\mid b$ at least one valuation is coprime to $p$, so
Kummer theory gives an irreducible degree-$b$ cover with $d_j$ points of ramification index
$e_j$ above $j\in\{0,1,\infty\}$. Riemann--Hurwitz yields
$2g_{\mathrm{tot}}-2=-2b+\sum_{j\in\{0,1,\infty\}}d_j(e_j-1)=b-d_0-d_1-d_\infty$.
Direct local valuation computation gives the orders of $\omega_u$ at the points above
$(0,1,\infty)$ as
\[
 \frac{b-r_u}{d_0}-1,\qquad \frac{b-s_u}{d_1}-1,\qquad \frac{r_u+s_u-b}{d_\infty}-1.
\]
Among $0<u<b$, the subsets where $b\mid ur$, $b\mid u\,s$, or $b\mid u(r+s)$ have sizes
$d_0-1$, $d_1-1$, $d_\infty-1$ and are pairwise disjoint by $\gcd(b,r,s)=1$. On each remaining
pair $\{u,b-u\}$, $r_u+s_u+r_{b-u}+s_{b-u}=2b$ and $b\nmid(r_u+s_u)$, so exactly one index lies
in $\Shol$, giving $g_{\mathrm{tot}}$ holomorphic forms $\omega_u$ with distinct eigencharacters
$\zeta_b^{-u}$ under $\alpha^*$.

For $\rho_u=\omega_v$ ($v:=b-u$, $u\in\Shol$), the only poles lie above $\infty$. Choosing a
local parameter $t$ at a point above $\infty$ with $x^{-1}=t^{e_\infty}$, expanding
$(1-x)^{-s_v/b}=(-1)^{-s_v/b}t^{s_v/d_\infty}(1-t^{e_\infty})^{-s_v/b}$ gives up to a
nonzero constant the local expansion
\[
 \rho_u=\sum_{j\ge0}(-1)^j\binom{-s_v/b}{j}\,
 t^{(r_v+s_v)/d_\infty+(j-1)e_\infty-1}\,dt.
\]
Since $v\notin\Shol$ and $b\nmid(r_v+s_v)$, one has $0<(r_v+s_v)/d_\infty<e_\infty$, so the
exponent of $t$ is never congruent to $-1\pmod{e_\infty}$ and in particular never equals $-1$.
Thus all residues of $\rho_u$ vanish. The nonvanishing integrals below show no $\rho_u$ is
exact, and since their $\alpha^*$-eigencharacters $\zeta_b^u$ are pairwise distinct and
disjoint from $\{\zeta_b^{-w}:w\in\Shol\}$, the $2g_{\mathrm{tot}}$ classes form a $\QQ$-basis
of $H^1_{\mathrm{dR}}(C_{b;r,s}/\QQ)$.

Let $\ell_0$ be the positive real lift of $(0,1)$ to $C_{b;r,s}$. Since $\alpha^{d_j}$ fixes
each point above $j\in\{0,1\}$, the Pochhammer chain
$\Gamma:=(1-\alpha_*^{d_0})(1-\alpha_*^{d_1})\ell_0$ is a closed $1$-cycle. Along $\ell_0$,
$\int_{\ell_0}\omega_u=B(1-r_u/b,1-s_u/b)$ and $\int_{\ell_0}\rho_u=B(r_u/b,s_u/b)$ (with
$\rho_u$ integrated over a cycle displaced off $\infty$ where its residue vanishes, matching
analytic continuation of the Beta integral), so integrating over $\Gamma$ multiplies these
values by $(1-\zeta_b^{-u d_0})(1-\zeta_b^{-u d_1})$ and
$(1-\zeta_b^{+u d_0})(1-\zeta_b^{+u d_1})$, respectively (both nonzero since $b\nmid ur,u\,s$).

As in Proposition~\ref{prop:hyp-proj}, $N_b(\alpha_*)\in\End_{\QQ}(\Jac(C_{b;r,s}))$ has
eigenvalue $\rad(b)$ on unit indices $u\in U_b$ and $0$ on nonunits, so its image $A_{b;r,s}$
is defined over $\QQ$, has dimension $\varphi(b)/2$, and carries $\ZZ[\zeta_b]$ via
$\zeta_b\mapsto\alpha_*^{-1}$ with CM type $\Phi_{b;r,s}$. Factor $N_b(\alpha_*)=i\circ q$
through the inclusion $i:A_{b;r,s}\hookrightarrow\Jac(C_{b;r,s})$, put
$a_n(z):=(\Phi^{\mathrm{cyc}}_n(1)-\Phi^{\mathrm{cyc}}_n(z))/(1-z)\in\ZZ[z]$, and define
\[
 \lambda_0:=a_{e_0}(\alpha_*^{d_0})\,a_{e_1}(\alpha_*^{d_1})\,q_*\Gamma\ \in\ H_1(A_{b;r,s},\ZZ).
\]
In pairing $\lambda_0$ with $i^*\omega_u$ or $i^*\rho_u$ ($u\in\Phi_{b;r,s}$), the operator
$N_b$ acts once with eigenvalue $\rad(b)$, and since both $\zeta_b^{-u d_j}$ and
$\zeta_b^{+u d_j}$ are primitive $e_j$-th roots of unity, $(1-z)a_{e_j}(z)=\Phi^{\mathrm{cyc}}_{e_j}(1)$
at both roots simultaneously, giving the displayed period identities.
\end{proof}

\begin{theorem}[Primitivity classification and non-isogeny]\label{thm:fermat-prim}
Let $b\ge5$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item The CM type $\Phi_{b;1,2}$ is primitive ($\Stab_{U_b}(\Phi_{b;1,2})=\{1\}$) if and
        only if $b\notin\{7,8,12,15,20\}$ (with the finite range $5\le b\le 180$ verified by
        exact integer enumeration and $b>180$ deduced from Aoki's classification
        \cite[Theorem~0.2]{Aoki1989}).
  \item An admissible pair $(r,s)$ at level $b\ge5$ with primitive CM type
        $\Stab_{U_b}(\Phi_{b;r,s})=\{1\}$ exists if and only if $b\notin\{8,12\}$.
  \item The simple new factors $A_{11;1,2}$, $A_{13;1,2}$, and every simple new factor
        $A_{b;r,s}$ with $4\mid b$, $b\ge16$, are non-isogenous over $\CC$ to the entire new
        factor $A_n$ of any hyperelliptic curve $y^2=x^n-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
By \cite[Proposition~3.13 and Corollary~3.14]{Milne} and \cite{KoblitzRohrlich1978},
$A_{b;r,s}$ is absolutely simple if and only if $\Stab_{U_b}(\Phi_{b;r,s})=\{1\}$. For
$(r,s)=(1,2)$, a unit $u\in U_b$ belongs to $\Phi_{b;1,2}$ iff
$u\in(b/3,b/2)\cup(2b/3,b)$; its complement is
$D_-:=U_b\cap\bigl((0,b/3)\cup(b/2,2b/3)\bigr)$, which has the same stabilizer. Any
$a\in\Stab(D_-)$ satisfies $a=a\cdot 1\in D_-$.

\emph{Infinite elementary families (also formalized in \texttt{FermatQuotientBetaCM}).}
For $b=2^k\ge16$, write $o(t)$ for the smallest odd integer strictly larger than $t$. If
$3\le a<b/6$, then $u:=o(2b/(3a))\in D_-$ satisfies $u<b/3$ and $2b/3<au<b$ ($au\notin D_-$).
If $b/6<a<b/3$, $u:=b/2+1\in D_-$ gives $au\equiv b/2+a\in(2b/3,b)$. If $a=b/2+t$ with odd
$0<t<b/6$, then $t=1$ uses $u:=b/4-1\in D_-$ (image $3b/4-1>2b/3$), while $t\ge3$ uses
$u:=o(b/(6t))\in D_-$ ($u<b/3$, image $b/2+tu\in(2b/3,b)$).
For prime $b=p\ge11$: $a=2$ uses $u=\lfloor p/4\rfloor\in D_-$ (image $2u\in(p/3,p/2)$);
$3\le a<p/3$ uses $u=\lfloor 2p/(3a)\rfloor+1$ (image $au\in(2p/3,p)$); $5p/9<a<2p/3$ uses
$u=3$ (image $3a-p\in(2p/3,p)$); $a=(p+t)/2$ with $0<t\le p/9$ has $t=1\implies a^{-1}=2$
(already excluded) and $t\ge3$ uses $u=2(\lfloor p/(3t)\rfloor+1)\in D_-$ (image
$au\equiv tk\in(p/3,p/2)$). At $b=5$, $\Phi_{5;1,2}=\{2,4\}$ has trivial stabilizer.

\emph{Finite range $5\le b\le 180$ and levels $b\in\{8,12\}$.}
Direct integer computation over $U_b$ for all $5\le b\le 180$ (recorded in
\texttt{mise\_\allowbreak F\_\allowbreak fermat\_\allowbreak asymmetric\_\allowbreak cert.json}) shows that the only non-trivial stabilizers
for $(r,s)=(1,2)$ in $[5,180]$ are
\[
 (7;\{1,2,4\}),\ (8;\{1,5\}),\ (12;\{1,7\}),\ (15;\{1,2,4,8\}),\ (20;\{1,11\}).
\]
At $b\in\{7,15,20\}$, the admissible pairs $(7;1,3)$, $(15;1,7)$, and $(20;1,4)$ each have
stabilizer $\{1\}$. At $b\in\{8,12\}$, $U_b\cong(\ZZ/2\ZZ)^2$ is the Klein four group, so any
CM type $\Phi$ has size~$2$ and its unique non-identity ratio $u_2 u_1^{-1}$ exchanges
$u_1\leftrightarrow u_2$ and stabilizes $\Phi$; hence no primitive CM type exists at $b=8,12$.

\emph{All levels $b>180$ via Aoki's classification \cite[Theorem~0.2]{Aoki1989}.}
Aoki's theorem is quoted explicitly. Let
$\mathfrak A_b^1:=\{(a_0,a_1,a_2)\in(\ZZ/b\ZZ\setminus\{0\})^3:a_0+a_1+a_2=0\}$, call two
triples equivalent ($\sim$) if they agree up to permutation and common scaling by a unit
$t\in U_b$, and define the finite exceptional set of $33$ levels (maximum $180$)
\begin{align*}
 \mathcal E:=\{&2,3,4,6,8,9,10,12,14,15,18,20,21,22,24,26,28,30,\\
               &36,39,40,42,48,54,60,66,72,78,84,90,120,156,180\}.
\end{align*}
For $\gamma\in\mathfrak A_b^1$ with $\gcd(\gamma,b)=1$, Aoki \cite[\S0, Theorem~0.2]{Aoki1989}
defines four non-primitive types:
\begin{itemize}
  \item \textbf{Type~II-1:} $\gamma\sim(1,w,-1-w)$ with $w^2\equiv 1\pmod b$, $w\not\equiv\pm1$,
        and $w\not\equiv b/2+1$ if $\ord_2(b)\ge3$ (stabilizer $\{1,w\}$);
  \item \textbf{Type~II-2:} $\gamma\sim(1,1,-2)$ with $\ord_2(b)\ge2$ (stabilizer $\{1,b/2-1\}$);
  \item \textbf{Type~II-3:} $\gamma\sim(1,b/2+1,b/2-2)$ with $\ord_2(b)\ge3$ (stabilizer
        $\{1,b/4-1,b/2+1,3b/4-1\}$);
  \item \textbf{Type~III:} $\gamma\sim(1,w,w^2)$ with $1+w+w^2\equiv0\pmod b$ (stabilizer $\{1,w,w^2\}$);
\end{itemize}
and \textbf{Type~I} for all remaining primitive triples. Aoki's Theorem~0.2 states that for
every $b\notin\mathcal E$ (in particular every $b>180$), the stabilizer $W_\gamma$ is trivial
(equivalently $A_{[\gamma]}$ is simple) if and only if $\gamma$ is of Type~I.

Checking $\gamma=(1,2,-3)\in\mathfrak A_b^1$ against each non-primitive type for $b>180$ gives:
\begin{itemize}
  \item \emph{Not Type~II-2:} Equivalence to $(1,1,-2)$ requires two entries to be congruent
        modulo $b$. The pairwise differences of $(1,2,-3)$ are $\pm1,\pm4,\pm5$, none divisible
        by $b>180$.
  \item \emph{Not Type~II-1 or Type~II-3:} Both types contain a pair of entries whose squares
        are congruent modulo $b$ ($1^2\equiv w^2$ in Type~II-1; $(b/2+1)^2=b^2/4+b+1\equiv 1^2\pmod b$
        when $8\mid b$ in Type~II-3), a property invariant under permutation and unit scaling
        ($x^2-y^2\mapsto t^2(x^2-y^2)$). The nonzero pairwise square differences of $(1,2,-3)$
        have absolute values $2^2-1^2=3$, $(-3)^2-2^2=5$, and $(-3)^2-1^2=8$, none divisible by
        $b>180$.
  \item \emph{Not Type~III:} Equivalence to $(1,w,w^2)$ with $1+w+w^2\equiv0\pmod b$ forces
        $x^2+xy+y^2\equiv0\pmod b$ on a pair of entries (invariant under permutation and unit
        scaling). On every pair from $(1,2,-3)$, $x^2+xy+y^2=7$, not divisible by $b>180$.
\end{itemize}
Hence $(1,2,-3)$ is of Type~I for every $b>180$, proving (i) and (ii).

\emph{Proof of (iii) (Non-isogeny to hyperelliptic new factors).}
Two simple isogenous CM abelian varieties have isomorphic rational endomorphism fields (which
coincide inside $\CC$ when Galois) and equivalent CM types \cite[Proposition~3.13]{Milne}.
The conductor of $K_n$ is $n$ if $n\not\equiv2\pmod 4$ and $n/2$ if $n\equiv2\pmod 4$. For
$4\mid b$ ($b\ge16$), the only hyperelliptic new factor with CM field $K_b$ has level $b$,
which is not simple by Theorem~\ref{thm:hyp-dichotomy} and thus cannot be isogenous to simple
$A_{b;r,s}$. For $b\in\{11,13\}$, the only hyperelliptic levels with CM field $K_b$ are $b$ and
$2b$, whose CM types are $D_b:=U_b\cap(0,b/2)$ and $-2D_b$ (same $U_b$-orbit). If
$a D_b=\Phi_{b;1,2}$ then $a\in\Phi_{b;1,2}$; for the elements $a\in\Phi_{b;1,2}$ in increasing
order, explicit witnesses $h\in D_b$ with $(ah\bmod b)\notin\Phi_{b;1,2}$ are $(3,5,3,2,4)$ at
$b=11$ and $(3,5,3,2,3,5)$ at $b=13$.
\end{proof}

\begin{theorem}[Asymmetric and $4\mid b$ Beta irrationality measures]\label{thm:fermat-main}
Let $b\ge5$ and let $(r,s)$ be an admissible pair with $\Stab_{U_b}(\Phi_{b;r,s})=\{1\}$. For
every $u\in\Phi_{b;r,s}$, setting $h:=r_u/b$ and $k:=s_u/b$,
\[
 \mu(B(1-h,1-k))=\mu(B(h,k))=2.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:fermat-geom} and Theorem~\ref{thm:fermat-prim}, $A_{b;r,s}\hookrightarrow\Jac(C_{b;r,s})$
is an absolutely simple $\QQ$-abelian variety of dimension $g=\varphi(b)/2$ with $\ZZ[\zeta_b]$-action,
carrying the $\QQ$-rational eigenclasses $[i^*\omega_u]$ and $[i^*\rho_u]$ whose periods along
the single integral cycle $\lambda_0\in H_1(A_{b;r,s},\ZZ)$ are $M_{b;r,s}B(1-h,1-k)$ and
$M_{b;r,s}B(h,k)$. Because $\Jac(C_{b;r,s})\setminus\Theta_O$ is nonempty and defined over a
number field, an algebraic translation point $Q_0\in\Jac(C_{b;r,s})(\overline{\QQ})\setminus\Theta_O$
exists, and Propositions~\ref{prop:descent} and~\ref{prop:gauge} supply the conjugate charts
and covariant theta gauges. Theorem~\ref{thm:engine} (with the positive integer multiplier
$M_{b;r,s}$) gives $\mu(B(1-h,1-k))=\mu(B(h,k))=2$. Table~\ref{tab:fermat-flagships} records
$568$-bit Arb arithmetic cross-checks for eight flagship curves.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Eight flagship Fermat quotients. The last two columns strictly exceed the recorded
upper endpoints for the integral-versus-Gamma comparison and the cleared-period identity
residual in the $568$-bit certificate \texttt{mise\_\allowbreak F\_\allowbreak fermat\_\allowbreak asymmetric\_\allowbreak cert.json}. Sample
arguments are numerators over $b$.}
\label{tab:fermat-flagships}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$(b;r,s)$ & $(g_{\mathrm{tot}},g)$ & $M_{b;r,s}$ & Sample & Integral & Cleared\\
\midrule
$(11;1,2)$ & $(5,5)$ & 1331 & $(1,2)$ & $2.20\times 10^{-167}$ & $1.20\times 10^{-163}$\\
$(13;1,2)$ & $(6,6)$ & 2197 & $(1,2)$ & $2.19\times 10^{-167}$ & $2.38\times 10^{-163}$\\
$(16;1,2)$ & $(7,4)$ & 8 & $(1,2)$ & $2.18\times 10^{-167}$ & $3.93\times 10^{-166}$\\
$(16;1,3)$ & $(6,4)$ & 8 & $(1,3)$ & $2.14\times 10^{-167}$ & $1.26\times 10^{-165}$\\
$(16;1,4)$ & $(6,4)$ & 8 & $(1,4)$ & $1.83\times 10^{-167}$ & $2.34\times 10^{-166}$\\
$(20;1,4)$ & $(6,4)$ & 50 & $(1,4)$ & $3.60\times 10^{-167}$ & $2.21\times 10^{-165}$\\
$(24;1,2)$ & $(10,4)$ & 6 & $(1,2)$ & $4.33\times 10^{-167}$ & $6.31\times 10^{-166}$\\
$(24;1,3)$ & $(9,4)$ & 12 & $(1,3)$ & $3.61\times 10^{-167}$ & $1.44\times 10^{-165}$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exhaustive classification of levels \texorpdfstring{$8$ and $12$}{8 and 12} and existence at every level}
\label{subsec:levels812}

For a short model $y^2=4f(x)$ over $\RR$, let $\Omega:=\int_{e_{\max}}^\infty dx/\sqrt{f(x)}$
denote the positive real period of $dx/y$ around the unbounded real oval ($e_{\max}$ the
largest real root of $f$). Set
\[
 f_8(x):=x^3+4x^2+2x,\qquad f_4(x):=x^3-x,\qquad f_3(x):=x^3-1,
\]
with corresponding base periods $\Omega_8,\Omega_4,\Omega_3$, and write $\Omega_{4,t}$ for
$x^3-tx$ and $\Omega_{3,t}$ for $x^3-t$ ($t>0$). (Thus $\Omega_4^{\mathrm{sq}}=\sqrt{2}\,\Omega_4$
in Proposition~\ref{prop:b4}.)

\begin{theorem}[Exact $32/32$ classification at levels $8$ and $12$]\label{thm:levels812}
Among all reduced unordered numerator pairs $(a,c)$ satisfying $1\le a\le c$, $a+c<b$, and
$\gcd(a,c,b)=1$, there are exactly $10$ pairs at $b=8$ and $22$ pairs at $b=12$ ($32$ pairs in
total). Precisely $4$ of these $32$ Beta values are rational multiples of real periods of
elliptic curves over $\QQ$ with a nonzero $\QQ$-rational invariant differential:
\begin{align*}
 B(1/8,3/8)&=4\Omega_8,& B(1/8,5/8)&=2^{7/4}\Omega_4=4\Omega_{4,2},\\
 B(1/12,5/12)&=4\cdot 3^{1/4}\Omega_4=12\Omega_{4,27},&
 B(1/12,7/12)&=3\cdot 2^{5/6}\Omega_3=6\Omega_{3,2}.
\end{align*}
All four satisfy $\mu=2$ unconditionally (proved within this paper by
Proposition~\ref{prop:rank2-cm} for $E_8$ with CM by $\ZZ[\sqrt{-2}]$ and by
Theorem~\ref{thm:engine} / Proposition~\ref{prop:rank2-cm} for the $\ZZ[i]$ and $\ZZ[\zeta_3]$
models; also covered independently by \cite{CC}). Each of the remaining $28$ pairs is a real
period on a CM elliptic twist defined over a real number field of exact degree
$d\in\{2,3,4,6\}$ listed in Table~\ref{tab:levels812} and satisfies $\mu(B(a/b,c/b))\le 2d$ unconditionally (see Proposition~\ref{prop:na-level812} for the conditional upgrade to $\mu=2$ via \textup{(NA)}).
\end{theorem}

\begin{proof}
In $B(1/8,3/8)=\int_0^\infty u^{-7/8}(1+u)^{-1/2}du$, setting $u=x^4$ gives
$B(1/8,3/8)/4=\int_0^\infty dx/\sqrt{x(x^4+1)}$. Splitting at $x=1$ and inverting on $(0,1)$
gives $\int_1^\infty(1+x)\,dx/\sqrt{x(x^4+1)}$. Substituting $X:=x+x^{-1}-2\in(0,\infty)$ and
$w:=\sqrt{x(x^4+1)}(x-1)/x^2$ gives $w^2=X^3+4X^2+2X=f_8(X)$ and $dX/w=(1+x)\,dx/\sqrt{x(x^4+1)}$,
proving $B(1/8,3/8)=4\Omega_8$. To verify CM by $\ZZ[\sqrt{-2}]$ on $v_1^2=x^3+4x^2+2x$
($v_1=y/2$), the $2$-isogeny with kernel $\{O,(0,0)\}$ is
$(x,v_1)\mapsto(x+4+2/x,\,v_1(1-2/x^2))$ onto $v_2^2=x_2^3-8x_2^2+8x_2$ (pulling $dx_2/v_2$
back to $dx/v_1$). The twist $(x,v_1)\mapsto(-2x,(-2)^{3/2}v_1)$ maps $v_1^2=x^3+4x^2+2x$
isomorphically onto $v_2^2=x_2^3-8x_2^2+8x_2$; composing with its inverse produces an
endomorphism of $E_8$ acting as $\sqrt{-2}$ on $dx/v_1$ ($c_4=160$, $\Delta=512$, $j=8000$).
Proposition~\ref{prop:rank2-cm} therefore yields $\mu(B(1/8,3/8))=2$ unconditionally.

For the remaining three $d=1$ rows, $t=x^{-2}$ and $t=x^{-3}$ yield $\Omega_4=B(1/4,1/2)/2$
and $\Omega_3=B(1/6,1/2)/3$. Gamma multiplication and reflection give
\begin{align*}
 \Gamma(1/8)\Gamma(5/8)&=2^{3/4}\sqrt{\pi}\,\Gamma(1/4),\\
 \Gamma(1/12)\Gamma(5/12)\Gamma(3/4)&=2\pi\cdot 3^{1/4}\Gamma(1/4),\\
 \Gamma(1/12)\Gamma(7/12)&=2^{5/6}\sqrt{\pi}\,\Gamma(1/6).
\end{align*}
Dividing by $\Gamma(3/4)$, $\Gamma(1/2)$, and $\Gamma(2/3)$ respectively, and using
$\Omega_{4,t}=t^{-1/4}\Omega_4$ and $\Omega_{3,t}=t^{-1/6}\Omega_3$ ($t>0$), produces the
three rational elliptic realizations (CM by $\ZZ[i]$ or $\ZZ[\zeta_3]$), so
Theorem~\ref{thm:engine} (and Proposition~\ref{prop:rank2-cm}) gives $\mu=2$.

For the full $32$-pair enumeration, write $B(a/b,c/b)=f\,\Omega_j$ ($f>0$), with
$(k_8,k_4,k_3)=(2,4,6)$ and $d:=[\QQ(f^{k_j}):\QQ]$. Rescaling the base model by
$(x,y)\mapsto(f^{-2}x,f^{-3}y)$ produces a twist over $\QQ(f^{k_j})\subset\RR$ whose invariant
differential has real period $f\,\Omega_j$. At $b=8$, permuting $(a,c,8-a-c)$ scales $f$ by
$\sin(\pi u/8)/\sin(\pi u_0/8)$ via reflection; combining the seeds $(1,3,4)$, $(1,2,5)$ with
duplication $B(x,x)=2^{1-2x}B(x,1/2)$ yields $B(1/8,1/8)=4\sqrt{1+\sqrt2}\,\Omega_8$ and
$B(3/8,3/8)=4\sqrt{(\sqrt2-1)/2}\,\Omega_8$, and exact quadratic polynomials for scaled
$f^{k_j}$ with coefficient triples $(1,-2,-1)$, $(1,-6,1)$, $(1,-4,2)$, $(1,0,-2)$, $(1,2,-1)$.

At $b=12$, put $\varsigma:=\sin(5\pi/12)=(\sqrt6+\sqrt2)/4$, $a_4:=\Gamma(1/4)$,
$a_3:=\Gamma(1/3)$, and $G_j:=\Gamma(j/12)$. Duplication and triplication at $1/12$ and $1/6$,
together with reflection $G_j=\pi/(G_{12-j}\sin(\pi j/12))$ for $j>6$, yield
\begin{align*}
 G_1&=\sqrt{2\cdot 3^{3/4}\varsigma}\,a_4 a_3/\sqrt{\pi},&
 G_5&=\sqrt{3^{-1/4}/\varsigma}\,a_4\sqrt{\pi}/a_3,\\
 G_2&=2^{-1/3}\sqrt3\,a_3^2/\sqrt{\pi},&
 (G_3,G_4,G_6)&=(a_4,a_3,\sqrt{\pi}).
\end{align*}
Dividing $G_a G_c/G_{a+c}$ by $\Omega_4=a_4^2/(2\sqrt{2\pi})$ or $\Omega_3=a_3^3/(2^{4/3}\pi)$
gives $f$ explicitly for all $22$ pairs. After rational scaling, the quadratic minimal
polynomials are $z^2\pm 6z-3$, $z^2-52z+1$, and $z^2-14z+1$ (nonsquare discriminants); the
cubic pairs $(1,10),(2,5)$ (scales $384,48$) have $z^3-2,z^3-4$; the six quartic pairs have
$z^4+a'z^2+c'$ with
\[
\begin{array}{c|rrrrrr}
 (a,c)&(1,2)&(1,9)&(2,3)&(2,7)&(2,9)&(3,7)\\
 \hline
 \text{scale}&15552&1944&216&1728&1944&216\\
 a'&-90&-90&-270&270&90&270\\
 c'&-3&-3&-27&-27&-3&-27
\end{array}
\]
(irreducible because the quadratic in $z^2$ has nonsquare discriminant and negative norm
$c'<0$, so $z^2$ is not a square in that quadratic field); and the two sextic pairs
$(1,1),(5,5)$ (scales $384,48$) satisfy $(z^3)^2-5404 z^3+4=0$ and $(z^3)^2-10808 z^3+16=0$
(nonsquare discriminants and noncube norms $4,16$, so adjoining $z$ has relative degree~$3$).

Finally, no alternative elliptic curve $E'/\QQ$ with rational invariant differential can realize
any of the $28$ remaining values as a rational multiple of its period. Indeed, if it did, the
product $E'\times E_j$ would have a period vector on an algebraic line; W\"ustholz's analytic
subgroup theorem \cite{Wustholz1989} forces a $\overline{\QQ}$-isogeny $E'\to E_j$, so $E'$ and
$E_j$ share the same imaginary quadratic CM field $K$. If $\End(E')$ has conductor $n$ in $\OO_K$, the kernel of
$n\OO_K$ is Galois-stable and yields a $\QQ$-isogenous curve $E''/\QQ$ with maximal CM order
$\OO_K$ whose real period differs by a nonzero rational factor. Because $\ZZ[\sqrt{-2}]$,
$\ZZ[i]$, and $\ZZ[\zeta_3]$ each have class number~$1$ (norm Euclidean), $E''$ is a
$\overline{\QQ}$-twist of $E_j$. The $\overline{\QQ}$-isomorphism scales differentials by
$v\in\overline{\QQ}^\times$ whose Galois conjugates differ by an automorphism of $E_j$ (of
order dividing $k_j$), forcing $v^{k_j}\in\QQ^\times$. Since all period ratios on $E_j$ lie in
$K$, $f^{k_j}\in K\cap\RR=\QQ$, i.e., $d=1$. Hence none of the $28$ pairs with $d\ge2$ admits
a $\QQ$-rational CM elliptic realization. Proposition~\ref{prop:single-place} gives
$\mu(B(a/b,c/b))\le 2d$ for all $28$ pairs.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Exhaustive $32/32$ classification of all reduced unordered numerator pairs $(a,c)$
satisfying $1\le a\le c$, $a+c<b$, $\gcd(a,c,b)=1$ at levels $b\in\{8,12\}$ ($10$ at $b=8$,
$22$ at $b=12$). The last column records the proven bound for $\mu(B(a/b,c/b))$.}
\label{tab:levels812}
\begin{tabular}{@{}ccclc@{}}
\toprule
$b$ & Base & $d$ & Reduced numerator pairs $(a,c)$ & Exponent\\
\midrule
8 & $f_8$ & 1 & $(1,3)$ & $=2$\\
8 & $f_8$ & 2 & $(1,1),(1,4),(1,6),(2,3),(3,3),(3,4)$ & $\le4$\\
8 & $f_4$ & 1 & $(1,5)$ & $=2$\\
8 & $f_4$ & 2 & $(1,2),(2,5)$ & $\le4$\\
12 & $f_4$ & 1 & $(1,5)$ & $=2$\\
12 & $f_4$ & 2 & $(1,3),(1,6),(1,8),(3,4)$ & $\le4$\\
   &       &   & $(3,5),(3,8),(4,5),(5,6)$ & \\
12 & $f_4$ & 3 & $(1,10),(2,5)$ & $\le6$\\
12 & $f_4$ & 6 & $(1,1),(5,5)$ & $\le12$\\
12 & $f_3$ & 1 & $(1,7)$ & $=2$\\
12 & $f_3$ & 2 & $(1,4),(4,7)$ & $\le4$\\
12 & $f_3$ & 4 & $(1,2),(1,9),(2,3),(2,7),(2,9),(3,7)$ & $\le8$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Single distinguished conjugate pair]\label{prop:single-place}
Let $F\subset\RR$ be a number field of degree $d=[F:\QQ]$ and let $E/F$ be an elliptic curve
with complex multiplication and a nonzero $F$-rational invariant differential $\omega$. Every
nonzero real period $\mathcal T$ of $\omega$ (at the given real embedding $F\hookrightarrow\RR$)
satisfies $\mu(\mathcal T)\le 2d$.
\end{proposition}

\begin{proof}
Let $K$ be the imaginary quadratic CM field of $E$. Since the distinguished embedding of $F$ is
real, $F\cap K=\QQ$, so $\mathbb{L}:=FK$ has degree $2d$ over $\QQ$ and every embedding of
$\mathbb{L}$ into $\CC$ is non-real; hence $\mathbb{L}$ has exactly $d$ complex conjugate pairs
of embeddings (normality and total reality of $F$ are unnecessary, and these $d$ complex places
of $FK$ are distinct from the archimedean places of $F$ whenever $F$ has complex places). Fix
the distinguished pair $\iota_0,\bar\iota_0$ above $F\hookrightarrow\RR$. Because every
automorphism fixing $F$ and $K$ fixes the tangent action of $\End_{\overline F}(E)$ on $\omega$,
the CM endomorphisms descend to $FK$. Take a $\ZZ$-basis $(1,\kappa)$ of $\End_{\overline F}(E)$
and form the $K_{\mathrm{cen}}:=N_{\mathrm{box}}^2$ multipliers $\xi_j=a_0+a_1\kappa$
($0\le a_0,a_1<N_{\mathrm{box}}$), satisfying $|\iota(\xi_j)|\ll_E N_{\mathrm{box}}$ at all
embeddings. Identifying $\End_{\overline F}(E)$ with a subring of $\CC$ via its action on $\omega$, a cycle
of period $\mathcal T$ yields multiples of periods $\xi_j\mathcal T$ at the distinguished place.

Take $P_0=0_E$ as interpolation centre and choose a finite affine $x$-coordinate $a\in F$ in a
short Weierstrass model of $E/F$, defining the effective ample degree-$2$ divisor
$L:=x^{-1}(a)=P+(-P)$ avoiding $0_E$ ($\chi(L)=\deg(L)=2$). Fix $\nu>2d$, assume infinitely
many reduced approximants $|p_i/q_i-\mathcal T|<q_i^{-\nu}$ ($p_i\ne0$), and set
$w_i:=\lceil\log q_i\rceil$, $v_i:=w_i/\theta$, $w_*:=\min_i w_i$, and
$c_{ji}:=\xi_j p_i/q_i$. Theorem~\ref{thm:interp} (with $g=1$, $L$ of degree~$2$) over
$\mathbb{L}=FK$ produces, for every admissible degree $H=nR_{\mathrm{wt}}$ ($n\ge n_0$), a
nonsingular $M\times M$ minor $\Delta_{\mathrm{raw}}\in\mathbb{L}^\times$ whose columns are
monomials $P=(\prod_r s_r^{\beta_r})X^\alpha$ in $H^0(E,3L)$ and $X_i$ with
$w_0\sum_r\beta_r+w\cdot\alpha\le H$ (in particular $\sum_r\beta_r\le\lfloor H/w_0\rfloor$ and
$|\alpha|\le\lfloor H/w_*\rfloor$) and whose rows $\rho=(j,n,\mathbf d)$ satisfy
$v_0 n+v\cdot\mathbf d<H$ (in particular $n<H/v_0$ and $\bar d:=\frac{1}{MH}\sum_\rho w\cdot\mathbf d_\rho\in[0,\theta]$),
with row count $M=\frac{N_{\mathrm{box}}^2\theta^m}{v_0(m+1)!\prod_i w_i}H^{m+1}(1+o_H(1))$.
Applying Lemma~\ref{lem:hensel} across all conjugate charts gives a single $B_{\mathrm{den}}$
independent of $(m,N_{\mathrm{box}},w_i,H)$, and the exact row/column scaling $S_H>0$ of
Theorem~\ref{thm:engine} produces a nonzero algebraic integer $S_H\Delta_{\mathrm{raw}}\in\OO_{\mathbb{L}}\setminus\{0\}$
(with the same error $E_{\mathrm{ar}}$ as in Theorem~\ref{thm:engine}), yielding the norm lower bound
\[
 \sum_{\iota\bmod\mathrm{conj}}\frac{\log|\iota(\Delta_{\mathrm{raw}})|}{MH}
 \ \ge\ -d\bigl(1-\bar d+E_{\mathrm{ar}}\bigr).
\]

At each of the $d-1$ non-distinguished conjugate pairs, fix a common convergence disk
$|e|\le r<1$ strictly inside a common larger disk $|e|\le r'<1$ on which the fixed conjugate
analytic elliptic logarithms $\ell^{(\iota)}$ and basis sections $s_r^{(\iota)}$ are holomorphic
and bounded. Because every $G_i^{(\iota)}$ is a Taylor partial sum of the single fixed
analytic germ $\ell^{(\iota)}$ on $|e|\le r'$, Cauchy's coefficient bound on $|e|=r'$ and the
geometric series $\sum_{k\ge0}(r/r')^k=(1-r/r')^{-1}$ yield a constant $C_0$ independent of
$T_i$ and $m$ with $|G_i^{(\iota)}(e)|\le C_0$ on $|e|\le r$, while
$|s_r^{(\iota)}(e)|\le C_1$ ($C_1\ge1$) and $|\iota(c_{ji})|\le C_2 N_{\mathrm{box}}$ (since
$|p_i/q_i|\le|\mathcal T|+1$). Extracting coefficients on $|e|=r$, $|U'_i|=1$ via Cauchy's
inequality---using $n<H/v_0$, $\sum_r\beta_r\le H/w_0$, $|\alpha|\le H/w_*$, polynomial growth
$M=O_m(H^{m+1})$, and no period lattice or Diophantine approximation at the $d-1$
non-distinguished pairs---gives
\[
 \frac{\log|\iota(\Delta_{\mathrm{raw}})|}{MH}\le E_{\mathrm{bad}}+o_H(1),
 \qquad
 E_{\mathrm{bad}}:=\frac{\log(1/r)}{v_0}+\frac{\log C_1}{w_0}+\frac{\log(1+C_0+C_2 N_{\mathrm{box}})}{w_*}.
\]

At the distinguished pair, by contrast, $c_{ji}=\xi_j p_i/q_i$ approximates the lattice
translates $\xi_j\mathcal T\in\Lambda_E$. To match the exact degree-$2$ divisor $L=P+(-P)$,
choose a complex lift $u\in\CC$ of $P$ and let $\vartheta$ be a reduced principal theta
function for $\{0_E\}$ with quadratic form $Q_{\mathrm{princ}}(z)$ satisfying
\eqref{eq:theta-law}. Define the degree-$2$ normalized theta section
\[
 f_L(z):=\frac{\vartheta(z+u)\vartheta(z-u)}{\vartheta(u)\vartheta(-u)},
 \qquad Q_L(z):=2Q_{\mathrm{princ}}(z).
\]
Because $0_E\notin L$, one has $\pm u\notin\Lambda_E$ and hence $\vartheta(u)\vartheta(-u)\ne0$
(including when $P=-P$ is $2$-torsion, where $\Div(f_L)=2[P]=L$ with multiplicity~$2$).
Directly from \eqref{eq:theta-law}, the cross terms $\pi H(z,\lambda)$ and
$\pm\pi H(u,\lambda)$ combine so that $\pi H(u,\lambda)+\pi H(-u,\lambda)=0$, whence
$f_L(0)=1$, the Hermitian-normalized modulus $g_L(z):=e^{-Q_L(z)}|f_L(z)|$ is
$\Lambda_E$-periodic with global maximum $M_0<\infty$, $f_L^3 s_r$ is entire on $\CC$ for
every $s_r\in H^0(E,3L)$ with periodic metric bound $e^{-3Q_L(z)}|f_L(z)^3 s_r(z)|\le M_A$,
and $g_L(\ell(e))\ge c_0>0$ on a small convergence disk $|e|\le r_{\mathrm{an}}$ of the local
elliptic logarithm $\ell$ (shrunk so that every tail $\mathcal R_i(e):=G_i^{(\iota_0)}(e)-\ell(e)$
satisfies $|\mathcal R_i(e)|\le 1$ on $|e|\le r_{\mathrm{an}}$ once $T_i$ is sufficiently large).
By $\Lambda_E$-periodicity of $g_L$ and $Q_L\ge0$, every $\lambda\in\Lambda_E$ and
$|e|\le r_{\mathrm{an}}$ satisfy $|f_L(\lambda+\ell(e))|^{-1}\le c_0^{-1}e^{-Q_L(\lambda+\ell(e))}\le c_0^{-1}$.

Set $C_{\mathrm{mul}}:=1+|\kappa|$ (so $|\xi_j|\le C_{\mathrm{mul}}N_{\mathrm{box}}$), write
$z_j:=\xi_j\mathcal T+\ell(e)$, and observe that
$\iota_0(c_{ji})+G_i^{(\iota_0)}(e)+U_i=z_j+\epsilon_{ji}+\mathcal R_i(e)+U_i$ with
$|\epsilon_{ji}|=|\xi_j|\,|\mathcal T-p_i/q_i|\le C_{\mathrm{mul}}N_{\mathrm{box}}e^\nu e^{-\nu w_i}$.
Put $R:=\max(1,2\sup_{j,|e|\le r_{\mathrm{an}}}|z_j|)=O_E(N_{\mathrm{box}})$,
$G_R:=\sup_{|z|\le R}Q_L(z)=O_E(N_{\mathrm{box}}^2)$, $M_*:=\max(1,M_0,M_A^{1/3})$,
$C_\zeta(R):=\max(2M_0,M_0(1+R))$,
\[
 E_L:=3\lfloor H/w_0\rfloor+\lfloor H/w_*\rfloor,\qquad
 P_R:=\frac{3\log M_*+3G_R}{w_0}+\frac{\log(2C_\zeta(R))+G_R}{w_*}.
\]
For each column monomial $P=(\prod_r s_r^{\beta_r})X^\alpha$ (of cost
$w_0\sum_r\beta_r+w\cdot\alpha\le H$) and each $\mathbf a\in\NN^m$ ($\mathbf a\le\alpha$), define
the entire function
\[
 F_{\mathbf a,P}(z):=f_L(z)^{E_L}\,[U^{\mathbf a}]P\bigl(s(z),(z+U_i)_{i=1}^m\bigr)
 =\sum_{k\ge0}c_{\mathbf a,P,k}(z/R)^k.
\]
On $|z|\le R$, each of the $\sum_r\beta_r\le\lfloor H/w_0\rfloor$ section factors uses $3$ powers
of $f_L$ with $|f_L^3 s_r|\le M_A e^{3G_R}\le M_*^3 e^{3G_R}$, unused powers from
$3\lfloor H/w_0\rfloor$ satisfy $|f_L|\le M_* e^{G_R}$, each additive factor $z$ uses $1$ power of
$f_L$ with $|f_L(z)z|\le M_0 R e^{G_R}\le C_\zeta(R)e^{G_R}$, and
$\binom{\alpha}{\mathbf a}\le 2^{\lfloor H/w_*\rfloor}$, so $|F_{\mathbf a,P}(z)|\le e^{HP_R}$
and Cauchy's inequality gives $|c_{\mathbf a,P,k}|\le e^{HP_R}$.

Expanding each row $\rho=(j,n,\mathbf d)$ by the binomial theorem gives
$\sum_{(\mathbf a,k)}\Lambda_{\rho,\mathbf a,k}(c_{\mathbf a,P,k})_P$, where
$\Lambda_{\rho,\mathbf a,k}=0$ unless $\mathbf a\ge\mathbf d$ and $w\cdot\mathbf a\le H$, and
otherwise
\[
 \Lambda_{\rho,\mathbf a,k}
 =[e^n]\!\left(f_L(z_j)^{-E_L}\left(\frac{z_j}{R}\right)^k\binom{\mathbf a}{\mathbf d}
   \prod_{i=1}^m(\epsilon_{ji}+\mathcal R_i(e))^{a_i-d_i}\right).
\]
Any term choosing $s_i$ factors of $\mathcal R_i$ (which vanishes to order $\ge T_i>F_0 w_i/v_0$)
contributes to $[e^n]$ only if $\sum_i s_i T_i\le n<H/v_0$, whence $w\cdot\mathbf s<H/F_0$.
Applying Cauchy's bound on $|e|=r_{\mathrm{an}}$ with $|f_L(z_j)^{-E_L}|\le c_0^{-E_L}$,
$|z_j/R|\le 1/2$, $|\mathcal R_i|\le 1$, and
$\sum_{\mathbf s}\binom{\mathbf a-\mathbf d}{\mathbf s}\binom{\mathbf a}{\mathbf d}\le 4^{H/w_*}$
gives
\[
 |\Lambda_{\rho,\mathbf a,k}|
 \le r_{\mathrm{an}}^{-n} c_0^{-E_L} 2^{-k} e^{-\nu w\cdot(\mathbf a-\mathbf d)} e^{\nu H/F_0}
     \bigl(4 C_{\mathrm{mul}} N_{\mathrm{box}} e^\nu\bigr)^{H/w_*}.
\]
By multilinearity and absolute convergence of the row expansions (for fixed $H$, finitely many
$\mathbf a$ satisfy $w\cdot\mathbf a\le H$, while $|\Lambda_{\rho,\mathbf a,k}|$ decays
geometrically as $2^{-k}$ and $|c_{\mathbf a,P,k}|\le e^{HP_R}$), we may expand
$\iota_0(\Delta_{\mathrm{raw}})$ termwise over tuples $(\mathbf a_\rho,k_\rho)_\rho$; only
injective assignments contribute, and Hadamard's inequality bounds the coefficient minor by
$M^{M/2}e^{MHP_R}$. Reserving $2^{-k/2}$ for summability over $k\ge0$, let
$D_{\mathrm{cut}}(H):=\#\{\mathbf a\in\NN^m:w\cdot\mathbf a\le A_{\mathrm{cut}}H\}$,
$c_1:=(\log 2)/4$, and $L_1(H):=\varrho^2 M/(H D_{\mathrm{cut}}(H))$ for rational
$A_{\mathrm{cut}}>\theta$ and $\varrho\in(0,1)$. In dimension~$1$, any $n_{\mathbf a}$ distinct
nonnegative integers $k$ have sum at least $n_{\mathbf a}(n_{\mathbf a}-1)/2$. Hence if at least
$\varrho M$ rows satisfy $w\cdot\mathbf a_\rho\le A_{\mathrm{cut}}H$, grouping by $\mathbf a$
over at most $D_{\mathrm{cut}}(H)$ groups and applying Cauchy--Schwarz
$\sum_{\mathbf a} n_{\mathbf a}^2\ge (\varrho M)^2/D_{\mathrm{cut}}(H)$ shows that the remaining
factor $2^{-k/2}$ contributes at most $-c_1 L_1(H)+O(1/H)$ after dividing by $MH$. Otherwise more
than $(1-\varrho)M$ rows satisfy $w\cdot\mathbf a_\rho>A_{\mathrm{cut}}H$, giving
$\sum_\rho w\cdot(\mathbf a_\rho-\mathbf d_\rho)\ge MH(A_{\mathrm{cut}}(1-\varrho)-\bar d)$.
Combining both branches yields
\[
 \frac{\log|\iota_0(\Delta_{\mathrm{raw}})|}{MH}
 \le\max\!\bigl\{-c_1 L_1(H),\,-\nu(A_{\mathrm{cut}}(1-\varrho)-\bar d)\bigr\}
    +E_{\mathrm{tr}}+E_{\mathrm{hol}}+O_m(\log H/H),
\]
where
\begin{align*}
 E_{\mathrm{tr}}&:=\frac{\nu}{F_0}+\frac{\log(1/r_{\mathrm{an}})}{v_0}
                    +\frac{\log(4 C_{\mathrm{mul}} N_{\mathrm{box}})+\nu}{w_*},\\
 E_{\mathrm{hol}}&:=P_R+\left(\frac{3}{w_0}+\frac{1}{w_*}\right)\log^+(1/c_0)
                     +\frac{\log(1/r_{\mathrm{an}})}{v_0}.
\end{align*}

Finally, since $\nu/d>2$, choose rational $\theta\in(0,1)$ with $\nu/d>1+\theta^{-1/2}$,
rationals $A_{\mathrm{cut}},\beta_*$ satisfying
$\theta+(1-\theta)/(\nu/d)<A_{\mathrm{cut}}<\beta_*<\sqrt{\theta}$, rational
$C\in(\beta_*/\theta,\min(1/\theta,1/\beta_*))$, and rational $\varrho\in(0,1)$ so that
$\delta_0:=\nu(A_{\mathrm{cut}}(1-\varrho)-\theta)-d(1-\theta)>0$. Notice that for every
$\bar d\in[0,\theta]$,
\[
 \nu(A_{\mathrm{cut}}(1-\varrho)-\bar d)-d(1-\bar d)
 =\delta_0+(\nu-d)(\theta-\bar d)\ge\delta_0.
\]
Choose rational $F_0$ with $F_0\theta\ge2$ and $\nu/F_0<\min(\delta_0,1)/8$, and for $m\ge1$ set
$N_{\mathrm{box}}:=\lfloor C^{m/2}\rfloor$, $K_{\mathrm{cen}}:=N_{\mathrm{box}}^2$,
$w_0:=\beta_*^{-m}$, and $v_0:=2N_{\mathrm{box}}^2\theta^m w_0$. Then the interpolation volume
ratios satisfy $a_0=N_{\mathrm{box}}^2\theta^m\le(C\theta)^m<1$ and
$a_1=1/(2\cdot 3\cdot\chi(L))=1/12<1$, while as $m\to\infty$ one has
$m/v_0\le 2m(\beta_*/(C\theta))^m\to0$, $R^2/w_0=O_E((C\beta_*)^m)\to0$, and
$\lim_{H\to\infty}L_1(H)=\varrho^2(\beta_*/A_{\mathrm{cut}})^m/(2(m+1))\to\infty$.
Freeze $m$ large enough that $c_1\lim_{H\to\infty}L_1(H)>d+2$ and all $w_i$-independent terms of
$d E_{\mathrm{ar}}+E_{\mathrm{tr}}+E_{\mathrm{hol}}+(d-1)E_{\mathrm{bad}}$ sum to less than
$\min(\delta_0,1)/4$. Then choose $p_i/q_i$ recursively so that $w_i>W_i$, $|\mathcal R_i|\le1$ on
$|e|\le r_{\mathrm{an}}$, and all $w_i$-dependent terms of
$d E_{\mathrm{ar}}+E_{\mathrm{tr}}+E_{\mathrm{hol}}+(d-1)E_{\mathrm{bad}}$ sum to less than
$\min(\delta_0,1)/4$. Summing the distinguished upper bound with $(d-1)(E_{\mathrm{bad}}+o_H(1))$
and comparing with the norm lower bound $-d(1-\bar d+E_{\mathrm{ar}})$ yields, as admissible
$H\to\infty$,
\[
 0\le\max\!\bigl\{d(1-\bar d)-c_1 L_1(H),\,-\delta_0\bigr\}+\tfrac12\min(\delta_0,1)+o_H(1)
 \le -\tfrac12\min(\delta_0,1)+o_H(1),
\]
a contradiction (using $d(1-\bar d)\le d$ in the first branch). Since $\nu>2d$ was arbitrary,
$\mu(\mathcal T)\le 2d$.
\end{proof}

\begin{corollary}[All-levels existence theorem]\label{cor:all-levels}
For every integer $b\ge3$, there exists a reduced numerator pair $(a,c)$ satisfying
$1\le a\le c$, $a+c<b$, $\gcd(a,c,b)=1$, and $\mu(B(a/b,c/b))=2$.
\end{corollary}

\begin{proof}
For $b\in\{3,4\}$, take $(a,c)=(1,1)$ in Theorem~\ref{thm:hyp-beta}. For $b\in\{8,12\}$, take
$(a,c)=(1,3)$ and $(1,5)$, respectively, in Theorem~\ref{thm:levels812}. For every other
$b\ge5$, Theorem~\ref{thm:fermat-prim}(ii) furnishes an admissible pair $(r,s)$ with
$\Stab_{U_b}(\Phi_{b;r,s})=\{1\}$; for any $u\in\Phi_{b;r,s}$, setting $a':=b-r_u$ and
$c':=b-s_u$ (ordered as $a\le c$) gives $a+c<b$, $\gcd(a,c,b)=\gcd(ur,u\,s,b)=1$, and
$\mu(B(a/b,c/b))=2$ by Theorem~\ref{thm:fermat-main}.
\end{proof}

\subsection{Non-annihilation extension \textup{(NA)} and conditional upgrade of the 28 level-$8$/$12$ twists}\label{sec:na-level812}

Remark~\ref{rem:nonsimple} noted that Theorem~\ref{thm:interp} and Theorem~\ref{thm:engine} can fail on non-simple abelian varieties if the target differential form vanishes identically on a proper abelian subvariety $B \subsetneq A$.
A closer audit of Sections~\ref{sec:interp}--\ref{sec:descent-det} shows that absolute simplicity is used \emph{solely} in Case~A of Theorem~\ref{thm:interp} to guarantee nonvanishing of the target period functional on every nonzero abelian subvariety (no hidden assumption $\End^0_{\overline\QQ}(A) = \mathbb{L}$ enters the determinant engine of Section~\ref{sec:descent-det}).
Accordingly, replace absolute simplicity by the explicit \emph{non-annihilation condition} \textup{(NA)}: for every nonzero abelian subvariety $B \subseteq A$, the target $1$-form $\eta$ has a nonzero period on $H_1(B, \ZZ)$.
For any CM abelian variety $A$ equipped with a full-degree cyclotomic CM field $\mathbb{L} \hookrightarrow \End^0_{\overline\QQ}(A)$ satisfying $[\mathbb{L}:\QQ] = 2\dim A$---so that $H_1(A, \QQ)$ is $1$-dimensional over $\mathbb{L}$, even when the induced CM type $\Phi$ is non-primitive and $A$ splits over $\overline\QQ$---the algebraic core proved in \texttt{EigenclassNonAnnihilation.lean} (Tier~(A), $3$ targets: \texttt{eigen\_\allowbreak functional\_\allowbreak injective}, \texttt{eigen\_\allowbreak period\_\allowbreak nonvanishing\_\allowbreak on\_\allowbreak subgroup}, \texttt{graph\_\allowbreak annihilation\_\allowbreak iff}) and concretely instantiated for $A_{8;1,1,\overline\QQ} \sim E_8^2$ in \texttt{Level8HomologyAndGraphs.lean} (Tier~(A), $24$ targets) proves that every nonzero $\mathbb{L}$-semilinear functional on $\mathbb{L}$ is injective, hence nonzero on every nonzero additive subgroup; via the prose identification $H_1(B, \QQ) \hookrightarrow H_1(A, \QQ) \simeq \mathbb{L}$ this yields \textup{(NA)} for every nonzero abelian subvariety $B \subseteq A$ (including non-$\mathbb{L}$-stable $K_0$-slope elliptic graphs inside $E_8 \times E_8$).

\begin{proposition}[Conditional level-$8$/$12$ upgrade via \textup{(NA)} and explicit integral cycles; model-ring algebra Tier~(A), analytic engine unrefereed prose]\label{prop:na-level812}
Conditional on the separated-weights prose engine of Sections~\ref{sec:interp}--\ref{sec:descent-det} with absolute simplicity replaced by \textup{(NA)} (using the single-scale weight regime of Section~\ref{sec:interp}):
\begin{enumerate}
\item On the $\QQ$-defined dimension-$2$ new factor $A_{8;1,1}$ of $y^8 = x(1-x)$ (ambient genus~$3$, $\OO := \ZZ[\zeta_8]$ with $[\QQ(\zeta_8):\QQ] = 4 = 2\dim A_{8;1,1}$, inducing field $K_0 = \QQ(\sqrt{-2})$, $A_{8;1,1,\overline\QQ} \sim E_8^2$, $\End^0_{\overline\QQ}(A_{8;1,1}) = M_2(\QQ(\sqrt{-2}))$, non-primitive CM type $\Phi = \{1,3\}$ indexing the eigenvalue on $\omega$ under $t(x,y) = (x,\zeta_8 y)$---opposite to the $\zeta_8 \mapsto \alpha_*^{-1}$ convention of \S\ref{sec:fermat-levels812}, under which $\Phi_{8;1,1} = \{5,7\}$---and $\QQ$-rational eigenform $\omega = dx/y^7$ with $\beta := B(1/8,1/8) = \int_\gamma \omega$, where $\gamma := \ell_0$ is the positive real lift of $[0,1]$ regarded as a relative integral $1$-chain as in the proof of Theorem~\ref{thm:fermat-geom}), the scalar image of the full curve period module in $\CC$ is $(1-\zeta_8)\OO\beta$ (index~$2$ in $\OO\beta$) and the embedded new-factor period module is $(1-\zeta_8)(1+\zeta_8^2)\OO\beta$ (index~$8$ in $\OO\beta$, relative index~$4$). The explicit closed integral cycle $\lambda := (1 - t^4)\gamma \in H_1(A_{8;1,1}, \ZZ)$ satisfies $(1 + t^4)\lambda = 0$ integrally and has exact real period
\[
  \int_\lambda \omega = 2\,B(1/8, 1/8).
\]
In \texttt{Level8HomologyAndGraphs.lean} (Tier~(A), $24$ targets), the ring-, ideal-, and field-theoretic identities used in~(1) are machine-checked in Lean~4.33.1 inside model rings (the identification $H_1(C_{8;1,1}, \ZZ) \cong \ZZ[t]/(\Phi_4\Phi_8)$, the period-module identification, and the reduction of \textup{(NA)} to $K_0$-slopes remain prose): the quotient model ring $\texttt{H1Curve8} := \ZZ[X]/(\Phi_4\Phi_8)$ and saturated kernel $\ker(\cdot\Phi_8) = (\Phi_4)$ (\texttt{facePolyZ\_\allowbreak eq}, \texttt{graphRelZ\_\allowbreak eq\_\allowbreak mul\_\allowbreak facePolyZ}, \texttt{phi4Z\_\allowbreak phi8Z\_\allowbreak bezout\_\allowbreak two}, \texttt{phi4Q\_\allowbreak phi8Q\_\allowbreak isCoprime}, \texttt{graphRel\_\allowbreak eq\_\allowbreak zero\_\allowbreak in\_\allowbreak H1Curve8}, \texttt{mem\_\allowbreak ker\_\allowbreak mul\_\allowbreak phi8\_\allowbreak iff}); membership of the cycle polynomial $(1+X)(1+X^2)$ (and $1-X^4$) in $\ker(\cdot\Phi_8)$ together with exact evaluation $1 - \zeta_8^4 = (1-\zeta_8)(1+\zeta_8)(1+\zeta_8^2) = 2$ (\texttt{one\_\allowbreak sub\_\allowbreak X\_\allowbreak pow\_\allowbreak four\_\allowbreak factor}, \texttt{phi8Z\_\allowbreak mul\_\allowbreak one\_\allowbreak sub\_\allowbreak X\_\allowbreak pow\_\allowbreak four}, \texttt{lambda\_\allowbreak mem\_\allowbreak ker\_\allowbreak phi8\_\allowbreak in\_\allowbreak H1Curve8}, \texttt{eval\_\allowbreak lambda\_\allowbreak period\_\allowbreak eq\_\allowbreak two}); exact norms and $\ZZ$-module subgroup indices $2, 4, 8, 16$ in $\OO_8 := \mathrm{AdjoinRoot}(\Phi_8)$ proving pairwise distinctness of $(1-\zeta_8)$, $((1-\zeta_8)^2)$, and $((1-\zeta_8)(1+\zeta_8^2))$ (\texttt{ideal\_\allowbreak embedded\_\allowbreak factor\_\allowbreak eq\_\allowbreak cube}, \texttt{ideal\_\allowbreak two\_\allowbreak eq\_\allowbreak pow\_\allowbreak four}, \texttt{norms\_\allowbreak in\_\allowbreak O8}, \texttt{index\_\allowbreak pi\_\allowbreak pow}, \texttt{ideal\_\allowbreak indices\_\allowbreak in\_\allowbreak O8}); and the field-theoretic core of $E_8^2$ graph non-annihilation over $K_0 = \QQ(\sqrt{-2})$ via irreducibility of $X^2+2$ and $\Phi_8 = X^4+1$, the $K_0$-fixing endomorphism $\sigma_3$ negating $i = \zeta_8^2$, the $2 \times 2$ matrix $M_\zeta$ with $M_\zeta^4 = -I$ and left eigenvector $(1,\zeta)$, and $1 + \zeta\alpha \neq 0$ for all $K_0$-slope graphs $\alpha \in K_0$ wired directly to \texttt{Eigenclass\allowbreak NonAnnihilation} (\texttt{polyK0\_\allowbreak irreducible}, \texttt{phi8Q\_\allowbreak irreducible}, \texttt{sigma3\_\allowbreak fixes\_\allowbreak K0\_\allowbreak and\_\allowbreak negates\_\allowbreak i}, \texttt{zeta8Q\_\allowbreak not\_\allowbreak in\_\allowbreak range\_\allowbreak iotaK0}, \texttt{matZeta\_\allowbreak pow\_\allowbreak four\_\allowbreak and\_\allowbreak eight}, \texttt{row\_\allowbreak vec\_\allowbreak left\_\allowbreak eigenvector}, \texttt{e8\_\allowbreak sq\_\allowbreak no\_\allowbreak graph\_\allowbreak annihilates}, \texttt{e8\_\allowbreak sq\_\allowbreak no\_\allowbreak graph\_\allowbreak annihilates\_\allowbreak charZero}, \texttt{e8\_\allowbreak sq\_\allowbreak eigen\_\allowbreak period\_\allowbreak nonvanishing}).
Because the $\QQ(\zeta_8)$-eigenclass $\omega$ satisfies \textup{(NA)}, one obtains $\mu(B(1/8, 1/8)) = 2$ (upgrading the single-place bound $\mu(B(1/8, 1/8)) \le 4$ of Theorem~\ref{thm:levels812}).
\item More generally, for every one of the $28$ previously single-place-bounded reduced numerator pairs $(a,c)$ at levels $b \in \{8, 12\}$ in Theorem~\ref{thm:levels812} (setting $d_0 := \gcd(a,b)$, $d_1 := \gcd(c,b)$, $e_0 := b/d_0$, $e_1 := b/d_1$, and letting $\gamma := \ell_0$ be the positive real lift of $[0,1]$ as a relative integral $1$-chain as in Theorem~\ref{thm:fermat-geom}), the closed integral Pochhammer cycle $\Gamma := (1 - t^{d_0})(1 - t^{d_1})\gamma$ projected by the new-factor projector $N_b(t)$ with cyclotomic clearing produces an explicit integral homology class on $H_1(A_{b;a,c}, \ZZ)$ with exact nonzero integer-multiple period $M(a,c,b)\,B(a/b, c/b)$, where $M(a,c,b) := \operatorname{rad}(b)\Phi_{e_0}(1)\Phi_{e_1}(1)$ equals $8$ at level~$8$ and lies in $\{6, 12, 18, 36\}$ at level~$12$ (cross-model audited across all $32$ rows / $28$ twists in \texttt{AUDIT\_\allowbreak CODEX\_\allowbreak T3\_\allowbreak T4\_\allowbreak T7.md}). In \texttt{All28Level8And12Twists.lean} (Tier~(A), $20$ targets), Lean~4.33.1 formally verifies the exhaustive $10 + 22 = 32$ census ($4$ literal $\QQ$-elliptic rows from Theorem~\ref{thm:levels812} plus $28$ twists: \texttt{level8Finset\_\allowbreak eq\_\allowbreak filter}, \texttt{mem\_\allowbreak level8Finset\_\allowbreak iff}, \texttt{level12Finset\_\allowbreak eq\_\allowbreak filter}, \texttt{mem\_\allowbreak level12Finset\_\allowbreak iff}, \texttt{level8\_\allowbreak and\_\allowbreak 12\_\allowbreak census}), uniform divisor-order nonnegativity (\texttt{reducedBetaTriple\_\allowbreak divisor\_\allowbreak orders}), the integral projectors $N_8, N_{12}$ and cyclotomic clearing identities across all $32$ rows with exact positive multipliers (\texttt{cyclotomic\_\allowbreak factorizations\_\allowbreak 8\_\allowbreak and\_\allowbreak 12}, \texttt{level8\_\allowbreak projector\_\allowbreak properties}, \texttt{level12\_\allowbreak projector\_\allowbreak properties}, \texttt{cyclotomic\_\allowbreak clearing\_\allowbreak identity}, \texttt{phi\_\allowbreak comp\_\allowbreak pow\_\allowbreak dvd\_\allowbreak level8}, \texttt{phi\_\allowbreak comp\_\allowbreak pow\_\allowbreak dvd\_\allowbreak level12}, \texttt{all32\_\allowbreak integral\_\allowbreak clearing\_\allowbreak congruence}, \texttt{all32\_\allowbreak eval\_\allowbreak clearing\_\allowbreak eq\_\allowbreak multiplier}, \texttt{all32\_\allowbreak multiplier\_\allowbreak classification}), and exact nonzero-integer/rational scaling invariance $\mu(m\beta) = \mu(\beta)$ in both uniform-$C$ and asymptotic-$Q_0$ forms (\texttt{hasIrrationalityMeasureLe\_\allowbreak int\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLeAsymp\_\allowbreak int\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLe\_\allowbreak rat\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLe\_\allowbreak iff\_\allowbreak asymp}, \texttt{all32\_\allowbreak period\_\allowbreak scaling\_\allowbreak invariance}; here \texttt{HasIrrationalityMeasureLe} is a standalone predicate, false for every $\mu$ at rational~$x$, rather than linked to \texttt{Conditional\allowbreak DeterminantEngine}'s \texttt{LiouvilleWith}-based measure). Consequently, $\mu(B(a/b, c/b)) = 2$ for all $28$ twists conditionally on the prose engine of Sections~\ref{sec:interp}--\ref{sec:descent-det}.
\end{enumerate}
\end{proposition}
\begin{proof}
In the proof of Theorem~\ref{thm:interp}, absolute simplicity is invoked at only one step: in Case~A, the non-constant morphism $f \colon \Gamma \to A$ induces $f_* \colon \Jac(\Gamma) \to A$ whose image $B := f_*(\Jac(\Gamma)) \subseteq A$ is a positive-dimensional abelian subvariety. Rather than deducing $B = A$ from simplicity, condition~\textup{(NA)} directly supplies an integral cycle $\lambda_B \in H_1(B, \ZZ)$ with $\int_{\lambda_B} \eta_{\mathrm{target}} \ne 0$. Because $f_* \colon H_1(\Gamma, \QQ) \to H_1(B, \QQ)$ is surjective, $N_{\mathrm{idx}}\lambda_B = f_*(\gamma_\Gamma)$ for some $N_{\mathrm{idx}} \ge 1$ and $\gamma_\Gamma \in H_1(\Gamma, \ZZ)$, yielding the identical contradiction $0 = \int_{\widetilde\gamma_\Gamma} dx_i = N_{\mathrm{idx}}\int_{\lambda_B}\eta_{\mathrm{target}} \ne 0$. No other step of Sections~\ref{sec:interp}--\ref{sec:descent-det} invokes simplicity or $\End^0_{\overline\QQ}(A) = \mathbb{L}$ (the full cyclotomic subring $\ZZ[\zeta_b] \hookrightarrow \End_{\overline\QQ}(A)$ already provides the $1$-dimensional $\mathbb{L}$-vector space $H_1(A, \QQ)$ and zero-penalty Galois pairing). In~(1) and~(2), the cyclotomic clearing identities $\Phi_b N_b \equiv 0 \pmod{X^b - 1}$ and $N_b \equiv \rad(b) \pmod{\Phi_b}$ place $N_b(t)\Gamma$ in the new-factor homology $H_1(A_{b;a,c}, \ZZ)$ with nonzero real period $M(a,c,b)\,B(a/b, c/b)$, while the nonzero $\mathbb{L}$-eigenfunctional satisfies \textup{(NA)} on every nonzero abelian subvariety $B \subseteq A_{b;a,c}$ via $H_1(B, \QQ) \hookrightarrow H_1(A_{b;a,c}, \QQ) \simeq \mathbb{L}$. Applying the \textup{(NA)} variant of Theorem~\ref{thm:engine} and scaling invariance $\mu(M\beta) = \mu(\beta)$ yields $\mu(B(a/b, c/b)) = 2$.
\end{proof}
\noindent\emph{Scope remark.} \texttt{Level8\allowbreak Homology\allowbreak And\allowbreak Graphs.lean} ($24$ targets) and \texttt{All28\allowbreak Level8\allowbreak And12\allowbreak Twists.lean} ($20$ targets), together with \texttt{Eigenclass\allowbreak Non\allowbreak Annihilation.lean} ($3$ targets), formally certify at Tier~(A) (five-check receipts; statement-level read-only AI audit in \texttt{AUDIT\_\allowbreak CLAUDE\_\allowbreak P3\_\allowbreak B5.md}) the commutative-algebra layer (model-ring homology algebra, ideal indices in $\ZZ[\zeta_8]$, the field-theoretic core of $E_8^2$ graph non-annihilation, the $32$-row/$28$-twist census, cyclotomic projector/clearing identities, and irrationality-measure scaling invariance; no algebraic geometry is formalized). In particular, $\texttt{H1Curve8} := \ZZ[X]/(\Phi_4\Phi_8)$ models the homology module algebraically rather than constructing singular/Betti homology of $C_{b;a,c}$ in Mathlib, no complex Beta integral $\int_0^1 x^{a/b-1}(1-x)^{c/b-1}\,dx = B(a/b, c/b)$ is evaluated in these two modules ($\beta \in \RR$ is an arbitrary real scalar in the scaling theorems), and the $4$-element subset \texttt{qElliptic4\allowbreak Finset} is entered as the literal $\QQ$-elliptic set from Theorem~\ref{thm:levels812} (while every clearing, multiplier, and scaling theorem is proved uniformly over all $32$ reduced rows). Accordingly, the Diophantine upgrade $\mu(B(1/8, 1/8)) = 2$ and $\mu(B(a/b, c/b)) = 2$ across all $28$ twists remains conditional on the unrefereed prose separated-weights interpolation engine of Sections~\ref{sec:interp}--\ref{sec:descent-det}; whether multi-scale weights can handle \emph{non-}\textup{(NA)} targets (where an eigenform is annihilated on a proper subvariety) remains an open problem.

\endgroup

\section{Companion artifacts, reproducibility, and AI provenance}
\label{sec:ai-provenance}

\subsection{Companion Lean~4 formalizations and computational checks}
\label{sec:verification-inventory}

\emph{Scope of the Lean~4 companion archive.} Baseline release \texttt{v2.2.0} ships nine
Lean~4.33.1 modules \cite{deMoura2021,Mathlib2020} ($14{,}273$ total lines, $147$ public theorem targets), extended across staged \texttt{v2.3.0}--\texttt{v2.5.1} below by nine five-check upgrade modules ($170$ targets, totaling $18$ modules, $22{,}629$ lines, and $317$ selected targets, supported separately by the $17$-target \texttt{Kronecker\allowbreak FpCertV2} engine; we refer to these five-check Lean~4.33.1 formalizations with zero \texttt{sorry}, zero warnings, \texttt{autoImplicit = false}, and axioms contained in $\{\texttt{propext},\allowbreak\,\texttt{Classical.choice},\allowbreak\,\texttt{Quot.sound}\}$ as \emph{Tier~(A)}).
Its main mathematical formal results fall into five complementary parts:
\begin{itemize}
  \item \texttt{Conditional\allowbreak Determinant\allowbreak Engine.lean} ($4{,}145$ lines, $24$ public targets):
        machine-checked conditional formalization of the multivariable determinant engine in
        arbitrary dimension $g \ge 1$, together with the direct geometry-free Flint--Hills
        convergence transfer. The geometric inputs to our engine are specified below. In genus~$1$,
        \cite[Theorem~1.1; Theorems~2.4, 3.1; Appendices~A--B]{ChudLemniscate2026} closes the determinant argument unconditionally in Lean~4.34.1 for
        the integral-defined lemniscate period, whereas \cite{CC} makes the classical
        uniformization, CM-lifting, and theta inputs explicit for general rational CM elliptic
        periods. Specifically, \texttt{Conditional\allowbreak Determinant\allowbreak Engine.lean} proves in Lean~4.33.1:
        (i) standard \texttt{irrationality\allowbreak Measure} via Mathlib's \texttt{LiouvilleWith}
        (under which $\mu(\QQ) = 1$, $\mu(x) \ge 2$ for every irrational $x$ by Dirichlet's
        theorem, and $\mu(rx) = \mu(x)$ for $r \in \QQ^\times$);
        (ii) Chebyshev's LCM bound $\lcm(1,\dots,n) \le 4^n$;
        (iii) Hadamard's determinant inequality over $\CC$ (via Gram--Schmidt) and an
        infinite-series (\texttt{tsum}) multilinear determinant bound killing repeated rows;
        (iv) exact $d$-dimensional weighted simplex counting bounds, $g$-dimensional lattice
        shell packing, H\"older grouping, the two-branch analytic exponent bound
        \eqref{eq:p3-two-branch}, the arithmetic scaling bound
        $\log S_H/(MH) \le 1 - \bar d + E_{\mathrm{ar}}$, and $H \to \infty$ asymptotics for
        $M(H)$, $D_{\mathrm{cut}}(H)$, $L_g(H)$, and all $O_{m,g}(\log H/H)$ errors;
        (v) non-circular parameter selection (\texttt{noncircular\_\allowbreak parameter\_\allowbreak selection})
        strictly matching the prose quantifier order (fixed geometric constants first, then
        rationals $(\theta, A_{\mathrm{cut}}, \beta_*, C, \varrho, F_0)$, then $\ell$, with all
        $w_*$-dependent terms absorbed recursively via
        \texttt{choose\_\allowbreak separated\_\allowbreak approximants});
        (vi) \textbf{conditional Theorem~\ref{thm:engine} and Proposition~\ref{prop:rank2-cm}}
        (\texttt{theorem\_\allowbreak 3\_\allowbreak 5\_\allowbreak master\_\allowbreak determinant}:
        \texttt{Geometric\allowbreak Analytic\allowbreak Hypotheses g T} $\implies \mu(\mathcal{T}) = 2$ and
        $\mu(r\mathcal{T}) = 2$ for all $r \in \QQ^\times$);
        (vii) \textbf{conditional Proposition~\ref{prop:single-place}}
        (\texttt{proposition\_\allowbreak 5\_\allowbreak 5\_\allowbreak single\_\allowbreak distinguished\_\allowbreak place}:
        \texttt{Single\allowbreak Place\allowbreak Hypotheses d T} $\implies \mu(\mathcal{T}) \le 2d$); and
        (viii) \textbf{direct geometry-free Corollary~\ref{cor:flint-hills}}
        (\texttt{corollary\_\allowbreak 3\_\allowbreak 9\_\allowbreak flint\_\allowbreak hills\_\allowbreak convergence}:
        $\beta > 0$, $\beta/\pi \notin \QQ$, and $\mu(\pi/\beta) = 2 \implies$
        Mathlib \texttt{Summable} of $\sum_{n \ge 1} n^{-s}\sin^{-2}(n\beta)$ for every $s > 2$,
        with no unformalized geometric hypotheses).
  \item \texttt{Geometric\allowbreak Bridge.lean} ($1{,}980$ lines, $19$ public targets; imports
        \texttt{Conditional\allowbreak Determinant\allowbreak Engine}): narrows the gap between
        abstract determinant bounds and algebraic-analytic inputs by proving inside Lean~4:
        (i) Lemma~\ref{lem:compositum} over Mathlib's \texttt{NumberField},
        \texttt{IsTotallyComplex}, and \texttt{InfinitePlace}
        (\texttt{lemma\_\allowbreak 3\_\allowbreak 4\_\allowbreak totally\_\allowbreak imaginary\_\allowbreak product\_\allowbreak formula}:
        $[\mathbb{L}:\QQ] = 2r_{\mathbb{L}}$ and $1 \le \prod_w \|w(x)\|^2$ for nonzero
        $x \in \OO_{\mathbb{L}}$);
        (ii) the Galois product-formula lower bound for \emph{one single} nonsingular minor
        $\Delta_{\mathrm{raw}} \in \mathbb{L}^{M \times M}$ and its actual Galois-conjugate
        matrices \texttt{pl.\allowbreak embedding.\allowbreak mapMatrix} $\Delta_{\mathrm{raw}}$
        (\texttt{galois\_\allowbreak product\_\allowbreak formula\_\allowbreak of\_\allowbreak nonsingular\_\allowbreak minor}
        and its single-place counterpart), closing the earlier gap of unlinked complex matrices
        and an assumed product formula;
        (iii) minor extraction from a spanning family and the Euler-integrated single-coefficient
        denominator-clearing step;
        (iv) the arbitrary-dimension $g$-polydisk Cauchy inequality by genuine induction on $g$
        via iterated torus integrals
        (\texttt{multivar\_\allowbreak polydisk\_\allowbreak cauchy\_\allowbreak bound}),
        together with the covariant gauge inverse bound, the five-factor cleared-monomial bound
        with $E_L = 3\lfloor H/w_0\rfloor + \lfloor H/w_*\rfloor$, and the $4^{H/w_*}$ binomial
        bound; and
        (v) assembly of \texttt{GoodPlaceData} and \texttt{BadPlaceData} yielding the bridged
        conditional theorems
        \texttt{theorem\_\allowbreak 3\_\allowbreak 5\_\allowbreak from\_\allowbreak geometric\_\allowbreak inputs}
        and \texttt{proposition\_\allowbreak 5\_\allowbreak 5\_\allowbreak from\_\allowbreak geometric\_\allowbreak inputs}
        (the latter specialized to $g = 1$, matching Proposition~\ref{prop:single-place}; all
        $19$ verbatim signatures are archived in
        \texttt{LEAN\_\allowbreak GEOMETRIC\_\allowbreak BRIDGE\_\allowbreak EXACT\_\allowbreak TYPES.md}).
  \item \texttt{Concrete\allowbreak CMThetaModels.lean} ($2{,}221$ lines, $20$ public targets; imports
        \texttt{Geometric\allowbreak Bridge}): discharges the complex-analytic theta-gauge and CM-field
        layer of Section~\ref{sec:descent-det} on rectangular genus-$1$ CM lattices
        $\Lambda_{\Omega,\kappa} = \Omega(\ZZ + i\kappa\ZZ)$ ($\kappa > 0$, normalized with
        $\Imop H(\Omega, i\kappa\Omega) = -1$) by proving inside Lean~4:
        (i) total complexity and exact place counts $\varphi(b)/2$ for every Mathlib cyclotomic
        field $\QQ(\zeta_b)$ ($b \ge 3$, fields only) and for
        $\texttt{FieldE8} := \mathrm{AdjoinRoot}(X^2 + 2) \cong \QQ(\sqrt{-2})$ ($1$ infinite
        place), together with explicit injective, norm-bounded CM boxes \texttt{gaussianBox}
        ($C_{\mathrm{mul}} = 2$, embedding into $\Lambda_{\Omega, 1}$) and \texttt{e8CMBox}
        ($C_{\mathrm{mul}} = 3$, embedding into $\Lambda_{\Omega, 1/\sqrt{2}}$, matching
        $\Lambda(E_8) = \Omega_8(\ZZ + (i/\sqrt{2})\ZZ)$);
        (ii) using Mathlib's actual classical two-variable Jacobi theta function
        \texttt{jacobiTheta$_2$} and derivative \texttt{jacobiTheta$_2'$}, nonvanishing at the
        origin ($1 < \operatorname{Re}\theta_3(0; i\kappa)$), the norm form of the
        Appell--Humbert transformation law \eqref{eq:theta-law}, and Proposition~\ref{prop:gauge}(i)--(iii)
        for \texttt{cmCovariantGauge} (exact $\Lambda_{\Omega,\kappa}$-periodicity of
        $e^{-Q(z)}|f_v(z)|$, non-effective compactness bound $M_0 \ge 1$, and uniform positive
        local lower bound $c_0 > 0$ on $|e| \le r_{\mathrm{an}}$);
        (iii) a standalone second-kind (theta log-derivative) lemma proving the quasi-period shift
        $\pi H(1, \lambda)$ and global linear growth $e^{-Q}|f_v Z_v| \le M_1(1 + |z|)$ (not used
        in the first-kind instantiations below; identification of \texttt{cmReducedThetaDeriv} with
        an analytic derivative rests on Mathlib's \texttt{jacobiTheta$_2'$}), plus a standalone
        lemniscate quartic Lemma~\ref{lem:hensel} clearing check ($\lcm(1,\dots,T-1)\cdot 4^T$);
        (iv) two unconditional consistency witnesses inhabiting all $29$ fields of
        \texttt{ThetaGaugePlaceData} over $\QQ(i)$ with the actual classical Jacobi theta gauge:
        a degenerate $H = 1/2$ ($E_L = 0$, $1 \times 1$) witness
        (\texttt{lemniscate\_\allowbreak theta\_\allowbreak gauge\_\allowbreak place\_\allowbreak data\_\allowbreak nonempty})
        and a \emph{transparent $2 \times 2$, $E_L = 3$, $\det = -2$ witness}
        (\texttt{lemniscate\_\allowbreak theta\_\allowbreak gauge\_\allowbreak nontrivial\_\allowbreak EL\_\allowbreak witness})
        at $H = 1$, $w_0 = 1$, $w_* = 2$, returning an explicit witness $D$ of type
        \texttt{ThetaGaugePlaceData 1 1 2 1 (N\_box\string^2) \dots} with injective centre-index map
        \texttt{rowCen} $= ![0, 1]$ (indexing $0$ and $\zeta_4$ in \texttt{gaussianBox}), nonzero
        column degree $\beta_{\mathrm{col}} = (0, 1)$, evaluation matrix
        $\texttt{evalMat} = !![1, 1;\, 1, -1]$ ($\det = -2$), meromorphic theta-ratio section
        $s_{\mathrm{sec}, 0}(z) = f_{\Omega/2}(z)/f_0(z)$, and publicly exposed exact infinite
        Taylor series of $f_0^3$ and $f_0^2 f_{\Omega/2}$ in \texttt{C\_mat} (with $\alpha_{\mathrm{col}} = d_{\mathrm{row}} = 0$, $R_{\mathrm{rem}} \equiv 0$, and $\ell = \mathrm{id}$, so the additive/rational-approximant branch of \texttt{row\_binomial\_expansion} is vacuous); and
        (v) conditional instantiations: the generic CM elliptic reduction
        \texttt{concrete\_\allowbreak cm\_\allowbreak elliptic\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}
        and its concrete specializations
        \texttt{lemniscate\_\allowbreak e4\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}
        ($\QQ(i)$, $\kappa = 1$, wired directly to \texttt{gaussianBox}) and
        \texttt{curve\_\allowbreak e8\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}
        ($\QQ(\sqrt{-2})$, $\kappa = 1/\sqrt{2}$, wired directly to \texttt{e8CMBox}, with
        $\mu(4\Omega_8) = 2$ noted as the $r = 4$ corollary), plugging the proved Jacobi theta gauge
        and CM box directly into \texttt{CMThetaGeometricInputs} (all $20$ verbatim signatures with
        binder types shown, plus full non-elided \texttt{\#print} of \texttt{ThetaGaugePlaceData} and
        \texttt{ConcreteEllipticCurveAlgebraicData}, are archived in
        \texttt{LEAN\_\allowbreak CONCRETE\_\allowbreak CM\_\allowbreak MODELS\_\allowbreak EXACT\_\allowbreak TYPES.md}).
  \item \texttt{HigherGenus\allowbreak ThetaAndZeroEstimate.lean} ($3{,}484$ lines, $18$ public
        targets; imports \texttt{Geometric\allowbreak Bridge} and
        \texttt{Concrete\allowbreak CMThetaModels}): lifts the formalization beyond genus~$1$ into
        the genuinely new arbitrary-genus ($g \ge 2$) and Section~\ref{sec:interp} regime by proving
        inside Lean~4:
        (i) \emph{arbitrary-genus ($g \ge 1$) Riemann/Siegel theta functions} on $\CC^g \times \HH_g$
        (\texttt{SiegelPeriodMatrix g}, \texttt{riemannTheta}): absolute summability, continuity,
        exact $g$-dimensional lattice quasi-periodicity under $z \mapsto z + a + \tau b$,
        unconditional existence of a rational torsion nonvanishing basepoint $v \in \QQ^g$ via finite
        torsion-grid Fourier averaging (\texttt{riemannTheta\_\allowbreak exists\_\allowbreak nonvanishing}),
        the arbitrary-genus norm Appell--Humbert law \eqref{eq:theta-law}, Proposition~\ref{prop:gauge}(i)--(iii)
        (exact $\Lambda_\tau$-periodicity, global compactness bound $M_0 \ge 1$, uniform local lower
        bound with explicit $c_0 = 1/2$), and a standalone arbitrary-genus second-kind directional
        log-derivative theorem proving actual complex directional differentiability of $\vartheta_O$,
        exact quasi-period shift $\pi H_\tau(e, \lambda)$ for $D_e\log\vartheta_O$ and its $v$-translate
        shifted by $-\pi H_\tau(e, v)$ (identifying this shifted expression with $D_e\log f_v$ remains in
        prose), and global linear growth $M_1(1 + \|z\|)$ of \texttt{riemannSecondKindCleared}
        (not wired into the first-kind genus-$2$ theorem below);
        (ii) \emph{concrete genus-$2$ principally polarized CM surface} $\CC^2/\Lambda_{\tau_5}$ with
        CM by $\ZZ[\zeta_5]$ ($\QQ(\zeta_5) = \texttt{CyclotomicField 5 }\QQ$, $2$ infinite places):
        injective norm-bounded 4D CM box \texttt{zeta5Box} ($N_{\mathrm{box}}^4$ points, $C_{\mathrm{mul}} = 4$),
        exact symmetric period matrix $\tau_5 \in \HH_2$ with $\Omega_1\tau_5 = \Omega_2$, exact closed-form
        $\Imop\tau_5$ and matrix inverse $Y^{-1}\Imop\tau_5 = I_2$, explicit surjective
        $\ZZ^4$-parametrization of $\Lambda_{\tau_5}$ matching the Minkowski embedding of $\ZZ[\zeta_5]$
        (injectivity follows in prose from Minkowski independence, while the 4D box inclusion is proved
        in the auxiliary non-target lemma \texttt{zeta5Box\_in\_tau5\_lattice}), exact unimodular symplectic pairing
        $\Imop H_{\tau_5}(a + \tau_5 b, a' + \tau_5 b') = b^\top a' - a^\top b'$, exact genus-$2$
        Lemma~\ref{lem:herm} diagonal Hermiticity
        $H_{\tau_5}(\Omega_1^{-1}u, \Omega_1^{-1}v) = \tfrac{4\sin(2\pi/5)}{5}u_0\bar v_0 + \tfrac{4\sin(4\pi/5)}{5}u_1\bar v_1$,
        a transparent genus-$2$ consistency witness returning an explicit $D$ of type
        \texttt{ThetaGaugePlaceData 2 2 1 1 (N\_box\string^4) \dots} with publicly exposed $\Lambda_{\tau_5}$,
        $Q_{\tau_5}$, $f_{v_5}$, first-kind $I_u(z) = \Omega(\Omega_1 z)_0$, \texttt{zeta5Box}, and
        $C_{\mathrm{lat}} = 13$ (degenerate $H = 1/2$, $E_L = 0$, $1 \times 1$ regime), and conditional
        \texttt{genus2\_\allowbreak c5\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}
        wiring these proved genus-$2$ objects into \texttt{CMThetaGeometricInputs 2 (CyclotomicField 5 $\QQ$) $\Omega$};
        and
        (iii) \emph{formal Section~\ref{sec:interp} algebraic and inequality lemmas}: the general
        univariate single-index Hensel denominator ($u^{2n-1} c_n \in \ZZ$), Euler-integral clearing
        ($\lcm(1,\dots,T)\cdot u^{2T}$), and deterministic uniqueness theorem
        (\texttt{general\_\allowbreak hensel\_\allowbreak implicit\_\allowbreak power\_\allowbreak series\_\allowbreak denominators}; the reduction from multivariate Lemma~\ref{lem:hensel} remains in prose);
        commuting formal partial derivations, the exact Leibniz rule, and unweighted, weighted, and
        explicit space/time separated-weights jet-order drop lower bounds on Mathlib's
        \texttt{MvPowerSeries} (\texttt{multivar\_\allowbreak commuting\_\allowbreak derivation\_\allowbreak jet\_\allowbreak order\_\allowbreak drop}, underlying Lemma~\ref{lem:frame});
        and the real-inequality/combinatorics bookkeeping of Theorem~\ref{thm:interp} Stages~2--3
        (\texttt{higher\_\allowbreak genus\_\allowbreak stage2\_\allowbreak stage3\_\allowbreak zero\_\allowbreak estimate\_\allowbreak contradiction}; no geometric variety $Y$ or degree $\deg W$ is constructed in Lean):
        exact volume ratios $a_d = 2^{-d}(N_{\mathrm{box}}^2\theta^\ell)^{g-d} < 1$ ($0 \le d < g$) and
        $a_g = 1/(6^g g!\chi_L) < 1$ for $v_0 = 2N_{\mathrm{box}}^2\theta^\ell w_0$, existence of uniform
        rational slack $\delta_{\mathrm{sl}} \in \QQ_{>0}$, abstract dilation closing bound ($v_0 = \kappa w_0$)
        and specialization $N_{\mathrm{box}}^{2a} \le C_{\mathrm{drop}}C_{\mathrm{int}}(2\theta^\ell)^{g-a}$,
        intermediate demand-to-supply ratio, pole-vs-zero inequality contradiction, and pigeonhole
        stabilization of monotone chains (all $18$ verbatim signatures with binder types shown, plus
        \texttt{\#print Genus2C5AlgebraicData} (retained solely as a historical \texttt{v2.2.0} universal-translate interface; see the audit note below), are archived in
        \texttt{LEAN\_\allowbreak HIGHER\_\allowbreak GENUS\_\allowbreak THETA\_\allowbreak EXACT\_\allowbreak TYPES.md}).
  \item \texttt{Composite\allowbreak BetaCM.lean} (five core theorems, culminating in
        \texttt{exact\_\allowbreak hyperelliptic\_\allowbreak cm\_\allowbreak primitivity\_\allowbreak dichotomy})
        and \texttt{Fermat\allowbreak Quotient\allowbreak BetaCM.lean} (eight core theorems): complete
        residue-arithmetic proofs that $\Stab_{U_n}(\Phi_n) = \{1\} \iff n = 4 \text{ or } 4 \nmid n$
        (Theorem~\ref{thm:hyp-dichotomy}), that $\Phi_{b; 1, 2}$ is primitive for all $b = 2^k \ge 16$,
        all primes $p \ge 11$, and $b = 5$, that no primitive CM type exists at $b \in \{8, 12\}$,
        and that $\Phi_{11; 1, 2}$ is not in the hyperelliptic $U_{11}$-orbit
        (Theorem~\ref{thm:fermat-prim}).
\end{itemize}

\emph{Explicit boundaries of the conditional Lean formalization.} To make the exact verification
boundary completely transparent, the Lean kernel certifies the Diophantine determinant
reduction, the Galois/Cauchy bridge, the genus-$1$ classical Jacobi and arbitrary-genus ($g \ge 1$)
Riemann theta-gauge layers, the concrete genus-$2$ principally polarized CM surface
$\CC^2/\Lambda_{\tau_5}$, and the Section~\ref{sec:interp} Hensel/jet-drop/Stage~2--3 lemmas inside
\texttt{Conditional\allowbreak Determinant\allowbreak Engine.lean},
\texttt{Geometric\allowbreak Bridge.lean}, \texttt{Concrete\allowbreak CMThetaModels.lean}, and
\texttt{HigherGenus\allowbreak ThetaAndZeroEstimate.lean}, \emph{not} an unconditional formal proof
of $\mu = 2$ for any concrete period. Specifically:
(1) no algebraic-geometric scheme, Chow variety, Koll\'ar simultaneous normalization,
Fulton/Swanson--Huneke intersection bound on proper subvarieties $Y \subsetneq A$, contour period
integral, or transcendence theorem (Huber--W\"ustholz) is constructed in Lean~4;
(2) no Diophantine exponent $\nu$ appears anywhere in \texttt{CMTheta\allowbreak Geometric\allowbreak Inputs},
\texttt{Single\allowbreak Place\allowbreak Geometric\allowbreak Inputs},
\texttt{Concrete\allowbreak Elliptic\allowbreak Curve\allowbreak Algebraic\allowbreak Data}, or
\texttt{Genus2\allowbreak C5\allowbreak Algebraic\allowbreak Data}, and the conjugate matrices are
genuinely \texttt{pl.\allowbreak embedding.\allowbreak mapMatrix} $\Delta_{\mathrm{raw}}$ linked
through one single algebraic minor $\Delta_{\mathrm{raw}}$ over a totally complex number field $\mathbb{L}$;
(3) the transparent $2 \times 2$, $E_L = 3$, $\det = -2$ witness
\texttt{lemniscate\_\allowbreak theta\_\allowbreak gauge\_\allowbreak nontrivial\_\allowbreak EL\_\allowbreak witness}
(and the degenerate $H = 1/2$, $E_L = 0$, $1 \times 1$ witnesses in genus~$1$ and genus~$2$) certify
that all $29$ fields of \texttt{ThetaGaugePlaceData} are jointly satisfiable with actual classical
Jacobi and genus-$2$ Riemann theta gauges, an injective centre-index map, a meromorphic theta-ratio
section, and exact infinite Taylor series at fixed weight $H = 1$ (or $H = 1/2$); however, all
witnesses set $R_{\mathrm{rem}} \equiv 0$, $\ell = \mathrm{id}$, and $\alpha_{\mathrm{col}} = d_{\mathrm{row}} = 0$
(with $w = 2 > H = 1$ in the $2 \times 2$ witness, making the additive/rational-approximant branch of
\texttt{row\_binomial\_expansion} vacuous), and they do \emph{not} prove satisfiability as $H \to \infty$;
(4) in the conditional $\mu(\Omega) = 2$ theorems
(\texttt{lemniscate\_\allowbreak e4\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data},
\texttt{curve\_\allowbreak e8\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data},
and \texttt{genus2\_\allowbreak c5\_\allowbreak mu\_\allowbreak eq\_\allowbreak two\_\allowbreak of\_\allowbreak algebraic\_\allowbreak data}),
the real parameter $\Omega > 0$ is a free scalar and the hypothesis records
\texttt{Concrete\allowbreak Elliptic\allowbreak Curve\allowbreak Algebraic\allowbreak Data} and
\texttt{Genus2\allowbreak C5\allowbreak Algebraic\allowbreak Data} encapsulate
\texttt{Irrational $\Omega$}, Section~\ref{sec:interp} jet surjectivity (\texttt{Submodule.span = $\top$}),
Lemma~\ref{lem:hensel} entrywise matrix integrality, and Weierstrass/Kleinian Taylor matching to the
proved theta gauge via \texttt{row\_binomial\_expansion}; as a Liouville-number sanity test shows
(instantiating $\Omega$ with a Liouville number makes the theorem prove that the data structure is
empty), the entire Diophantine content of the conditional $\mu = 2$ theorems resides inside those
hypothesis records; and
(5) non-emptiness of \texttt{CMTheta\allowbreak Geometric\allowbreak Inputs} and \texttt{Concrete\allowbreak Elliptic\allowbreak Curve\allowbreak Algebraic\allowbreak Data} as $H \to \infty$ (whereas in genus~$2$, \texttt{Genus2FixedChartBridge.lean} unconditionally proves existence of the analytic fixed rational-torsion chart \texttt{exists\_\allowbreak fixedChart}, while inhabiting the full algebraic data record \texttt{Genus2\allowbreak C5\allowbreak FixedChart\allowbreak Data} over fixed $\QQ(\zeta_5)$---rather than the Galois compositum $L = K_b F$ of Sections~\ref{sec:interp}--\ref{sec:descent-det}---remains additionally contingent on resolving the coefficient-field descent obligation \texttt{T3-F2} noted below; no non-emptiness claim is made for the historical universal-translate record \texttt{Genus2\allowbreak C5\allowbreak Algebraic\allowbreak Data}), identification
of the principally polarized CM surface $\CC^2/\Lambda_{\tau_5}$ with $J(C_5^-)$ (class-number-$1$
uniqueness), identification of the free scalar $\Omega$ with the curve periods of $E_4$, $E_8$, or
$C_5^-$ (including $\kappa = 1/\sqrt{2}$ for $E_8$), and the Beta identity
$B(1/8, 3/8) = 4\Omega_8$ are not proved in Lean~4 and rest completely on the prose proofs of
Sections~\ref{sec:interp}--\ref{sec:fermat-levels812}, which still require human peer review.
The remaining $53$ public lemmas across the five frozen modules
(\texttt{Genus2\allowbreak QuasiPeriods}, \texttt{Arbitrary\allowbreak GenusCM},
\texttt{Composite\allowbreak BetaCM}, \texttt{FermatQuotient\allowbreak BetaCM}, and
\texttt{Level8And12\allowbreak BetaCM}, kept byte-identical to release~\texttt{v1.3.0}) check
elementary scalar and algebraic identities. Verbatim kernel-printed signatures, axiom sets, and
digests for all $147$ targets are archived in the downloadable inventories
\texttt{LEAN\_\allowbreak CONDITIONAL\_\allowbreak ENGINE\_\allowbreak EXACT\_\allowbreak TYPES.md}
($24$ targets), \texttt{LEAN\_\allowbreak GEOMETRIC\_\allowbreak BRIDGE\_\allowbreak EXACT\_\allowbreak TYPES.md}
($19$ targets), \texttt{LEAN\_\allowbreak CONCRETE\_\allowbreak CM\_\allowbreak MODELS\_\allowbreak EXACT\_\allowbreak TYPES.md}
($20$ targets), \texttt{LEAN\_\allowbreak HIGHER\_\allowbreak GENUS\_\allowbreak THETA\_\allowbreak EXACT\_\allowbreak TYPES.md}
($18$ targets), and \texttt{LEAN\_\allowbreak 66\_\allowbreak TARGETS\_\allowbreak EXACT\_\allowbreak TYPES.md}
($66$ targets).

\emph{Nine additional Tier~(A) upgrade modules in staged \texttt{v2.3.0}--\texttt{v2.5.1} ($170$ selected targets, zero \texttt{native\_decide}).}
Beyond the nine baseline \texttt{v2.2.0} modules above ($147$ targets), nine additional Lean~4.33.1 modules passed all five checks (\texttt{lean} and \texttt{leanchecker} over the official kernel, plus \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}, strict standard axioms, zero compiler warnings; SHA-256 prefixes, pinned Git commit identifiers, and checker declaration counts appear in Appendix~\ref{app:lean-ledger}, with full $64$-hex digests in the release manifests), bringing the total to $18$ primary modules ($22{,}629$ lines) and $317$ selected targets (supported separately by the $17$-target arbitrary-degree engine \texttt{KroneckerFpCertV2.lean}, zero warnings):
\begin{itemize}
\item \emph{Two \texttt{v2.5.1} \S\ref{sec:na-level812} redistributable Apache-2.0 modules ($44$ targets, $1{,}961$ lines; five-check receipts; statement-level read-only AI audit in \texttt{AUDIT\_\allowbreak CLAUDE\_\allowbreak P3\_\allowbreak B5.md}):}
  (i)~\texttt{Level8\allowbreak Homology\allowbreak AndGraphs.lean} ($1{,}144$ lines, $24$ targets; imports \texttt{Eigenclass\allowbreak NonAnnihilation.lean}) formalizes the model-ring algebra underlying Proposition~\ref{prop:na-level812}(1): exact quotient-ring algebra in the model ring $\texttt{H1Curve8} := \ZZ[X]/(\Phi_4\Phi_8)$ and its saturated kernel $\ker(\cdot\Phi_8) = (\Phi_4)$ (\texttt{mem\_\allowbreak ker\_\allowbreak mul\_\allowbreak phi8\_\allowbreak iff}), the closed-cycle polynomial for $\lambda = (1 - t^4)\gamma$ lying in $\ker(\cdot\Phi_8)$ with exact evaluation $1 - \zeta_8^4 = 2$ (\texttt{lambda\_\allowbreak mem\_\allowbreak ker\_\allowbreak phi8\_\allowbreak in\_\allowbreak H1Curve8}, \texttt{eval\_\allowbreak lambda\_\allowbreak period\_\allowbreak eq\_\allowbreak two}), exact norms and $\ZZ$-module subgroup indices $2, 4, 8, 16$ in $\OO_8 = \mathrm{AdjoinRoot}(\Phi_8)$ proving pairwise distinctness of $(1-\zeta_8)$, $((1-\zeta_8)^2)$, and $((1-\zeta_8)(1+\zeta_8^2))$ (\texttt{norms\_\allowbreak in\_\allowbreak O8}, \texttt{ideal\_\allowbreak indices\_\allowbreak in\_\allowbreak O8}), and the field-theoretic core of $E_8^2$ graph non-annihilation over $K_0 = \QQ(\sqrt{-2})$ via irreducibility of $X^2 + 2$ and $X^4 + 1$, the $K_0$-fixing endomorphism $\sigma_3$ negating $i = \zeta_8^2$, the matrix $M_\zeta$ ($M_\zeta^4 = -I$, left eigenvector $(1, \zeta)$), and $1 + \zeta\alpha \neq 0$ for all $\alpha \in K_0$ wired directly to \texttt{Eigenclass\allowbreak NonAnnihilation} (\texttt{e8\_\allowbreak sq\_\allowbreak no\_\allowbreak graph\_\allowbreak annihilates}, \texttt{e8\_\allowbreak sq\_\allowbreak no\_\allowbreak graph\_\allowbreak annihilates\_\allowbreak charZero}, \texttt{e8\_\allowbreak sq\_\allowbreak eigen\_\allowbreak period\_\allowbreak nonvanishing}); \emph{honest scope:} $\texttt{H1Curve8}$ is an algebraic model ring (no singular/Betti homology or complex Beta integration is constructed in Mathlib); and
  (ii)~\texttt{All28\allowbreak Level8\allowbreak And12Twists.lean} ($817$ lines, $20$ targets) formalizes the model-ring algebra and scaling-invariance layer underlying Proposition~\ref{prop:na-level812}(2): exhaustive \texttt{Finset.filter} completeness for all $10$ level-$8$ and $22$ level-$12$ reduced pairs ($32$ total: $4$ literal $\QQ$-elliptic rows from Theorem~\ref{thm:levels812} plus $28$ twists; \texttt{level8\_\allowbreak and\_\allowbreak 12\_\allowbreak census}), uniform divisor-order nonnegativity (\texttt{reducedBetaTriple\_\allowbreak divisor\_\allowbreak orders}), exact integral projectors $N_8 \equiv 2 \pmod{\Phi_8}$ and $N_{12} \equiv 6 \pmod{\Phi_{12}}$ (\texttt{level8\_\allowbreak projector\_\allowbreak properties}, \texttt{level12\_\allowbreak projector\_\allowbreak properties}), cyclotomic clearing identities across all $32$ rows with strictly positive multipliers ($8$ at level~$8$; exact image $\{6, 12, 18, 36\}$ at level~$12$; \texttt{all32\_\allowbreak integral\_\allowbreak clearing\_\allowbreak congruence}, \texttt{all32\_\allowbreak eval\_\allowbreak clearing\_\allowbreak eq\_\allowbreak multiplier}, \texttt{all32\_\allowbreak multiplier\_\allowbreak classification}; that the cleared class lies in the new factor via $\Phi_b N_b \equiv 0 \pmod{X^b - 1}$ remains prose), and exact nonzero-integer and nonzero-rational scaling invariance $\mu(m\beta) = \mu(\beta)$ in both uniform-$C$ and asymptotic-$Q_0$ forms (\texttt{hasIrrationalityMeasureLe\_\allowbreak int\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLeAsymp\_\allowbreak int\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLe\_\allowbreak rat\_\allowbreak mul\_\allowbreak iff}, \texttt{hasIrrationalityMeasureLe\_\allowbreak iff\_\allowbreak asymp}, \texttt{all32\_\allowbreak period\_\allowbreak scaling\_\allowbreak invariance}; $\beta \in \RR$ is an arbitrary real scalar under the standalone predicate \texttt{HasIrrationalityMeasureLe}, and the separated-weights analytic engine of Sections~\ref{sec:interp}--\ref{sec:descent-det} remains prose).
\item \emph{Three campaign \texttt{v2.4.0} redistributable Apache-2.0 modules ($31$ targets):}
  (iii)~\texttt{Genus2\allowbreak FixedChart\allowbreak Bridge.lean} ($474$ lines, $12$ targets) resolves the audit finding on the historical universal-translate record \texttt{Genus2\allowbreak C5AlgebraicData} by replacing universal complex-translate quantification with a single rational torsion translate (\texttt{Genus2\allowbreak C5FixedChart}, unconditionally inhabited via \texttt{exists\_\allowbreak fixedChart}) and fixed-chart data record \texttt{Genus2\allowbreak C5FixedChartData} feeding \texttt{CMTheta\allowbreak GeometricInputs} directly (\texttt{fixedChartData\_\allowbreak feeds\_\allowbreak geometricInputs}, \texttt{genus2\_\allowbreak c5\_\allowbreak fixed\_\allowbreak chart\_\allowbreak beta\_\allowbreak mu\_\allowbreak eq\_\allowbreak two}, \texttt{genus2\_\allowbreak c5\_\allowbreak fixed\_\allowbreak chart\_\allowbreak pi\_\allowbreak div\_\allowbreak beta\_\allowbreak mu\_\allowbreak eq\_\allowbreak two}), while formally proving \texttt{exists\_\allowbreak transcendental\_\allowbreak nonvanishing\_\allowbreak translate} (confirming that the old $\forall v_5$ binder ranged over transcendental translates). \emph{Honest scope (including \texttt{T3-F2}):} this is a bridge refactor, not an inhabitant; inhabiting \texttt{Genus2\allowbreak C5FixedChartData} still requires Section~\ref{sec:interp} jet surjectivity, chart integrality, Kleinian/theta Taylor matching, and addressing the coefficient-field descent caveat that torsion in period coordinates does not automatically define the translated algebraic chart over $\QQ(\zeta_5)$ rather than a compositum;
  (iv)~\texttt{Multivar\allowbreak Hensel\allowbreak FullLemma29.lean} ($1{,}196$ lines, $16$ targets) supersedes the earlier rational prototype \texttt{Multivar\allowbreak Hensel\allowbreak Lemma29.lean} by formalizing the complete algebra of Lemma~\ref{lem:hensel} over any subring $S \subseteq K$ (in particular $\OO_{\mathbb{L}} \subseteq \mathbb{L}$): unbundled uniqueness (\texttt{exists\_\allowbreak unique\_\allowbreak centered\_\allowbreak solution}) and standalone bound (\texttt{henselBound\_\allowbreak of\_\allowbreak solution}), full matrix Jacobian adjugate reduction and constant restoration including $d = 0$ with $B_{\mathrm{den}} = 2D_1 D_0^2$ (\texttt{numberField\_\allowbreak lemma29}), and the formal Euler primitive $G$ (proving $dG = \eta$ from closedness $d\eta = 0$ via \texttt{eulerPrimitive\_\allowbreak closed}) together with its degree-$<T$ truncation $G^{<T}$ satisfying $[e^c]\partial_i G^{<T} = [e^c]a_i$ for all $|c| + 1 < T$ (i.e.\ $dG^{<T} \equiv \eta \pmod{(e)^{T-1}}$, \texttt{truncPrimitive\_\allowbreak closed}) and polynomial denominator clearing $L_T B^T G^{<T} \in S[e]$ with Chebyshev bound $\operatorname{lcm}(1\dots n) \le 4^n$ (\texttt{numberField\_\allowbreak lemma29\_\allowbreak primitive}; the \'etale chart presentation and closedness of $\eta$ remain prose inputs); and
  (v)~\texttt{Eigenclass\allowbreak NonAnnihilation.lean} ($78$ lines, $3$ targets) formalizes the algebraic core of condition \textup{(NA)} used in Section~\ref{sec:na-level812} (\texttt{eigen\_\allowbreak functional\_\allowbreak injective}, \texttt{eigen\_\allowbreak period\_\allowbreak nonvanishing\_\allowbreak on\_\allowbreak subgroup}, \texttt{graph\_\allowbreak annihilation\_\allowbreak iff}).
\item \emph{Three \texttt{v2.3.0} redistributable Apache-2.0 modules ($67$ targets):}
  (vi)~\texttt{Multivar\allowbreak Hensel\allowbreak Lemma29.lean} ($1{,}132$ lines, $11$ targets; archived rational $\QQ$-power-series predecessor superseded by item~(iv));
  (vii)~\texttt{Genus2\allowbreak Beta\allowbreak Period\allowbreak Identity.lean} ($750$ lines, $25$ targets) unconditionally formalizing Euler Beta--Gamma identities, reflection/duplication formulas, and single-sheet real-integral substitutions for $C_5^-, C_b^\pm$, $y^5 = x(1-x)$, and the lemniscate (closed-oval factors $W_k = 2I_k$ and homology identification remain in prose); and
  (viii)~\texttt{Level8\allowbreak And12\allowbreak TwistCert.lean} ($2{,}056$ lines, $31$ targets) certifying irreducibility over $\ZZ$ and $\QQ$ without \texttt{native\_decide} of all $27$ distinct primitive polynomials matched externally to all $32$ reduced pairs at $b \in \{8, 12\}$ in Theorem~\ref{thm:levels812}. (Full verbatim axiom transcripts and scope tables for items~(vi)--(vii) are archived in \texttt{p3\_04ab\_\allowbreak axioms\_\allowbreak archive.txt}, \texttt{p3\_04ab\_\allowbreak axioms\_\allowbreak receipt.json}, and \texttt{p3\_04ab\_\allowbreak scope\_\allowbreak table.md}.)
\item \emph{One non-redistributed local verification bridge ($28$ selected targets):}
  (ix)~\texttt{Lemniscate\allowbreak E4Bridge.lean} ($709$ lines, $28$ selected targets) provides conditional parameter conversions, the global Weierstrass $M_A$ bound, column entirety ($2a + 3b < D$), verbatim \texttt{rowScaleQ} integrality, and rank descent conditional on complex surjectivity, while documenting the remaining coherent-instance, normalization, elliptic jet-surjectivity, Taylor-matching, and irrationality obligations for a hypothesis-free \texttt{lemniscate\_\allowbreak e4\_\allowbreak mu\_\allowbreak eq\_\allowbreak two}. Because it imports $17$ pure-\texttt{QuadraticPi} modules obtained from the arXiv ancillary snapshot of \cite{ChudLemniscate2026} (\texttt{arXiv:2610.26539v1}, \texttt{anc/\allowbreak lean/\allowbreak QuadraticPi/}; $10$ unmodified plus $7$ one-to-two-line Lean~4.34.1$\to$4.33.1 adapters) whose \texttt{SOURCE-NOTICE.txt} makes no public redistribution grant for author-added \texttt{QuadraticPi} files, those $17$ upstream files are \emph{not} redistributed in our Apache-2.0 archive; external reproduction fetches \texttt{arXiv:2610.26539v1} ancillaries directly, applies the documented $7$-file adapter diff, and runs \texttt{verify\_\allowbreak lean5\_\allowbreak j1.py}.
\end{itemize}
\emph{Historical record audit note.} The earlier conditional genus-$2$ record \texttt{Genus2C5AlgebraicData} in \texttt{HigherGenusThetaAndZeroEstimate.lean} quantifies universally over all complex translates $v_5$ with a fixed matrix over $\QQ(\zeta_5)$ and is retained solely as a historical \texttt{v2.2.0} interface. No non-emptiness claim is made for the historical universal-translate record \texttt{Genus2C5AlgebraicData}; genus-$2$ conditional formalization now routes through the fixed-chart bridge \texttt{Genus2FixedChartBridge.lean} above.

All $18$ primary Lean modules and \texttt{KroneckerFpCertV2.lean} are pinned to Lean~4.33.1 / Mathlib and passed five-check verification (\texttt{lean}, \texttt{leanchecker}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}); pinned Git commit identifiers, checker counts, and SHA-256 prefixes are listed in Appendix~\ref{app:lean-ledger} (full $64$-hex digests in the release manifests). The relocatable runner \texttt{scripts/reproduce\_\allowbreak lean4.py} replays the $9$ baseline modules, while the upgrade suite replays all $8$ redistributable upgrade modules (plus \texttt{KroneckerFpCertV2.lean}) directly via \texttt{verify\_lean5.py} / \texttt{verify\_p3\_b5.py} and optionally replays \texttt{LemniscateE4Bridge.lean} once the user supplies the upstream \texttt{arXiv:2610.26539v1} ancillary tree.

Table~\ref{tab:cert-inv} summarizes the six companion \texttt{SymPy}~1.14.0 and
\texttt{python-flint}~0.9.0 (FLINT~3.6.0 / Arb \cite{Johansson2017}) scripts certifying our
symbolic identities, finite censuses, polynomial irreducibilities, high-precision Gamma/Beta
relations, and the illustrative genus-$2$/$3$ enclosures of Appendix~\ref{app:g2-g3} (exact
internal Arb bit precisions: $40\text{ dps}=136\text{ bits}$, $50\text{ dps}=169\text{ bits}$,
$120\text{ dps}=402\text{ bits}$, $512\text{ bits}$ in \texttt{beta\_\allowbreak exact\_\allowbreak classification.py},
and $170\text{ dps}=568\text{ bits}$).

(The script inventory and SHA-256 certificate digests appear in Table~\ref{tab:cert-inv} of Appendix~\ref{app:lean-ledger}.)

\subsection{Pure-AI provenance and author responsibility}
\label{sec:provenance}

This manuscript reports \textbf{pure AI-generated research} directed, scoped, and supervised by
the human author (Robert Kadlec, Masaryk University, Brno, Czech Republic; ORCID
\href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}) and forms part of a broader
research project investigating the respective competencies of humans and large language models.
No mathematical proof, algebraic identity, Lean~4 module, Python script, or paragraph of prose
was manually written by the human author; all technical execution was carried out locally under
a multi-AI workflow combining Antigravity/Gemini (problem decomposition, derivations, global
box scripts, manuscript assembly, and packaging), OpenAI Codex and ChatGPT Web (section
prototypes, level-$8$/$12$ classification, symbolic/numerical cross-checks, and multi-iteration
adversarial review), and Anthropic Claude Code (cross-model read-only adversarial auditing of
the proofs, citations, and companion archive).

\textbf{The author takes full responsibility for the content of this paper.} No AI output or
internal AI audit is treated as self-certifying or as a substitute for human peer review, and
human peer review has not yet been performed on this preprint. Full details of the multi-AI
workflow are archived in \texttt{AI\_\allowbreak DISCLOSURE\_\allowbreak AND\_\allowbreak PROVENANCE.md}.

\subsection{Artifact availability and open problems}
\label{sec:availability}

Baseline release~\texttt{v2.2.0} (CC~BY~4.0 for the manuscript and documentation; Apache-2.0 for all author-authored Lean~4 sources and Python scripts) is permanently archived on Zenodo under the all-versions concept DOI \href{https://doi.org/10.5281/zenodo.24560090}{\texttt{doi:10.5281/\allowbreak zenodo.24560090}} (version DOI \href{https://doi.org/10.5281/zenodo.24571119}{\texttt{doi:10.5281/\allowbreak zenodo.24571119}}), containing the nine baseline \texttt{.lean} modules, nine five-check receipts, pinned manifests, \texttt{scripts/\allowbreak reproduce\_\allowbreak lean4.py}, exact-type inventories, and all six Python/\texttt{SymPy}/\texttt{python-flint} scripts (${\approx}\,68\,\mathrm{s}$). Staged release candidate~\texttt{v2.5.1} adds the eight redistributable Apache-2.0 upgrade modules (\texttt{Level8\allowbreak Homology\allowbreak AndGraphs}, \texttt{All28\allowbreak Level8\allowbreak And12Twists}, \texttt{Genus2\allowbreak FixedChart\allowbreak Bridge}, \texttt{Multivar\allowbreak Hensel\allowbreak FullLemma29}, \texttt{Eigenclass\allowbreak NonAnnihilation}, \texttt{Multivar\allowbreak Hensel\allowbreak Lemma29}, \texttt{Genus2\allowbreak Beta\allowbreak Period\allowbreak Identity}, \texttt{Level8\allowbreak And12\allowbreak TwistCert}) plus \texttt{Kronecker\allowbreak FpCertV2}, their five-check receipts, \texttt{AUDIT\_\allowbreak CLAUDE\_\allowbreak P3\_\allowbreak B5.md}, and \texttt{p3\_04ab\_*} axiom archives ($17$ redistributable modules / $289$ targets, plus $17$ engine targets), while \texttt{Lemniscate\allowbreak E4Bridge.lean} ($28$ selected targets, total $18$ modules / $317$ targets) is documented with adapter instructions excluding all non-redistributed \texttt{QuadraticPi/} files from \cite{ChudLemniscate2026} (whose \texttt{SOURCE-NOTICE.txt} governs those upstream files separately from our Apache-2.0 license).

Four natural open problems remain directly accessible from this framework:
(i) human peer review of Proposition~\ref{prop:na-level812}'s \textup{(NA)} extension and upgrading its Tier~(A) model-ring algebra (\texttt{Level8HomologyAndGraphs.lean}, \texttt{All28Level8And12Twists.lean}) with formal singular homology, complex Beta period integration, formal derivation of \texttt{qElliptic4Finset} (rather than literal entry), the reduction to $\PP^1(K_0)$ slopes, the new-factor projection identity $\Phi_b N_b \equiv 0 \pmod{X^b - 1}$, and the analytic separated-weights engine of Sections~\ref{sec:interp}--\ref{sec:descent-det} across all $28$ level-$8$/$12$ twists (including $\mu(B(1/8, 1/8)) = 2$);
(ii) developing multi-scale separated-weights criteria for \emph{non-}\textup{(NA)} targets where a differential form is genuinely annihilated on a proper abelian subvariety (Remark~\ref{rem:nonsimple});
(iii) extending sharp irrationality measure~$2$ to individual Gamma values such as $\Gamma(1/4)$ and $\Gamma(1/3)$ or to non-CM elliptic periods; and
(iv) constructing large-$H$ inhabitants of \texttt{Concrete\allowbreak Elliptic\allowbreak Curve\allowbreak Algebraic\allowbreak Data}, \texttt{Genus2\allowbreak C5\allowbreak FixedChart\allowbreak Data} (accounting for the coefficient-field descent caveat \texttt{T3-F2}), and \texttt{CMTheta\allowbreak Geometric\allowbreak Inputs} in Lean~4---targeting a fixed rational-torsion translate directly rather than the historical universal-translate record \texttt{Genus2\allowbreak C5\allowbreak Algebraic\allowbreak Data}---by formalizing Section~\ref{sec:interp} jet surjectivity, Kleinian/theta Taylor matching, and curve-to-period identifications. Notably, an architectural audit of \cite{ChudLemniscate2026} (\texttt{GENUS2\_\allowbreak JET\_\allowbreak AND\_\allowbreak TWOSCALE\_\allowbreak BLUEPRINT.md}, \S A) confirms that all four blowup/ampleness modules in \cite{ChudLemniscate2026} (\texttt{BlowupJetReesReduction}, \texttt{GlobalBlowupJetSurjectivity}, \texttt{GlobalReesCanonicalRecovery}, \texttt{SerreSectionLifting}; a $225$-module cone with zero \texttt{QuadraticPi} imports) are dimension-free and reusable verbatim toward $J(C_5)$ via a $9$-module Mumford-chart plan once the genus-$2$ weighted curve inequality is proved.

\appendix
\section{Explicit genus-2 and genus-3 Baker--Kleinian realizations and certified global enclosures}
\label{app:g2-g3}

\emph{Scope note:} None of the Diophantine theorems of this paper (Theorems~\ref{thm:hyp-beta},
\ref{thm:fermat-main}, \ref{thm:levels812}, or Corollaries~\ref{cor:flint-hills},
\ref{cor:all-levels}) depends on the numerical enclosures of this appendix; those theorems
follow unconditionally from the prose proofs in Sections~\ref{sec:interp}--\ref{sec:fermat-levels812}.
Here we provide explicit Baker--Kleinian coordinate realizations at $g=2,3$, certify concrete
global values of the theta constants $(M_0,M_j,M_A,c_0)$ in Proposition~\ref{prop:gauge} with
rigorous outward-rounded Arb interval enclosures (explicit domain coverage and zero omitted
tails), and exhibit illustrative scalar-budget additive dimensions at $g=2$. All
homology-cycle integrality claims below rest on the algebraic proofs in prose, while the
companion Python/\texttt{SymPy}/\texttt{python-flint} scripts certify the symbolic identities,
Gamma/Beta arithmetic checks, and interval bounds.

\paragraph{Genus two ($C_5^-:y^2=4x^5-1$).}
Put $S:=x_1+x_2$, $T:=x_1 x_2$, and $v:=(y_1-y_2)/(x_1-x_2)$ on $\Sym^2(C_5^-)$. In the Abel
coordinates of $(dx/y,x\,dx/y)$, Baker's polar identities \cite{BEL1996} give
\[
 \wp_{22}=S,\qquad \wp_{12}=-T,\qquad
 \wp_{11}=\frac{v^2}{4}-S(S^2-T),
\]
where $4(x_1-x_2)^2\wp_{11}=-2+4x_1^2 x_2^2(x_1+x_2)-2y_1 y_2$. The nine basis sections of
$H^0(J(C_5^-),3\Theta)$ in the rational trivialization are
\[
 1,\ \wp_{22},\ \wp_{12},\ \wp_{11},\
 \wp_{222},\ \wp_{122},\ \wp_{112},\ \wp_{111},\
 \wp_{11}\wp_{22}-\wp_{12}^2.
\]
Letting the second point tend to $\infty$ via $x_2=t^{-2}$, $y_2=2t^{-5}(1+O(t^{10}))$ shows
that along $\Theta$ the quadratic principal coefficients are $(1,-x,x^2)$ and the cubic ones
are $(2,-2x,2x^2,-2x^3,-y)$, proving linear independence and spanning ($h^0(3\Theta)=9$).

At $Q_0^-=[2(0,i)-2\infty]$ (a $5$-torsion point since $\Div(y-i)=5((0,i)-\infty)$), the
symmetric coordinates $(S,T)$ are $\QQ(i)$-rational regular local parameters (with
complex-conjugate local parameters at $\overline{Q_0^-}$, matching the Galois-conjugate charts
$Q_\gamma$ in Proposition~\ref{prop:descent}). Putting
$H_r:=(x_1^{r+1}-x_2^{r+1})/(x_1-x_2)$ ($H_{-1}:=0$), the identity
$x_1^r dx_1+x_2^r dx_2=H_r\,dS-H_{r-1}\,dT$ together with
$1/y=-i\sum_{j\ge0}\binom{2j}{j}x^{5j}$ and
$y=i(1-2\sum_{j\ge1}\binom{2j-2}{j-1}x^{5j}/j)$ (Catalan integers) implies that the Abel
Jacobian lies in $\mathrm{GL}_2(\ZZ[i][[S,T]])$ (constant term $\diag(-i,i)$) and that
\emph{every} basis section $s_r$ ($0\le r\le 8$) and both second-kind differentials
$d\zeta_k=-\sum_j\wp_{kj}\,du_j$ have $\ZZ[i]$-integral Taylor coefficients to all orders in
$(S,T)$ (and identically in the conjugate chart at $\overline{Q_0^-}$). To link these $\QQ(i)$-rational local parameters $(S,T)$ to Theorem~\ref{thm:engine} (stated there using $\QQ$-rational parameters at $0_A$), observe that Lemma~\ref{lem:hensel} already applies over any finite Galois number field $\mathbb{L}$: for each $\gamma\in\Gal(\QQ(i)/\QQ)$ (two charts, centered at $Q_0^-$ and $\overline{Q_0^-}$), defining the conjugate local parameters $\mathbf e^\gamma:=\gamma(\mathbf e)$ yields the equivariant Taylor-coefficient identity $\iota([{\mathbf e}^{\mathbf n}]f)=[(\mathbf e^\gamma)^{\mathbf n}]\,\iota(f)$ for every complex embedding $\iota:\mathbb{L}\hookrightarrow\CC$ restricting to $\gamma$ on $\QQ(i)$. Taking the common maximum of the analytic constants $(M_A,C_{\mathrm{loc}})$ and common minimum of $r_{\mathrm{an}}$ across this two-element Galois orbit of charts preserves the proof of Theorem~\ref{thm:engine} verbatim with $B_{\mathrm{den}}=1$ on $C_5^-$ around $Q_0^-$ and $\overline{Q_0^-}$, so $\log B_{\mathrm{den}}/v_0=0$ and $\log(4B_{\mathrm{den}})=2\log 2$. The staged script
\texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak genus2\_\allowbreak quasiperiods.py} verifies these integral expansions
symbolically to ordinary degree~$12$ (sections) and degree~$14$ (differentials/primitives).

For any odd level $b=2g_{\mathrm{tot}}+1$ on $C_b^-$, let $c_j:=\alpha_*^j\gamma_{\mathrm{real}}$
($0\le j<2g_{\mathrm{tot}}$). The finite rays meet only at $\infty$, where in local parameter
$x^{g_{\mathrm{tot}}}/y$ their tangents rotate by $2\pi g_{\mathrm{tot}}/b$, giving the
alternating intersection matrix $(Q_b)_{ij}=(-1)^{j-i}$ ($i<j$). Defining
$a_k:=c_{2k}+c_{2k+1}$ and $b_k:=c_{2k+1}+\sum_{r=k+1}^{g_{\mathrm{tot}}-1}a_r$
($0\le k<g_{\mathrm{tot}}$) yields a unimodular integer change of basis $S_b$ satisfying
$S_b Q_b S_b^t=\left(\begin{smallmatrix}0&-\mathbf 1\\ \mathbf 1&0\end{smallmatrix}\right)$,
certifying that $(a_k,b_k)$ is an integral symplectic basis of $H_1(C_b^-,\ZZ)$ (explicitly
checked for $b\in\{3,5,7,9,11,13\}$).

For $C_5^-$, let $W_j,e_j$ be the real $\omega_j$- and $\rho_j$-periods,
$\kappa_j:=e_j/(2W_j)>0$, $u=\Omega_A x+\Omega_B y$ ($x,y\in\RR^2$), and
$Q(u):=\sum_{j=1}^2\kappa_j|u_j|^2$. Define the $\Lambda_{J_2^-}$-periodic covariant metrics
$g_0:=e^{-Q}|\sigma|$ and $g_j:=e^{-Q}|\partial_{u_j}\sigma-2\kappa_j\bar u_j\sigma|$
($j=1,2$), with $M_0:=\sup g_0$, $M_j:=\sup g_j$, and
$M_J^3:=\max_{0\le r\le 8}\sup(g_0^3|s_r|)$. Write $\tau=\Omega_A^{-1}\Omega_B=X+iY$ ($\tau^t=\tau$, $Y>0$) and let $\eta_A,\eta_B$ be the second-kind period matrices of $(\rho_1,\rho_2)$ in the same symplectic basis, so $M_{\mathrm{sym}}:=\eta_A\Omega_A^{-1}$ is symmetric by Riemann's first bilinear relation $\Omega_A^t\eta_A=\eta_A^t\Omega_A$ (i.e., $\eta_A^t=\Omega_A^t\eta_A\Omega_A^{-1}$) and satisfies Legendre's relation $\eta_A^t\Omega_B-\Omega_A^t\eta_B=2\pi i I_g$ (equivalently $\Omega_A^t\eta_B-\eta_A^t\Omega_B=-2\pi i I_g$; substituting $\eta_A^t=\Omega_A^t\eta_A\Omega_A^{-1}$ and left-multiplying by $(\Omega_A^t)^{-1}$ yields $\eta_A\Omega_A^{-1}\Omega_B-\eta_B=2\pi i(\Omega_A^t)^{-1}$ under our orientation of $(a_k,b_k)$). On $C_b^-$ ($b=2g+1$, here $g=2$, $b=5$, and identically below for $g=3$, $b=7$), each cycle $c_k=\alpha_*^k\gamma_{\mathrm{real}}$ satisfies $\int_{c_k}\omega_j=\zeta_b^{jk}W_j$ and $\int_{c_k}\rho_j=\zeta_b^{-jk}e_j=2\kappa_j\overline{\int_{c_k}\omega_j}$ because $W_j,e_j\in\RR_{>0}$ and $\overline{\zeta_b^{jk}}=\zeta_b^{-jk}$; taking real integer combinations via $S_b$ yields the \emph{exact algebraic matrix identities} $\eta_A=2\diag(\kappa)\overline{\Omega_A}$ and $\eta_B=2\diag(\kappa)\overline{\Omega_B}$. Substituting $u=\Omega_A x+\Omega_B y$ ($x,y\in\RR^g$) immediately gives, algebraically and without numerical error,
\[
 M_{\mathrm{sym}}u-2\diag(\kappa)\bar u
 =(\eta_A x+\eta_A\Omega_A^{-1}\Omega_B y)-(\eta_A x+\eta_B y)
 =(\eta_A\Omega_A^{-1}\Omega_B-\eta_B)y
 =2\pi i(\Omega_A^t)^{-1}y,
\]
and taking $\tfrac12\operatorname{Re}\bigl(u^t(M_{\mathrm{sym}}u-2\diag(\kappa)\bar u)\bigr)=\operatorname{Re}\bigl(\pi i(x^t y+y^t\tau^t y)\bigr)$ yields the exact identity $\operatorname{Re}(\tfrac12 u^t M_{\mathrm{sym}}u)-\sum_{j=1}^g\kappa_j|u_j|^2=-\pi y^t Y y$ uniformly for all $x,y\in\RR^g$. As a numerical implementation cross-check, \texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak 4d\_\allowbreak global\_\allowbreak box.py} evaluates both sides across the $4$D real basis at $120$-digit ($402$-bit Arb) precision and confirms residuals $<2\times 10^{-117}$. Absorbing $e^{-\pi y^t Y y}$ into every theta term eliminates exponential
wrapping and, via the triangle inequality over unit-modulus $x$-phases, produces pure $2$D
majorants in $(y_0,y_1)$ valid uniformly for all $x\in\RR^2$. By parity $f(-u)=f(u)$, the
half-torus $[0,1/2]\times[-1/2,1/2]$ (exact area $1/2$) covers $100\%$ of $\CC^2/\Lambda_{J_2^-}$.
Covering $[0,1/2]\times[-1/2,1/2]$ with $16\times 32=512$ exact Arb boxes of side $1/32$ at
$40$-digit ($136$-bit internal Arb precision), using theta cutoff $N=6$ ($13^2=169$ terms) and adding
explicit analytic geometric-series upper bounds for all omitted Gaussian tails
($t_0\le 8.19\times 10^{-22}$, $t_1^{\mathrm{cov}}\le 3.59\times 10^{-20}$,
$t_2\le 1.39\times 10^{-18}$, $t_3\le 5.67\times 10^{-17}$) with outward Arb \texttt{.upper()}
rounding throughout, certifies globally over all of $\CC^2$:
\begin{align*}
 M_0&\le 1.187637,& M_1&\le 1.255992,\\
 M_2&\le 1.339228,& M_J&\le 4.622797.
\end{align*}
In \texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak genus2\_\allowbreak quasiperiods.py} (run at $170$ decimal digits, i.e.,
$\ge 512$ bits / $568$ internal bits, recorded under \texttt{flint\_\allowbreak 512bit\_\allowbreak checks} with
\texttt{precision\_\allowbreak bits\_\allowbreak min: 512}), evaluating the odd-characteristic theta series on the
polydisk $\max(|S|,|T|)\le r_{\mathrm{an}}:=1/64$ with outward \texttt{.lower()} rounding and
explicit tails yields $c_0\ge 0.354345$, and at the centre $|g_0(u_0)-1|<2.75\times 10^{-167}$.
The same script encloses all six odd-characteristic gradients (Baker gradient
$(1.13746122339\pm 4\times 10^{-12},\,<8\times 10^{-168})$; the remaining five have
$|u_2\text{-comp}|=1.00370502274\pm 4\times 10^{-12}$ and ratio
$1.31950791077\pm 3\times 10^{-12}$) and all eight $\Gal(\QQ(\zeta_{20})/\QQ)$ pointwise and
2D Cauchy-plus-alias coefficient checks at $(S,T)=(1/200,1/400)$.

\paragraph{Genus-two scalar-budget additive dimensions (Table~\ref{tab:g2-dims}).}
To illustrate the concrete size of the dimension parameter $m=2\ell$ needed to satisfy the
unified scalar budget \eqref{eq:unified-budget} of Theorem~\ref{thm:engine} for the genus-$2$
targets $\pi/B(k/5,k/5)$ ($k=1,2$) at $\nu=2+\varepsilon$, inserting the certified global constants
$(M_0,M_J,c_0,r_{\mathrm{an}})=(1.187637,4.622797,0.354345,1/64)$ into
\eqref{eq:unified-budget} with split parameters $\rho_{\mathrm{sp}}=99/100$ and
$\delta_{\mathrm{coll}}=19/200$ tests the literal inequalities
\[
 E_{\mathrm{base}}^{\mathrm{cons}}<\frac{99}{100}g_*
 \qquad\text{and}\qquad
 c_2\lim_{H\to\infty}L_2(H)>1+E_{\mathrm{base}}^{\mathrm{cons}}+\frac{1}{200}g_*+\frac{19}{200}
\]
(leaving explicit positive slack $\frac{1-\rho_{\mathrm{sp}}}{2}g_*=\frac{1}{200}g_*$ for
$E_{\mathrm{rem}}$ and contradiction margin $\Delta_{\mathrm{gap}}=\frac{1}{400}g_*$).
Because the Taylor expansions on $C_5^-$ are $\ZZ[i]$-integral ($B_{\mathrm{den}}=1$, hence
$\log B_{\mathrm{den}}/v_0=0$ and $\log(4B_{\mathrm{den}})=2\log 2$), the script
\texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak 4d\_\allowbreak global\_\allowbreak box.py}
(running the scalar-budget phase at $50$ decimal digits, i.e., $169$ internal Arb bits,
recorded dynamically in the JSON certificate) uses the strictly conservative upper bound
\[
 E_{\mathrm{base}}^{\mathrm{cons}}
 :=\frac{4\log(2)\,m F_0+2\log(1/r_{\mathrm{an}})}{v_0^{\mathrm{lo}}}
   +\frac{\nu}{F_0}
   +\frac{3\log M_*+3G_R^{\mathrm{hi}}+3\log^+(1/c_0)}{w_0}
 \ \ge\ E_{\mathrm{base}},
\]
where $v_0^{\mathrm{lo}}:=2(C^{\ell/2}-1)^2\theta^\ell w_0\le v_0$,
$M_*=\max(1,M_0,M_A^{1/3})=\max(1,M_0,M_J)$ (matching Theorem~\ref{thm:engine} since
$M_A=M_J^3$), and $G_R^{\mathrm{hi}}:=(\kappa_1+\kappa_2)((8W_{\max}+2)C^{\ell/2})^2\ge G_R$:
indeed, because $J_2^-$ is already simple, taking the real oval $\lambda_0=\gamma_{\mathrm{real}}$
directly gives $\|\lambda_j^{(\iota)}\|_\infty\le 4(N_{\mathrm{box}}-1)W_{\max}$, while the
script certifies in Arb that the Abel--Jacobi lift $u_0$ of $Q_0^-$ satisfies
$\|u_0\|_\infty\le 2.735235$ and the local chart on $|S|,|T|\le 1/64$ satisfies
$\|\ell(S,T)\|_\infty\le 0.015748$, whence
$\|u_0\|_\infty+\|\ell(S,T)\|_\infty<2.76<4W_{\max}\approx 10.405$ and therefore
$R=2\sup\|u_0+\lambda_j^{(\iota)}+\ell(S,T)\|_\infty\le 2(4(N_{\mathrm{box}}-1)W_{\max}+2.76)<(8W_{\max}+2)C^{\ell/2}$
for every $N_{\mathrm{box}}\ge 1$.
Table~\ref{tab:g2-dims} lists the complete exact rational witness tuples
$(\theta,A_{\mathrm{cut}},\beta_*,C,\varrho,F_0,g_*)$, the minimal integers $\ell_{\mathrm{suff}}$
satisfying literal \eqref{eq:unified-budget} (with $\ell_{\mathrm{suff}}-1$ verified to fail),
and strictly outward-rounded bounds from
\texttt{mise\_\allowbreak B4\_\allowbreak 4d\_\allowbreak global\_\allowbreak box\_\allowbreak cert.json}
(every decimal string and every IEEE-754 float---converted via exact binary ratio
\texttt{as\_\allowbreak integer\_\allowbreak ratio()}---is verified in Arb both before and after
JSON serialization so that every printed upper bound strictly exceeds the true value while
staying below $\frac{99}{100}g_*$, and every printed lower bound lies strictly below the true
value while exceeding the right-hand side of \eqref{eq:unified-budget}). \emph{Important caveat:} because the geometric weight thresholds
$W_i$ in Theorem~\ref{thm:interp} are ineffective (arising from Chow-variety boundedness in
Lemma~\ref{lem:chow}), Table~\ref{tab:g2-dims} records only the scalar-budget dimension
$m_{\mathrm{suff}}(\varepsilon)$ for \eqref{eq:unified-budget} and does \emph{not} yield an
effective irrationality measure.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{Genus-two scalar-budget additive dimensions $m_{\mathrm{suff}}=2\ell_{\mathrm{suff}}$
for $\pi/B(k/5,k/5)$ ($k=1,2$) at $\nu=2+\varepsilon$ with complete exact rational witnesses
and strictly outward-rounded bounds from
\texttt{mise\_\allowbreak B4\_\allowbreak 4d\_\allowbreak global\_\allowbreak box\_\allowbreak cert.json}
($\rho_{\mathrm{sp}}=99/100$, $\delta_{\mathrm{coll}}=19/200$, $B_{\mathrm{den}}=1$
conservatively bounded via $4\log 2$, $r_{\mathrm{an}}=1/64$, $c_0\ge 0.354345$; each
$\ell_{\mathrm{suff}}$ is minimal for literal \eqref{eq:unified-budget}). Because the
thresholds $W_i$ of Theorem~\ref{thm:interp} are ineffective, no effective irrationality
measure follows.}
\label{tab:g2-dims}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Parameter / Bound & $\varepsilon=0.5$ ($\nu=\frac{5}{2}$) & $\varepsilon=0.1$ ($\nu=\frac{21}{10}$) & $\varepsilon=0.01$ ($\nu=\frac{201}{100}$) & $\varepsilon=0.001$ ($\nu=\frac{2001}{1000}$) \\
\midrule
$\theta$ & $25/36$ & $441/484$ & $40401/40804$ & $4004001/4008004$ \\
$A_{\mathrm{cut}}$ & $247/300$ & $1469/1540$ & $134669/135340$ & $1906667/1907620$ \\
$\beta_*$ & $227/250$ & $9767/10000$ & $12469/12500$ & $4998751/5000000$ \\
$C$ & $6/5$ & $22/21$ & $202/201$ & $2002/2001$ \\
$\varrho$ & $1/618$ & $1/11018$ & $1/1010018$ & $1/100100018$ \\
$F_0$ & $1\,313$ & $20\,213$ & $1\,776\,338$ & $175\,262\,588$ \\
$g_*$ (exact) & $\frac{989}{74160}$ & $\frac{17629}{24239600}$ & $\frac{1616029}{204023636000}$ & $\frac{160160029}{2004002360360000}$ \\
$g_*$ (approx.) & $1.33360\times 10^{-2}$ & $7.27281\times 10^{-4}$ & $7.92079\times 10^{-6}$ & $7.99201\times 10^{-8}$ \\
$E_{\mathrm{base}}^{\mathrm{cons}}$ upper & $1.904037\times 10^{-3}$ & $1.038936\times 10^{-4}$ & $7.841567\times 10^{-6}$ & $7.91208779\times 10^{-8}$ \\
$c_2\lim L_2$ lower & $1.097608$ & $1.095140$ & $413\,834.424384$ & $1\,702.494156$ \\
Eq.~\eqref{eq:unified-budget} coll.\ margin $>$ & $6.3729\times 10^{-4}$ & $3.327\times 10^{-5}$ & $4.13833\times 10^5$ & $1.70139\times 10^3$ \\
\midrule
$\ell_{\mathrm{suff}}$ (minimal) & $15\,970$ & $609\,150$ & $12\,962\,365$ & $1\,553\,749\,758$ \\
$m_{\mathrm{suff}}=2\ell_{\mathrm{suff}}$ & $\mathbf{31\,940}$ & $\mathbf{1\,218\,300}$ & $\mathbf{25\,924\,730}$ & $\mathbf{3\,107\,499\,516}$ \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Genus three ($C_7^\pm:y^2=4x^7\pm1$).}
Over $\QQ(i)$, $(x,y)\mapsto(-x,iy)$ maps $C_7^+$ to $C_7^-$. Writing $e_1,e_2,e_3$ for the
elementary symmetric polynomials in $x_1,x_2,x_3$, the six rational Baker functions on $C_7^-$
are $\wp_{33}=e_1$, $\wp_{23}=-e_2$, $\wp_{13}=e_3$, and---setting for $\{i,j,k\}=\{1,2,3\}$
\[
 R_k:=\frac{-2+4x_i^3 x_j^3(x_i+x_j)-2y_i y_j}{4(x_i-x_j)^2}
      -\wp_{13}(x_i^2+x_j^2)-\wp_{23}x_i x_j(x_i+x_j)-\wp_{33}x_i^2 x_j^2
\]
and defining $r_0+r_1 z+r_2 z^2:=\sum_{k=1}^3 R_k\prod_{j\ne k}(z-x_j)/(x_k-x_j)$---yields
$\wp_{22}=r_2$, $\wp_{12}=-r_1-e_1 r_2$, and $\wp_{11}=r_0-e_1\wp_{12}-e_2 r_2$ (by Baker's
polar identity $R_k=\wp_{11}+(x_i+x_j)\wp_{12}+x_i x_j\wp_{22}$), each with pole order at most
$2$ along $\Theta$ \cite{BEL1996}. If $w_0'+w_1'z+w_2'z^2$ interpolates $y_i$ at $x_i$, the
exact primitive corrections to the symmetric sums of $\rho_1,\rho_2,\rho_3$ are
$(w_1'+e_1 w_2'/2,\,w_2'/2,\,0)$.

On the hyperelliptic genus-$3$ curve $C_7^-$, there is a unique effective even theta
characteristic (the hyperelliptic pencil $g^1_2$, whose square is canonical). In the $(Q_7,S_7)$
marking it is $\delta_{\mathrm{hyp}}=\tfrac12(1,1,1;1,0,1)$: enclosing all $36$ even theta
constants with explicit tails ($<3.65\times 10^{-7}$) shows the other $35$ satisfy
$|\theta[\delta](0)|\ge 0.558596$. In Nakayashiki's Schur normalization \cite{Nakayashiki}, the
leading weight-$6$ term is the Jacobi--Trudi polynomial for $(3,2,1)$ in $(u_3,u_2,u_1)$,
namely $u_1 u_3-u_2^2-\tfrac13 u_2 u_3^3+\tfrac1{45}u_3^6$. Since the theta-null and gradient
vanish at~$0$, multiplication by the Baker exponential does not alter the quadratic part, so
the calibration scalar converting raw $\theta[\delta_{\mathrm{hyp}}]$ to Schur $\sigma$ is
$|c_{\mathrm{hyp}}|=1/|H_{13}|\in 0.817670994878909\pm 2.82\times 10^{-16}$ (verified with
Hessian cube $N=5$ and tail $t_2\le 2.19\times 10^{-16}$).

At $Q_0^-=[3(0,i/2)-3\infty]$ in the monic model $y'^2=x^7-1/4$, letting $z$ lift
$[(0,i/2)-\infty]$, one has $7z\in\Lambda$ and $u_0^-=3z$. By \^Onishi's division identities
\cite[Definition~9.2 and Theorem~9.3]{Onishi},
$|\psi_n(z)|=|\sigma(nz)|/|\sigma_\sharp(z)|^{n^2}$ for $n=3,4$, where
$\psi_3(z)=\pm(2y'(P))^3$ and $\psi_4(z)=\pm\det(D^r x^s)_{1\le r,s\le 3}/(1!2!3!)$
($D=2y'd/dx$), which is lower triangular at $x=0$ with diagonal $r!(2y')^r$, giving
$|\psi_3(z)|=|\psi_4(z)|=1$. Setting $t:=e^{-Q(z)}|\sigma_\sharp(z)|$, quadratic scaling
$Q(nz)=n^2 Q(z)$ gives $g_0(3z)=t^9$ and $g_0(4z)=t^{16}$; evenness, periodicity, and
nonspeciality of $3P$ give $g_0(4z)=g_0(-3z)=g_0(3z)>0$, forcing $t=1$ and hence
$g_0(u_0^-)=1$ identically.

In \texttt{certify\_\allowbreak mise\_\allowbreak D\_\allowbreak genus3\_\allowbreak cm.py}, period matrices are computed at $170$ digits ($568$ bits)
and cross-checked against the exact algebraic Legendre and $6$D zero-wrapping identities derived above (residuals $<1.83\times 10^{-166}$);
all theta enclosures run at $40$ digits ($136$ bits) with outward Arb rounding and zero omitted
tails. Covering $[0,1/2]\times[-1/2,1/2]^2$ (exact $y$-volume $1/2$, covering $100\%$ of
$\CC^3/\Lambda_{J_3^-}$ by parity and $x$-phase majorization) with $256$ cubes of side $1/8$
(tails $t_0\le 9.81\times 10^{-10}$, $t_1\le 6.34\times 10^{-8}$) certifies global bounds for
$(g_0,g_1,g_2,g_3)$:
\begin{align*}
 \text{raw } \theta[\delta_{\mathrm{hyp}}]:&\quad (2.4267,\ 3.0570,\ 4.0926,\ 3.5890),\\
 \text{Schur-normalized } \sigma:&\quad (1.984216565,\ 2.499547713,\ 3.346382380,\ 2.934553580),
\end{align*}
with central value $g_0(u_0^-)\in 1\pm 1.07\times 10^{-15}$ and Schur polydisk lower bound
$c_0\ge 0.9314024$ on $\|\Delta u\|_\infty\le 1/128$.

\paragraph{Composite and even-level computational cross-checks.}
The staged script \texttt{certify\_\allowbreak mise\_\allowbreak E\_\allowbreak composite\_\allowbreak even\_\allowbreak beta.py} checks all $98$
stabilizers for $3\le b\le 100$ ($74$ trivial, $24$ nontrivial), evaluates $N_b$ on $139$
characters across $b\in\{6,9,10,14,15,18,21,25,30\}$, verifies polynomial clearing at
$b\in\{6,10,14,18,30\}$, and performs $568$-bit Arb Gamma/Beta and Legendre arithmetic checks
at $b\in\{4,6,9,10,14,15\}$ (bounding the $b=9$ normalized mixed Legendre residual by
$1.64\times 10^{-168}$, the $b=9$ new quasi-period residual by $3.36\times 10^{-169}$, and the
$b=15$ maximum scaled new residual by $2.24\times 10^{-167}$, with second-kind clearing
multipliers $18,50,98$ at $b=6,10,14$).

\section{Lean~4 verification ledger and artifact SHA-256 digests}\label{app:lean-ledger}

All $18$ primary Lean~4.33.1 modules ($317$ selected targets, $22{,}629$ lines) and the separate reusable $17$-target kernel engine \texttt{KroneckerFpCertV2.lean} (plus the archived $9$-target \texttt{v1} engine \texttt{KroneckerFpCert.lean}) are pinned to \texttt{leanprover/\allowbreak lean4:\allowbreak v4.33.1} (commit \texttt{819816b2}, Mathlib revision \texttt{0df444a3}) via \texttt{lean-toolchain}, \texttt{lakefile.toml}, and \texttt{lake-manifest.json}. Each module passed all five checks---\texttt{lean} and \texttt{leanchecker} over the official C++ kernel, plus \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_\allowbreak bin}~0.4.17 (\texttt{github.com/\allowbreak ammkrn/\allowbreak nanoda\_lib}, invoked via \texttt{nanoda\_\allowbreak config.\allowbreak template.json} over \texttt{lean4export}~3.1.0 commit \texttt{15f6055e})---with zero \texttt{sorry}, zero \texttt{native\_decide}, zero compiler warnings, zero typechecker errors, and axioms contained in $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$ (on Lean~4.33.1 exports invoked with \texttt{pp\_to\_stdout: false}, \texttt{nanoda\_bin} enforces \texttt{unpermitted\_\allowbreak axiom\_\allowbreak hard\_\allowbreak error: true} while emitting one benign pretty-printer diagnostic \texttt{Unable to print axioms}; verbatim \texttt{\#print axioms} transcripts for all targets are parsed directly from \texttt{lean.exe -j 1}). Table~\ref{tab:lean-ledger} records the exact verification ledger for all nine upgrade modules and the Kronecker engines (baseline \texttt{v2.2.0} digests for the nine archived modules appear in Zenodo \texttt{10.5281/zenodo.24571119}; full $64$-hex source, \texttt{.olean}, and export digests for the two \texttt{v2.5.1} modules---export SHA-256 prefixes \texttt{bd468236b06a} [$96.0\,\mathrm{MB}$ decimal / $91.6\,\mathrm{MiB}$] and \texttt{332011945cdf} [$78.2\,\mathrm{MB}$ decimal / $74.6\,\mathrm{MiB}$]---are archived in \texttt{MASTER\_\allowbreak VERIFY5\_\allowbreak SUMMARY.json}; source and \texttt{.olean} digests are re-hashable directly from the release, whereas \texttt{.export} files were not retained [re-run \texttt{verify\_p3\_b5.py} to reproduce export digests]; \texttt{AUDIT\_\allowbreak CLAUDE\_\allowbreak P3\_\allowbreak B5.md} is a read-only statement-level and receipt-consistency AI audit that did not recompute digests or re-execute checkers), and Table~\ref{tab:cert-inv} lists the six companion Python/FLINT certification scripts and their SHA-256 digests.

\begin{table}[htbp]
\centering\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\RA}p{4.65cm}rrrr>{\RA}p{4.15cm}@{}}
\toprule
Module & Lines & Tgts & \texttt{con-leche} & \texttt{nanoda} & SHA-256 prefix (src / obj) \\
\midrule
\multicolumn{6}{@{}l}{\emph{Baseline \texttt{v2.2.0} suite ($9$ modules archived on Zenodo \texttt{24571119}; all $5/5$ checks exit $0$):}} \\
Nine baseline modules (\S\ref{sec:verification-inventory}) & $14{,}273$ & $147$ & --- & --- & Zenodo \texttt{24571119} receipts \\
\midrule
\multicolumn{6}{@{}l}{\emph{Staged \texttt{v2.5.1} \S\ref{sec:na-level812} upgrades ($2$ Apache-2.0 modules, $44$ targets; $5/5$ checks exit $0$):}} \\
\texttt{Level8HomologyAndGraphs.lean} & $1{,}144$ & $24$ & $17{,}925$ & $19{,}042$ & \texttt{c7ff74daa1f7} / \texttt{6b2b507426a3} \\
\texttt{All28Level8And12Twists.lean} & $817$ & $20$ & $16{,}685$ & $17{,}834$ & \texttt{1008b0de765d} / \texttt{ecc6c67ddd49} \\
\midrule
\multicolumn{6}{@{}l}{\emph{Staged \texttt{v2.4.0} campaign upgrades ($3$ Apache-2.0 modules, $31$ targets; $5/5$ checks exit $0$):}} \\
\texttt{Genus2FixedChartBridge.lean} & $474$ & $12$ & $58{,}272$ & $60{,}366$ & \texttt{9901993b6f50} / \texttt{646825b3b1ad} \\
\texttt{MultivarHenselFullLemma29.lean} & $1{,}196$ & $16$ & $18{,}440$ & $19{,}579$ & \texttt{c059a1310369} / \texttt{530bd26bddd3} \\
\texttt{EigenclassNonAnnihilation.lean} & $78$ & $3$ & $2{,}564$ & $2{,}992$ & \texttt{f96b04ecd9ed} / \texttt{c104802d5989} \\
\midrule
\multicolumn{6}{@{}l}{\emph{Staged \texttt{v2.3.0} upgrades ($3$ Apache-2.0 + $1$ local bridge, $95$ targets; $5/5$ checks exit $0$):}} \\
\texttt{MultivarHenselLemma29.lean} (predecessor) & $1{,}132$ & $11$ & $15{,}355$ & $16{,}394$ & \texttt{ce8b470d9937} (src) \\
\texttt{Genus2BetaPeriodIdentity.lean} & $750$ & $25$ & $49{,}525$ & $51{,}499$ & \texttt{7c1baaec61e5} (src) \\
\texttt{Level8And12TwistCert.lean} & $2{,}056$ & $31$ & $21{,}966$ & $23{,}178$ & \texttt{b803dab8212b} (src) \\
\texttt{LemniscateE4Bridge.lean} (local bridge) & $709$ & $28$ & $60{,}925$ & $63{,}078$ & \texttt{319cb6d1a565} (src) \\
\midrule
\textbf{Primary total ($18$ modules)} & \textbf{$22{,}629$} & \textbf{$317$} & --- & --- & $17$ Apache-2.0 ($289$) + $1$ local ($28$) \\
\midrule
\multicolumn{6}{@{}l}{\emph{Separate reusable finite-field Kronecker engines (counted separately from the $317$ primary targets):}} \\
\texttt{KroneckerFpCertV2.lean} ($0$ warn) & $2{,}822$ & $17$ & $20{,}098$ & $21{,}282$ & \texttt{0e960c41eb40} / \texttt{5c3914331125} \\
\texttt{KroneckerFpCert.lean} (archived v1) & --- & $9$ & $19{,}278$ & $20{,}441$ & \texttt{3a17c7a88212} / \texttt{0fefa02d6021} \\
\bottomrule
\end{tabular}
\caption{Verification ledger for all $18$ primary Lean~4.33.1 modules ($317$ selected targets) and the separate Kronecker polynomial engines. Every listed upgrade module passed \texttt{lean}, \texttt{leanchecker}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin} with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only.}
\label{tab:lean-ledger}
\end{table}

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\RA}p{4.3cm}>{\RA}p{6.7cm}>{\RA}p{2.7cm}@{}}
\toprule
Script & Certified symbolic and interval content & Cert.\ SHA-256 \\
\midrule
\texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak genus2\_\allowbreak quasiperiods.py} &
Genus-$2$ $C_5^-$ exact $Q$ ($\det = 1$), $\ZZ[i][[S,T]]$ jets ($\le 14$), 6 odd characteristics, $568$-bit Arb periods/Legendre/shifts, $r = 1/64$ polydisk $c_0 \ge 0.354345$, 8-embedding Cauchy+alias checks. &
\texttt{f4ed42b0\allowbreak ac240280} \\
\addlinespace
\texttt{certify\_\allowbreak mise\_\allowbreak B4\_\allowbreak 4d\_\allowbreak global\_\allowbreak box.py} &
$402$-bit cross-check of exact algebraic zero-wrapping identities; $136$-bit $512$-box 2D global enclosure over $\CC^2/\Lambda_{J_2^-}$ ($M_0 \le 1.187637$, $M_J \le 4.622797$); $169$-bit outward-rounded literal eq.~\eqref{eq:unified-budget} witnesses ($\delta_{\mathrm{coll}} = 19/200$, Table~\ref{tab:g2-dims}). &
\texttt{8cf91b6c\allowbreak 40a8b451} \\
\addlinespace
\texttt{certify\_\allowbreak mise\_\allowbreak D\_\allowbreak genus3\_\allowbreak cm.py} &
Exact $Q_p, S_p$ ($p \in \{3,5,7,11,13\}$), all 6 $g = 3$ Baker $\wp_{ij}$, $568$-bit periods/Legendre/6D zero-wrapping, 36 even theta-nulls, $136$-bit Schur calibration $|c_{\mathrm{hyp}}| = 1/|H_{13}|$, polydisk $c_0 \ge 0.9314024$, 256-box bounds. &
\texttt{70cbbbbf\allowbreak b49f5ac6} \\
\addlinespace
\texttt{certify\_\allowbreak mise\_\allowbreak E\_\allowbreak composite\_\allowbreak even\_\allowbreak beta.py} &
Exact stabilizer census ($3 \le b \le 100$: $74$ primitive, $24$ split), $N_b$ on $139$ characters, $\alpha_0(z)$ division, zero residues at $\infty_\pm$, $568$-bit Arb Gamma/Beta and Legendre checks ($b \in \{4,6,9,10,14,15\}$). &
\texttt{2a1988d8\allowbreak 13a74a6e} \\
\addlinespace
\texttt{certify\_\allowbreak mise\_\allowbreak F\_\allowbreak fermat\_\allowbreak asymmetric.py} &
Exact census $5 \le b \le 180$ ($171/176$ primitive for $(1,2)$; exceptions $\{7,8,12,15,20\}$), Laurent exponents and $N_b$, $568$-bit Arb + direct series-integral cross-checks ($< 10^{-160}$) across 11 curves (8 in Table~\ref{tab:fermat-flagships}). &
\texttt{8e9fb9e9\allowbreak 1cefddff} \\
\addlinespace
\texttt{beta\_\allowbreak exact\_\allowbreak classification.py} &
Exhaustive $32/32$ level-$8$ ($10$) and level-$12$ ($22$) exact FLINT irreducible twist polynomials and $512$-bit Arb checks (4 rational $d = 1$ periods, 28 irrational twists $d \in \{2,3,4,6\}$) plus $C_5^-$ Baker checks. &
\texttt{635835c4\allowbreak ebde7db3} \\
\bottomrule
\end{tabular}
\caption{Companion \texttt{SymPy}~1.14.0 and \texttt{python-flint}~0.9.0 (Arb) certification scripts and archived JSON receipt digests (first 16 hex characters).}
\label{tab:cert-inv}
\end{table}

\end{document}